%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,amssymb}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.7in,centering]{geometry}
\usepackage[colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\Sha}{\mathrm{Sha}}
\newcommand{\Sel}{\operatorname{Sel}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}

\newcommand{\eps}{\varepsilon}

\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{boundedlemma}{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\numberwithin{equation}{section}
\usepackage{graphicx,adjustbox}
\newsavebox{\eqbox}
\newenvironment{fitmath}{\par\medskip\noindent\begin{lrbox}{\eqbox}\(\displaystyle}{\)\end{lrbox}\makebox[\linewidth][c]{\ifdim\wd\eqbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\eqbox}}\else\usebox{\eqbox}\fi}\par\medskip}
\title[Elementary divisors and Galois actions]{Elementary divisors and Galois actions of Tate--Shafarevich groups in three-variable towers}
\date{}
\begin{document}
\begin{abstract}
We compare the 5-primary Tate--Shafarevich groups of the elliptic curve
\(389\mathrm a1\) in two \(\Z_5^3\)-extensions, over
\(\Q(\sqrt{-11},\sqrt{-19})\) and \(\Q(\sqrt{-19},\sqrt{-91})\).
A diagonal identification of character groups matches the elementary
divisors over all \(2\,607\) intermediate fields of the second layer.
At the full second layer the multiplicities of orders \(5\) through
\(5^5\) are \(776,336,488,152,8\). Nevertheless the actions on
the 5-torsion at every positive full layer are inequivalent under
every isomorphism of the corresponding Galois groups.
We prove a parameter theorem for integral four-generator presentations,
verify its hypotheses by descent and point calculations in both towers,
and recover a distinguishing coefficient product from transverse heights.
We also determine lengths and generator counts at all equal depths
and the top two multiplicities above the second layer.
\end{abstract}
\maketitle

\section{Introduction}
How much of the Galois action survives in a list of elementary divisors
indexed by all intermediate fields? We give two arithmetic examples
where even the incidence relations between the fields and the group
types at each field leave the action undetermined. The curve stays fixed.
Only one of the two imaginary quadratic fields is changed.

Consider the elliptic curve and fields
\[
 E:\ y^2+y=x^3+x^2-2x,\qquad
 K_d=\Q(\sqrt{-d})\quad(d=11,19),\qquad F=K_{11}K_{19}.
\]
Write \(F_\infty=F\Q_{\rm cyc}K_{11,\rm ac}K_{19,\rm ac}\), using the
cyclotomic \(\Z_5\)-extension of \(\Q\) and the anticyclotomic
\(\Z_5\)-extension of each \(K_d\). The prime 5 splits in both imaginary quadratic fields. The three directions have distinct conjugation characters under
\(\Delta=\operatorname{Gal}(F/\Q)\). Indeed the two involutions \(c_d\)
change the sign of the corresponding square root, so their actions on the
three directions have characters \(1,\eps_{11},\eps_{19}\).
The compositum has group \(\Gamma\simeq\Z_5^3\) over \(F\).
To see independence, each restriction onto a coordinate is surjective
by coprimality with the base degree. The three integral character
idempotents then split the image into the three full coordinates.

Let \(F[n]\) be the fixed field of \(5^n\Gamma\). For a finite subfield
\(L\) put \(A(L)=\Sha(E/L)[5^\infty]\), with \(\Sha\) defined using
all completions.
One question is how many cyclic summands occur in
\(A(F[n])\). A second is how large they can be. The first question
turns out to involve a curve in characteristic five. The second needs
information that disappears on passing to that curve.

Put \(K_{91}=\Q(\sqrt{-91})\), \(F'=K_{19}K_{91}\) and form
\(F'_\infty,F'[n],\Gamma'\) by the same rule. In each tower the
order of the two anticyclotomic directions is the order of the indicated
indices. For a finite character subgroup \(Y\), write \(L(Y)\) or
\(L'(Y)\) for the fixed field of its common kernel over the appropriate
base. At level two take a common primitive 25th root and use additive
exponents in the reciprocity coordinates specified below.

The two assertions of Theorem C concern different kinds of information.
The comparison uses the entire subgroup lattice at exponent 25.
The separation uses the action at a single full layer at a time.
In particular at depth one the underlying group in both examples is
\((\Z/5)^{32}\oplus(\Z/25)^8\), yet no group change identifies the
actions on its subgroup killed by five.
\begin{mainresult}[Points and Selmer groups]\label{thm:main}
For every finite \(\Q\subseteq L\subset F_\infty\), \(A(L)\)
is finite and the point rank is given by \eqref{eq:r}.
For \(q=5^n\), \(n\ge1\),
\[
 \rk E(F[n])=4q+16,\qquad
 \dim_{\F_5}\Sel_5(E/F[n])=3q^2+1 .
\]
In particular \(A(F[n])\) has \(3q^2-4q-15\) cyclic summands.
\end{mainresult}

\begin{mainresult}[Elementary divisors]\label{thm:groups}
For \(q=5^n\), \(n\ge1\),
\[
 \log_5 |A(F[n])|=\frac{101q^2-90q-35}{15}-(8q+48)n .
\]
For \(A(F[2])\) let \(m_s\) count the factors of exact order
\(5^s\). Then
\[
 (m_1,m_2,m_3,m_4,m_5)=(776,336,488,152,8),\qquad m_s=0\quad(s>5).
\]
Section~\ref{gen:comparison} determines the group
for every \(F\subseteq M\subseteq F[2]\).
For finite \(F[1]\subseteq M\subset F_\infty\) the top of
the filtration satisfies Theorem~\ref{paramT}(5) via duality. In particular,
for \(M\supseteq F[2]\), writing \(N=\log_5[M:F]\), the
two largest orders are \(5^{N-1}\) and \(5^{N-2}\), of
multiplicities 8 and 152.
\end{mainresult}

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
\(n\)&\([F[n]:\Q]\)&rank&\(\dim\Sel_5\)&summands&length (B)\\
\midrule
1&500&36&76&40&48\\
2&62\,500&116&1\,876&1\,760&3\,560\\
3&7\,812\,500&516&46\,876&46\,360&101\,312\\
\bottomrule
\end{tabular}
\end{center}

\begin{mainresult}[Comparison and separation]\label{thm:compare}
The equal-depth formulas in Theorems A and B hold over \(F'\) as well,
as do the two highest multiplicities above \(F'[2]\). For every
\(Y\le(\Z/25)^3\) in the second tower,
\[
 A(L'(Y))\simeq A(L(dY)),\qquad d(c,t,u)=(c,2t,21u).
\]
There are \(43\) distinct group types. For every \(n\ge1\), under
every isomorphism \(\Gamma'/5^n\Gamma'\simeq\Gamma/5^n\Gamma\),
the two modules
\[
 \Sha(E/F'[n])[5]\qquad\text{and}\qquad\Sha(E/F[n])[5]
\]
are nonisomorphic over the resulting common group algebra.
\end{mainresult}

The distinction already occurs in dimension 40. After normalising
the first-order terms, the two mixed coefficients of \(x^4y^2,x^2y^4\)
in the monic determinant \(\det(cI-Z_l)\) of
Section~\ref{gen:first} modulo five with residual pencil \(A_*\)
have products \(3\) and \(4\) in \(\F_5\).
These products are invariant under the remaining changes of coordinates.
The passage to torsion before reduction is crucial in recovering them.

\subsection*{The role of the parameters}
Theorem~\ref{paramT} applies to four-generator presentations satisfying
seven explicit conditions. Its inputs are a residual pencil, two
reflections, the splitting on the axes and four branch orders.
For the full second layer the five multiplicities are
\[
       (776,336,528-5\bar\nu,112+5\bar\nu,8),
\]
where \(\bar\nu\) is the sum of the four orders. Both arithmetic
examples give eight. Section~\ref{gen:comparison} proves a stronger
transport rule for arbitrary admissible presentations. In particular,
the agreement of all subgroup types has a structural explanation.
We make no assertion that all elementary divisors agree above the
second layer.

\subsection*{Scope and related work}
The recovery of individual elementary divisors has a long history.
For the relation between Kolyvagin systems and Selmer structure see
\cite{MR,Ku}. For example, under the hypotheses of
\cite[Thm.~1.1]{Kim}, including residual surjectivity and either
the main conjecture after inverting \(p\) or analytic rank at most
one, Kurihara numbers determine the \(\Z_p\)-module structure
of the classical Selmer group over \(\Q\). For finite layers of
a cyclotomic tower at a supersingular prime see also \cite{Poll}.
Here the prime is ordinary and the same lattice must account for
many quotients of a rank-three group.

For the growth problem compare the multivariable class number
estimates of Cuoco and Monsky \cite{CM} and the bounds for
Shafarevich--Tate groups over Lie extensions in \cite{DL}.
In one split-prime direction Kundu and M\"uller
\cite[Thm.~A]{KM} obtain an eventual order formula in the
ordinary cotorsion case. Our length formula holds from \(n=1\)
and retains the term \(-(8q+48)n\) as well as the quadratic term
in \(q\). Length alone does not specify the filtration in general.
In a different direction, the higher Fitting ideals in
\cite[Thm.~A]{DLVZ} describe a big Shafarevich--Tate group in
a Hida family up to pseudo-isomorphism.

Lee \cite[Thm.~C]{Lee} gives an eventual order formula along
one \(\Z_p\)-extension under control and finiteness hypotheses.
For anticyclotomic towers Da Ronche, Longo and Vigni
\cite[Thms.~A and B]{DLV} compare higher Fitting ideals up to
equivalence at height one. For Selmer structures over
\(\Z_p[[s]]\), Angurel \cite[Thm.~1.2]{Ang} obtains exact
higher Fitting ideals from a primitive system under an additional
propagation hypothesis. In two variables Dion
\cite[Thm.~1.5]{Dion} compares a finite-level Fitting ideal
after extending scalars to \(\Q_p\). Our question requires the
integral lattice at each finite quotient.

There is also an exact equivariant approach. Macias Castillo and
Sano \cite[Ex.~2.1, Thm.~3.4 and Cor.~3.5]{MCS} allow group rings
of finite abelian \(p\)-extensions unramified outside \(p\).
Under their local and global hypotheses and the core vertex condition
with matching core ranks, a determinant basis gives a Stark system
whose component ideals are all higher Fitting ideals of the dual
of a finite-coefficient Selmer group. Their Heegner point formula
\cite[Thm.~3.12]{MCS} treats a single anticyclotomic tower.
For our table one would still have to evaluate the relevant ideals
and pass to the underlying \(\Z_5\)-module at each field.
Augmentation takes coinvariants, whereas forgetting the action
retains the whole group. We compute elementary divisors directly
from the integral presentation, separating the free rank.

For control between finite layers over either biquadratic base,
compare Burns, Macias Castillo and Wuthrich \cite[Prop.~3.1]{BMCW}.
Their hypotheses hold here by the local checks in
Section~\ref{gen:control} and the absence of rational 5-torsion
over the base. Their reconstruction theorem for a cyclic Sylow
subgroup \cite[Thm.~2.7]{BMCW} uses ranks and a diagram with
restriction and corestriction maps to recover the torsion-free
quotient of the Selmer dual. For related reconstruction questions
on Mordell--Weil lattices see Vavasour and Wuthrich
\cite[Thms.~23 and 32]{VW}. Theorem~C compares abstract groups
without transition maps. The full layer groups are noncyclic
and the actions being distinguished are on the 5-torsion of
Tate--Shafarevich groups.

To illustrate the loss at height one, over \(\Lambda=\Z_5[[s]]\) the map from
\(\Lambda/(s(s-5))\) to \(\Lambda/(s)\oplus\Lambda/(s-5)\)
given by evaluation at \(0,5\) is injective of index five.
Both modules are free over \(\Z_5\). Yet after quotienting by
\((1+s)^{5^n}-1\), their torsion lengths are \(n\) and \(n+1\),
respectively. Before specialization their Fitting ideals of index one are
\(\Lambda\) and \((5,s)\), agreeing at height one.
Indeed in the first module this polynomial equals
\(s(6^{5^n}-1)/5\), and \(v_5(6^{5^n}-1)=n+1\).
Even equality up to a finite error before specialization can
therefore change every layer. Section~\ref{gen:length}
computes the lattice contribution in our tower.

For the same curve and prime, Monroe \cite{Mon} studies the
anticyclotomic direction over \(K_{11}\), with an integral
normalization condition for the infinite-level statement.
There are also all-layer vanishing theorems. In particular
Mastella, Matar and Zerman \cite[Thm.~0.5]{MMZ} obtain rank
one at the base and vanishing throughout their anticyclotomic
extension under a primitivity hypothesis. Our base has rank
four, and already \(A(F[1])\) has length 48.
The cyclotomic calculation of Alderliefste \cite{Ald} concerns a
different rank-two curve, with constant rank in each of 167
one-variable towers. Here two axes already carry unbounded rank,
and a character can project nontrivially to all three factors.

Our main question is the distribution of orders within the finite
groups. A rank formula or a finiteness theorem alone leaves this
question open. The proof uses no analytic rank comparison over the
tower. The results on related towers above serve only for context.
The recent manuscripts \cite{OAI} on the Birch--Swinnerton-Dyer
conjecture include number-field and Artin-twist statements. We use
none of their results. Even knowledge of the order of a finite
primary group at each field does not by itself specify its Smith
multiplicities at that field. Our comparison concerns the further
passage from all these multiplicities to actions on torsion. It
does not assert an integral equivariant Tamagawa number conjecture.

\subsection*{Proof of the comparison, assuming the results below}
The proof of Theorem~\ref{thm:compare} uses two tests.
For the first, record the two axes, the four exceptional lines,
the lifts of their active slopes modulo 25 and the orders of the four
branches. By the transfer theorem of Section~\ref{gen:comparison}
these suffice for the entire table. The two arithmetic rows are
\[
\begin{array}{c|cc|c}
 &\text{first slope}&\text{second slope}&\text{orders}\\ \hline
 (11,19)&\pm3&\pm11&2,2,2,2\\
 (19,91)&\pm11&\pm16&2,2,2,2
\end{array}
\]
The map \(d\) sends the second row to the first since
\(2\cdot11=-3\) and \(21\cdot16=11\) modulo 25.
For the second test retain the group action. After normalisation,
an isomorphism would preserve \(\sigma\tau\) by
Sections~\ref{gen:first} and~\ref{gen:action}. The height calculation
of Section~\ref{gen:transverse} gives unequal products.
This explains how the same example can pass the first test and
fail the second.

\subsection*{Organisation}
Sections~\ref{gen:parameter}--\ref{gen:comparison} establish the
algebraic results. The proof for exponent 25 uses only the bottom
cancellation in step 4 of Section~\ref{gen:cyclic} and the corresponding
projection argument, in addition to the local forms, lattice and finite
rank calculations. The calculation for \(j\ge3\) gives the further
conclusions at arbitrary depth. Sections~\ref{sec:points}--\ref{results}
verify the arithmetic hypotheses and carry out the comparison.
Sections~\ref{gen:conjugacy}--\ref{gen:certificate} treat the action.
Numbered steps and parenthesised display numbers within the individual
proofs are local unless the section is specified. Write \(Z=\mathcal Z\)
for the matrix of the cyclotomic generator minus one. In the algebraic
arguments \(\Delta\) denotes a determinant.
\input{proofs/parameter}
\input{proofs/cyclic}
\input{proofs/length}
\input{proofs/weights}
\input{proofs/rigidity}
\input{proofs/mixed}
\input{proofs/comparison}
\section{The two base fields and the point representations}\label{sec:points}
We first state the character and presentation assertions for \(F\).
Over \(F'\) replace the ordered pair \((11,19)\) by \((19,91)\),
the two special slope pairs by \((\pm1,\pm1)\) on the respective
axes, and the residual pencil by \(D_{A_*}\). All assertions below
use these substitutions when applied to the second base. We use the
same point names for the common indices. The proof is simultaneous.
Fix topological generators in the order cyclotomic, \(11\), \(19\).
Write \(C,T,U\) for the generators minus one. All slope data below
refer to this single choice. For a finite extension \(M/F\) inside
the tower put \(Y=\widehat{\operatorname{Gal}(M/F)}\), written
additively. Identify its elements with triples in
\((\Q_5/\Z_5)^3\) by a compatible system of roots of unity.
Write \(\A\) for the two pure anticyclotomic axes and \(\B\)
for the following four lines in the subgroup killed by five,
identified with \(\F_5^3\):
\[
 (1,\pm2,0),\qquad(1,0,\pm1).
\]
Here and below, a displayed nonzero triple denotes its span when
we count lines. An exceptional character belongs to an axis or to
one of these four \emph{order-five} lines. We include the origin.
For \(d=11,19\), let \(5^{z_d}\) be the order of the intersection of
\(Y\) with the corresponding axis. Write \(e_d(H)\) for the number of
\(H\)-orbits of the special lines in \(Y\) involving coordinate \(d\).

Every finite subfield \(L\) of \(F_\infty\) can be treated by setting
\(M=LF\) and, up to conjugacy, \(L=M^H\) for a subgroup
\(H\le\Delta\) stabilizing \(Y\). In a sufficiently large full layer
intersect the subgroup fixing \(L\) with the normal 5-group. The
intersection fixes \(M\). A complement in the subgroup is conjugate
to the standard lift of its image \(H\) by Schur--Zassenhaus applied
in the preimage of \(H\). The conjugating element can be taken in
the normal abelian 5-group and preserves \(M\).

\begin{proposition}[Character data]\label{arith:points}
Over a splitting field of characteristic zero the point representation
\(E(M)\otimes\overline{\Q}_5\) has the following decomposition.
\begin{enumerate}
\item At the origin it is \(1^{\oplus2}\oplus\eps_{11}\oplus\eps_{19}\).
\item Each nonzero axial character occurs twice. The opposite
reflection acts on its multiplicity space with signs \(+,-\).
\item Each nonzero character on a special line occurs once, with the
opposite reflection acting trivially. All remaining multiplicities vanish.
\end{enumerate}

\end{proposition}

Put \(h=|H|\) and \(r_0=2+\#\{d:\eps_d|_H=1\}\).
Put \(r(L)=\rk E(L)\). Taking invariants gives
\begin{equation}\label{eq:r}
 r(M^H)=r_0+\frac2h\sum_d(5^{z_d}-1)+4\sum_d e_d(H).
\end{equation}
Indeed an axial orbit with stabilizer of order \(s\) contributes
\(2/s\) and has \(h/s\) elements. Each special line contributes
four dimensions before descent. Its stabilizer fixes them all, so
one copy remains per orbit of lines. In particular both axes have
order \(q\) and all four lines occur at each positive full level.

\begin{proposition}[Ordinary presentation]\label{arith:control}
There is a matrix \(B\in M_4(\Z_5[[C,T,U]])\) with zero constant
term. Its evaluation in \(\Z_5[\operatorname{Gal}(M/F)]\) presents
the Pontryagin dual of \(\Sel_{5^\infty}(E/M)\), compatibly with
the reflections. Both constant modules have characters
\(1,1,\eps_{11},\eps_{19}\). Modulo 5 the linear part, up to
constant changes of bases preserving these characters, is the
matrix \(D\) of \eqref{eq:D} below. Moreover \(E(M)[5]=0\) and
the nullities of \(B\) at finite characters equal the point
multiplicities of Proposition~\ref{arith:points}.
\end{proposition}

Rationalizing the finite presentation splits it into character
components. The Kummer exact sequence
\[
 0\longrightarrow E(M)\otimes\Q_5/\Z_5
 \longrightarrow\Sel_{5^\infty}(E/M)\longrightarrow A(M)\longrightarrow0
\]
therefore gives a finitely generated torsion dual for \(A(M)\), hence
a finite group. Its dual is the torsion submodule of the presented
module since the dual point quotient is free. The absence of
5-torsion identifies the 5-torsion of the middle term with the usual
5-Selmer group by the multiplication-by-five sequence, also with
the local Kummer conditions. Restriction and corestriction give
descent to \(H\)-invariants because \(h\) is a unit at 5.
Consequently the mod-five cokernel dimension less the point rank
counts the cyclic factors of \(A(M)\).

\input{arithmetic/bottom}
\input{proofs/bottom}
\input{arithmetic/lattices}
\input{proofs/control}
\section{Realising the six exceptional lines}\label{sec:realise}
It remains to show that the singular characters predicted by the
residual pencil have exactly the stated multiplicities. The two
axes use point orbits at unbounded conductor. Each of the four
other lines needs just one primitive quintic orbit, but also a
height calculation to prevent further growth. We prove the
propagation test and the lifting argument once for both pairs.
\input{arithmetic/axes}
\input{proofs/axes}
\input{arithmetic/cyclic}
\input{proofs/realization}
\input{proofs/application}
\input{proofs/conjugacy}
\input{proofs/first}
\input{proofs/action}
\input{proofs/transverse}
\input{proofs/certificate}

\appendix
\section{Finite verification and scope}
The archive scripts check finite claims only. Run \texttt{bash replay.sh}
as described in the README. The first two stages recompute the first
table and test the specialised lifting matrices. Further checks cover
the second base, quintic orbits and the seven-point certificate.
The normalisation test recovers both integral matrices, the exponent
map and the two products from the printed inputs.

\subsection*{Formal verification}
The Lean 4 proof of Theorem~\ref{thm:compare} has eight explicit
inputs, listed with their sources below. The seventh includes a lemma
proved here. These inputs add no conjectural assumption to the theorem.
The \href{https://github.com/Tom-MengTong/lean-math-papers/tree/63d13ebbabf00feced47bd965ca764bafea6e3ac/papers/389a1-two-towers}{Lean source and reproduction guide}
are available at commit \texttt{63d13ebbabf0}.

\begin{enumerate}
\item For an integral model of prime discriminant \(p>5\) with
split multiplicative reduction at \(p\), the conductor is \(p\)
\cite[\S0(2), p.~34, and \S\S2, 3, 5]{Tate}. The split torus has
\(p-1\) points over \(\F_p\), so the local factor is
\((1-p^{-s})^{-1}\). Apply semistable modularity
\cite[Theorem~0.4]{Wiles}, \cite{TW}. We use the full \(L\)-series
formulation of \cite[Theorem~A and condition~(2)]{BCDT},
so equality of Dirichlet series gives all Fourier coefficients,
including those at multiples of \(p\). For \(\ell\nmid p\) prime,
the Hecke formula of \cite[p.~2]{BCDT} and
\(a_{\ell m}=a_\ell a_m-\ell a_{m/\ell}\), with nonintegral
indices read as zero, give invariance under the diamond operator
at \(\ell\). These classes generate \((\Z/p\Z)^\times\), giving
the required weight-two form on \(\Gamma_0(p)\).
See also \cite[Props.~1.53, 1.56 and Thm.~3.48]{DDT}.
\item In the good ordinary case at 5 with full 5-adic image, the
cyclotomic Selmer dual is finitely generated and torsion, and its
characteristic series divides the integral analytic series
\cite[\S\S12.5, 16.2, 17.3--17.5]{Kato},
\cite[\S\S2, 3, 6 and Thm.~7.3]{SW}.
Use the full real period and \(\kappa(\gamma)=6\).
Three identifications are made outside Lean. First, restriction
identifies the Selmer direct limit with the Selmer group over the
union. Continuous cocycles and coboundary identities descend by
compactness. For a fixed representative with finite coefficients
the unramified condition suffices away from ramified, bad,
\(5\)-adic and archimedean places \cite[Rem.~4.11, Prop.~4.12]{PRains}.
At each remaining place a local coboundary descends to a finite
level and thus works on a neighbourhood of the given prolongation.
Compactness gives a common layer. Second, boundedness of the
measure gives each Mahler moment as a limit of residue sums.
Third, the dual action precomposes by \(\gamma^{-1}\). Once
cotorsion is known, inversion preserves the characteristic ideal
\cite[Theorem~1.14]{Green}.
\item Given cotorsion and \(E(\Q)[5^\infty]=0\), the ordinary
cyclotomic Selmer group has no proper submodule of finite index
over the Iwasawa algebra \cite[Prop.~4.14]{Green}.
This differs from the control statement used for the six twists.
\item For finite \(p\)-primary coefficients over a totally imaginary
field of degree \(2r\), with the primes over \(p\) included, the
global Euler characteristic is \((\#M)^{-r}\) for the coefficient
module \(M\) \cite[I, Cor.~4.15 and Thm.~5.1]{ADT}.
\item On the 5-primary part of the Tate--Shafarevich group the
Cassels--Tate pairing is antisymmetric and its radical is divisible
\cite[I, Remarks~6.10(b), 6.11 and Thm.~6.13(a)]{ADT}.
The rational origin defines the polarization, so this pairing
is alternating.
\item The main theorem of complex multiplication describes both the
lattice and the action on torsion
\cite[Eq.~(63), Thm.~9.10, Remark~9.15 and Thm.~9.17]{MilneCM}.
Here the reflex norm is the identity and the Artin map is the
inverse of arithmetic reciprocity. For a lattice \(\mathfrak a\)
in \(K\) and a finite id\`ele \(s\), the target lattice is
\(K\cap s\widehat{\mathfrak a}\). The class of \(x\) maps to
that of \(y\) when \(sx-y\in s\widehat{\mathfrak a}\).
Normalizing the target parameter by the pullback of \(dX/(2Y)\)
gives the conjugate short Weierstrass equation with a single
choice of periods for all marked points.
\item For each prime \(q>3\) we use the family of pointed lifts
constructed below and the existence part of
\cite[Tag 0A42]{StacksMorph}. Over \(\Z_q\) the latter algebraizes
a compatible system of maps between the reductions of a proper
source and a separated target of finite type. The formal proof
derives uniqueness, preservation of the origin for pointed systems,
and the assertion that the lifted Frobenius acts on invariant
differentials by a nonzero scalar divisible by \(q\).
See \cite{DeligneOrd} for background on ordinary lifts.
\item For separation alone we also use the middle exactness of
Poitou--Tate for \(E[5]\) over a number field. A restricted family
orthogonal to every global class comes from one global class
\cite[Thm.~4.13(a), its proof and Example~4.17]{PRains}.
The archimedean terms vanish at 5. The formal argument uses
the resulting pairings for a divisibility in
\(\F_5[(\Z/25)^3]\). The written argument proves integral
invariance over \(\Lambda\) in Section~\ref{gen:first}.
\end{enumerate}

Items (1), (4) and (7) describe the formal route. For instance,
the written rank calculation uses a local Euler characteristic.
The first seven suffice for the numerical and abelian group formulas.
Lean checks the deductions from these inputs. Their correspondence
with the literature is checked separately.

\subsubsection*{The family used in (7)}
We use the functoriality of the canonical lift of an ordinary
elliptic curve. We need one family with chosen origins in which
all pointed maps lift compatibly at every level.
The following lemma supplies the family in the seventh input of
\texttt{theoremC\_from\_existence}. Put \(k=\F_q\),
\(O=W(k)=\Z_q\) and \(S_n=\operatorname{Spec}(O/q^{n+1}O)\)
for \(n\ge0\).

\begin{boundedlemma}
There is a single family of pointed towers over the \(S_n\) whose
special fibres include, up to pointed isomorphism, every ordinary
elliptic curve over \(k\) given by a short Weierstrass equation.
Every pointed \(k\)-map between two such special fibres lifts to a
compatible system of pointed maps between the chosen towers.
Each tower is the system of reductions of an elliptic curve over
\(O\) with a pointed Weierstrass model.
\end{boundedlemma}

\begin{proof}
An ordinary elliptic curve has \(q\)-rank one. Its \(q\)-power
torsion group schemes are ordinary by
\cite[Remark~4.1.1]{BorgerGurney}. Choose one quasi-inverse to the
first ghost component equivalence of
\cite[Theorems~5.2.2 and 5.2.3]{BorgerGurney}. For each curve \(E\)
use the restrictions of its image \(L(E)\) to the \(S_n\), with
their origins. The Witt truncation of length \(n+1\) is a surjection
from \(O\) onto a ring of order \(q^{n+1}\), so its kernel is
\(q^{n+1}O\).
These identifications commute with truncation. The counit identifies
the first fibre with \(E\). Take all towers isomorphic to these by
compatible pointed isomorphisms over the \(S_n\).

For a pointed map \(f\) of first fibres and two such isomorphisms
\(u_n,v_n\), the map \(v_0fu_0^{-1}\) is a homomorphism by
\cite[Corollary~2.2]{MilneAV}, since the translation term is zero.
By fullness it lifts. Restrict the lift to \(h_n\) over \(S_n\).
The maps \(v_n^{-1}h_nu_n\) lift \(f\) compatibly, even for zero
and inseparable maps. No preservation of a polarization is required.

For the objects, lift the principal polarization and algebraize
\(L(E)\) by \cite[Corollary~6.1.2 and Theorem~6.2.1]{BorgerGurney},
applied to the constant base \(\operatorname{Spec}(k)\).
The resulting abelian scheme has relative dimension one over the
connected base \(\operatorname{Spec}(O)\). The formal comparison
identifies each chosen level with its base change to \(S_n\),
compatibly with the transition maps and the origins. By
\cite[Theorem~14.8]{ConradEC} there is a Weierstrass cubic with
origin \([0:1:0]\) on a neighbourhood of the closed point.
This neighbourhood is the entire local base. Smoothness makes the
discriminant a unit. For the affine coordinates see
\cite[\S2.2.5, pp.~68--69]{KatzMazurEC}.
\end{proof}

The preceding proof is given on paper. Two alternative Lean
entries construct the presentations level by level. Both take the
canonical lift data and the existence of the algebraization of maps
as inputs. The entry \texttt{theoremC\_from\_bg} also assumes local
cubic presentations. The entry \texttt{theoremC\_from\_artin}
instead constructs the equation from specified linear series over
Artin local rings. Existence of those series remains an input.

\subsubsection*{The determinant weight}
For Theorem~\ref{paramT}(3), the formal proof in \texttt{Det389}
identifies the weight of each
nontrivial cyclic subgroup with the sum of determinant valuations
over the nonsingular generators of that subgroup. The resulting formula holds
for both matrix orientations. The auxiliary development constructs the required
integral branch data from (G1)--(G7) and proves the first-layer
assertion of part~(4) using only (G1), (G3), (G4) and (G7).
The proof of Theorem~\ref{thm:compare} in Lean does not use the
weight identification.

\section*{Use of AI}
AI assistants helped develop the arguments, draft and revise the text,
write and test the programs, and formalize proofs in Lean.
Separate AI sessions reviewed parts of the proofs and compared formal
statements with the manuscript. We report these checks as AI-assisted review only.

\end{document}

%% file: proofs/parameter.tex
\section{A parameter theorem for integral presentations}\label{gen:parameter}
\subsection*{1. The presentations}
Put \(R=\mathbb Z_5[[T,U]]\), \(k=\mathbb F_5\), \(\Gamma\simeq\mathbb Z_5^3\), \(\Lambda=\mathbb Z_5[[\Gamma]]=\mathbb Z_5[[C,T,U]]\), \(\omega_l(S)=(1+S)^{5^l}-1\), \(S^\iota=(1+S)^{-1}-1\). A finite-order character of \(\Gamma\) is identified with the triple \((C,T,U)\) of its values on the three generators minus one. Let \(k^3\) denote the group of characters of order dividing five.

Let \(\mathcal Z\in(T,U)M_4(R)\). For an open subgroup \(H\subseteq5\Gamma\), with \(G=\Gamma/H\) of order \(5^N\) and character group \(Y\supseteq k^3\), set
\begin{fitmath}M_Y=\operatorname{coker}\bigl(CI-\mathcal Z\ \text{on}\ \mathbb Z_5[G]^4\bigr)\simeq\mathbb Z_5^{\,r(Y)}\oplus T_Y,\end{fitmath}
with \(T_Y\) the torsion subgroup, of length \(\ell(Y)\). Replacing \(\mathcal Z\) by its transpose gives the left versions. For \(Y^{(n)}=(\mathbb Z/5^n)^3\) put \(q=5^n\).

Fix \(A\in M_2(k)\) with entries \(a,b,c,d\) in row order, \(\Delta=ad-bc\), and
\begin{fitmath}X_A=\begin{pmatrix}0&0&1&0\\0&0&0&0\\a&b&0&0\\0&0&0&0\end{pmatrix},\quad Z_A=\begin{pmatrix}0&0&0&0\\0&0&0&1\\0&0&0&0\\c&d&0&0\end{pmatrix},\quad D_A=CI-TX_A-UZ_A.\end{fitmath}
Then \(\det D_A=\Phi:=C^4-aC^2T^2-dC^2U^2+\Delta T^2U^2\).

\par\noindent\(\bullet\)\enspace \textbf{(G1)} \(\mathcal Z\equiv TX_A+UZ_A\) modulo \((5,(T,U)^2)\), with \(a=\lambda^2\), \(d=\mu^2\) for some \(\lambda,\mu\in k^\times\).
\par\noindent\(\bullet\)\enspace \textbf{(G2)} \(\mathcal Z(T,U^\iota)\) and \(\mathcal Z(T^\iota,U)\) are each conjugate to \(\mathcal Z(T,U)\) in \(GL_4(R)\).
\par\noindent\(\bullet\)\enspace \textbf{(G3)} \(\mathcal Z(T,0)\) vanishes on the rank-two summand belonging to the factor \(x^2\) of the characteristic polynomial of \(\mathcal Z(T,0)/T\); likewise \(\mathcal Z(0,U)\).
\par\noindent\(\bullet\)\enspace \textbf{(G4)} Each of the two simple eigenvalues \(f_{\tilde\lambda}\) of \(\mathcal Z(T,0)\), with \(f_{\tilde\lambda}\equiv\tilde\lambda T\) modulo \((5,T^2)\) and \(\tilde\lambda\equiv\pm\lambda\), satisfies \(1+f_{\tilde\lambda}(T)=(1+T)^{\tilde\lambda}(1+\omega_1(T)g(T))\) with \(g\in\mathbb Z_5[[T]]\); likewise for \(\mathcal Z(0,U)\) and \(\pm\mu\).
\par\noindent\(\bullet\)\enspace \textbf{(G5)} For each of the four series \(g\), the order of vanishing \(\nu\) of \(g-g(0)\) modulo five is at most two. Let \(\bar\nu\) be the sum of the four values; \(4\le\bar\nu\le8\).
\par\noindent\(\bullet\)\enspace \textbf{(G6)} \(\Delta/a\) and \(\Delta/d\) are nonzero nonsquares in \(k\).
\par\noindent\(\bullet\)\enspace \textbf{(G7)} \(\Phi\) has no zero \((\bar x,\bar y,\bar w)\in k^3\) with \(\bar y\bar w\ne0\).

\(\nu\) does not depend on the lift \(\tilde\lambda\), since \(\omega_1\equiv T^5\) modulo five. (G1) and (G6) imply \(bc\Delta\ne0\): \(d\) is a square and \(\Delta/a\) is not, so \(\Delta\ne ad\).

\subsection*{2. Statement}
\begin{theorem}[Parameter theorem T]\label{paramT} Assume (G1)--(G7) and let \(Y\supseteq k^3\) be finite, \(|Y|=5^N\). The following hold for both orientations. The underlying abelian groups agree by Smith reduction, since the coefficient-of-identity pairing makes the transpose the scalar adjoint.

\par\noindent(1)\enspace Let \(A_T\) and \(A_U\) be the pure character axes, defined by
\(C=U=0\) and \(C=T=0\), respectively. Define
\(5^{l_T}=\#(Y\cap A_T)\) and \(5^{l_U}=\#(Y\cap A_U)\),
counting the trivial character in each intersection. Then \(r(Y)=4+2(5^{l_T}-1)+2(5^{l_U}-1)+16\). In particular \(r(Y^{(n)})=4q+16\).
\par\noindent(2)\enspace \(\dim_kM_{Y^{(n)}}/5=3q^2+1\), so \(T_{Y^{(n)}}\) has exactly \(3q^2-4q-15\) cyclic factors.
\par\noindent(3)\enspace With \(W(Y)\) the sum of \(v_5(\det(CI-\mathcal Z)(\chi))\) over the nonsingular \(\chi\in Y\),
   \begin{fitmath}\ell(Y)=W(Y)-N\,r(Y)+l_T(2+2\cdot5^{l_T})+l_U(2+2\cdot5^{l_U})+32,\end{fitmath}
   \begin{fitmath}\ell(Y^{(n)})=\frac{(800+\bar\nu)(q^2-25)}{120}+166-6q-(8q+48)n.\end{fitmath}
\par\noindent(4)\enspace \(T_{k^3}\simeq(\mathbb Z/5)^{32}\oplus(\mathbb Z/25)^8\).
\par\noindent(5)\enspace Let \(Y_k=\{\chi\in Y:\chi^{5^k}=1\}\) (the \(5^k\)-torsion of \(Y\), not an equal-depth layer) have order \(5^{N(k)}\). Here and in the transfer formula \(k\) as a depth index
denotes an integer. For \(1\le k\le\log_5\exp(Y)\),
   \begin{fitmath}5^{\,N-k-1}T_Y\simeq5^{\,N(k)-k-1}T_{Y_k}.\end{fitmath}
   In particular \(5^{N-2}T_Y\simeq(\mathbb Z/5)^8\): the exponent of \(T_Y\) is \(5^{N-1}\) and exactly eight cyclic factors have this order.

\end{theorem}

For \(\bar\nu=8\) the second formula in (3) is \((101q^2-90q-35)/15-(8q+48)n\), the formula of Theorem B. Part (4) uses only (G1), (G3), (G4), (G7); these already imply \(bc\Delta\ne0\), since \(\Phi(0,1,1)=\Delta\) and, if \(bc=0\), \(\Phi=(C^2-aT^2)(C^2-dU^2)\) vanishes at \((\lambda,1,1)\).

\subsection*{3. The middle degree}

Let \(K\) be any field, \(A\in M_2(K)\), and for odd \(q=2m+1\ge3\) put \(\bar R=K[C,T,U]/(C^q,T^q,U^q)\) with graded pieces \(\bar R_i\).

\textbf{Proposition T1.} Multiplication by \(D_A\colon\bar R_i^4\to\bar R_{i+1}^4\) is injective for \(i<3m\) and surjective for \(i\ge3m\) if and only if \(bc\Delta\ne0\). In that case every \(B'\in M_4(\bar R)\) with zero constant term and linear part \(D_A\) has \(\dim_K\operatorname{coker}B'=3q^2+1\).

\emph{Proof.} \textbf{Necessity.} If \(b=0\), the second and fourth columns of \(D_A\) are supported in rows two and four, so \(D_A\) preserves \(\{x_1=x_3=0\}\) and acts there by a \(2\times2\) pencil not involving \(T\). On \(K[C,U]/(C^q,U^q)\) this pencil maps a space of dimension \(2q\) in degree \(2m\) to one of dimension \(2q-2\), so it has a kernel in degree \(2m<3m\). The case \(c=0\) is symmetric. If \(\Delta=0\), choose \(n\ne0\) with \(An=0\); then \(C^{q-1}(n_1,n_2,0,0)^t\) is a nonzero element of degree \(2m\) killed by \(D_A\).

\textbf{Sufficiency.} Put \(t=T/C\), \(u=U/C\) and
\begin{fitmath}f=1-at^2,\quad h=d-\Delta t^2,\quad g=1-du^2,\quad j=a-\Delta u^2,\quad\phi=f-hu^2=g-jt^2.\end{fitmath}
The row \(w=(c,h,ct,uh)\) satisfies \(wD_A(1,t,u)=(c\phi,d\phi,0,0)\), and \(hj=bc+\Delta\phi\). Hence \(h\) and \(j\) are units of \(\mathcal B=K[t,u]/(\phi)\), and \(\mathcal B\simeq K[t,1/h][u]/(u^2-f/h)\simeq K[u,1/j][t]/(t^2-g/j)\). For a column \(P\) of polynomials of degree at most \(e\) and \(l=\lfloor e/2\rfloor\), the two coefficients of \(wP\) in the basis \(1,u\) have common denominator \(h^l\) and degree of growth at most \(e+2\); in the basis \(1,t\) they have common denominator \(j^{l+1}\) and growth at most \(e\). Here \(\deg h=\deg j=2\) because \(\Delta\ne0\).

Lift a kernel vector of degree \(i<3m\) to a homogeneous column \(x\) and write \(D_Ax=C^qP_1+T^qP_2+U^qP_3\) with \(P_\bullet\) homogeneous of degree \(e=i+1-q\le m-1\). If \(e<0\) then \(x=0\). Otherwise, with \(s_\bullet=wP_\bullet(1,t,u)\), we have \(s_1+t^qs_2+u^qs_3=0\) in \(\mathcal B\). In the first basis multiplication by \(u\) does not increase growth, so the coefficients of \(s_2\) have growth at most \(e+2-q\) and numerators of degree at most \(2e+2-q\le-1\); thus \(s_2=0\). The second basis gives \(s_3=0\) the same way, hence \(s_1=0\). Every left kernel row of \(D_A(1,t,u)\) over \(\mathcal B\) is a multiple of \(w\), so the entries of \(\operatorname{adj}(D_A)P_\bullet\) are divisible by \(\phi\), and after homogenization by \(\Phi\), which is prime to \(C\). Writing \(\operatorname{adj}(D_A)P_\bullet=\Phi Q_\bullet\) gives \(P_\bullet=D_AQ_\bullet\) and \(x\in(C^q,T^q,U^q)^4\).

Writing \(S=\operatorname{diag}(T,U)\), conjugation of \(D_A^t\) by \(\operatorname{diag}(A^t,I_2)\) gives \(D_{A^t}\), and the condition is invariant under transposition. The pairing of \(\bar R_i\) with \(\bar R_{6m-i}\) by the coefficient of \((CTU)^{q-1}\) turns injectivity in degree \(6m-i-1\) into surjectivity in degree \(i\ge3m\). Finally the kernel of \(B'\) has leading terms in degree at least \(3m\), and \(B'\) maps the part of degree \(\ge3m\) onto the part of degree \(\ge3m+1\); hence \(\dim\ker B'=4\dim\bar R_{3m}=3q^2+1\). \hfill\(\square\)

\subsection*{4. Singular characters and the index formula}

Assume (G1). Hensel's lemma applied to \(\mathcal Z(T,Tz)/T\) over \(\mathbb Z_5[[T,z]]\), whose reduction has characteristic polynomial \(x^2(x-\lambda)(x+\lambda)\), gives idempotents \(p_0,p_{\pm\lambda}\) and simple eigenvalues \(F_{\pm\lambda}(T,z)\); similarly near the \(U\)-axis.

\textbf{Lemma T2.} Assume (G4) with \(\nu\le4\). Let \(\zeta\) have exact order \(5^j\), \(j\ge2\), \(\pi=\zeta-1\), \(v(\pi)=1\), and \(C=\zeta^{\tilde\lambda+5m}-1\). Then \(v(C-f_{\tilde\lambda}(\pi))=5+\nu\) if \(m\equiv g(0)\bmod5\), and \(=5\) otherwise.

\emph{Proof.} \(C-f_{\tilde\lambda}(\pi)=(1+\pi)^{\tilde\lambda}\omega_1(\pi)\bigl[((1+\omega_1(\pi))^m-1)/\omega_1(\pi)-g(\pi)\bigr]\), \(v(\omega_1(\pi))=5\), and the bracket equals \((m-g(0))-(g(\pi)-g(0))+O(\pi^5)\). The first term has valuation \(0\) or at least \(v(5)\ge20\); the second has valuation \(\nu\). \hfill\(\square\)

\textbf{Lemma T3.} Assume (G1)--(G7). The singular finite-order characters are: the trivial character (nullity 4); the nontrivial characters on the two axes \(C=U=0\) and \(C=T=0\) (nullity 2, on the zero block); the characters of order five on the four lines \((\pm\lambda:1:0)\), \((\pm\mu:0:1)\) (nullity 1, on a simple line). For characters of order five, (G1), (G3), (G4), (G7) suffice.

\emph{Proof.} Take the order to be \(5^j\) and reduce after dividing by a local uniformizer. If only \(C\) is primitive the matrix is scalar invertible modulo that uniformizer. If both \(T,U\) are primitive use G7. Interchange them if necessary in the remaining case and put \(T=\pi,\ U=\pi z\), with \(v(z)\ge4\). In the integral Hensel splitting the zero block of \(\mathcal Z/T\) vanishes at \(z=0\) by G3, hence is \(zV\). The reduction of the characteristic polynomial of \(\mathcal Z/T\) at \(5=T=0\) is
\begin{fitmath}h^4-(a+dz^2)h^2+\Delta z^2.\end{fitmath}
Put \(h=zw\), divide by \(z^2\) and set \(z=0\). The simple factors contribute \(-a\), giving \(\det(wI-V_0)=w^2-\Delta/a\). By G6 the block \(CI-UV\) has both elementary valuations equal to \(\min(v(C),v(U))\) unless both entries vanish. Indeed after division the leading pair lies in \(k^2\) and is nonzero. The simple branches are fixed separately by \(z\mapsto-z/(1+Tz)\) by G2 and uniqueness, so their linear coefficients in \(z\) vanish. Changing \(U\) from zero thus changes the simple eigenvalues by an element of valuation at least nine. An unmatched slope already gives valuation one. For a matched slope at \(j\ge2\) the axial valuation is at most seven by Lemma T2. At \(j=1\) we have \(U=0\) here and G4 gives precisely the two special lines. \hfill\(\square\)

Part (1) of Theorem T is the sum of the nullities. Part (2) follows from Proposition T1, since \(\mathbb F_5[G]=k[C,T,U]/(C^q,T^q,U^q)\) for \(G=(\mathbb Z/5^n)^3\).

\textbf{Proposition T4.} Assume (G1), (G3), (G4), \(\Delta\ne0\) and the conclusion of Lemma T3 for \(Y\). Then the first formula of Theorem T(3) holds.

\emph{Proof.} Let \(G_i\), \(1\le i\le6\), be the cyclic quotients of \(G\) whose character groups are the two axes in \(Y\) and the four special lines, of orders \(5^{a_i}\). On \(L_J=\mathbb Z_5[J]^4\) use the perfect pairing given by the coefficient of the identity in \(y^tx\); the adjoint of \(B_J=CI-\mathcal Z\) is its transpose. Let \(K_J=\ker B_J\), \(K'_J=\ker B_J^t\), of rank \(r_J\).

(i) By (G3) and (G4) the matrix over an axial quotient is equivalent to \(\operatorname{diag}(0,0,S\varepsilon_1,S\varepsilon_2)\) and over a special quotient to \(\operatorname{diag}(S\varepsilon_1,S\varepsilon_2,0,S\varepsilon_3)\) with units \(\varepsilon_\bullet\). Hence \(M_{G_i}\) is torsion free, \(K_{G_i}\) is the sum of a free \(\mathbb Z_5[G_i]\)-module of rank 2, resp. 1, and invariants, and \(r_i=2\cdot5^{a_i}+2\), resp. 8.

(ii) Choose a constant matrix \(Z_0\) inducing an isomorphism from kernel to cokernel at every singular character. For \(J\in\{G,G_i,1\}\) let \(c_J\) be the valuation of the first nonzero coefficient of \(\det(B_J+tZ_0)\). Bases adapted to \(K_J\) and to \((K'_J)^\perp\) show \(c_J=\ell_J+v(\det\beta_J)\), where \(\beta_J\) is the Gram matrix of \(\langle y,Z_0x\rangle\) on \(K'_J\times K_J\). The factorization of the determinant over characters gives \(c_G=\sum_ic_{G_i}-5c_1+W(Y)\).

(iii) The coset-sum maps \(\iota_i\colon L_{G_i}\to L_G\) identify the amalgamated sum of the \(K_{G_i}\) over \(K_1\) with \(K_G\). Rationally this is the decomposition by characters. Integrally it suffices that the map be injective modulo five. A nonzero kernel would contain a \(G\)-invariant element; modulo the common copy of \(K_1/5\) such an element is \(\sum_iS_i^{q_i-2}u_i\), and invariance gives \(\sum_i\lambda_i\otimes\tilde u_i=0\) in \(k^3\otimes k^4\), where \(\lambda_i\) is the direction of \(G_i\) and \(\tilde u_i\in\ker D_A(\lambda_i)\). For clarity, the asserted tensor independence can be checked before choosing the quotient \(Y\). Put \(X=X_A,\ Z=Z_A\). The four simple vectors are the nonzero-eigenvalue vectors of \(X,Z\). On the right they span the two coordinate pairs \(13,24\), on the left they span \(\langle e_3,ae_1+be_2\rangle,\langle e_4,ce_1+de_2\rangle\). They form a basis in each orientation since \(\Delta\ne0\). Thus the \(C\)-component first kills the four simple coefficients, and the \(T,U\) components kill the two remaining vectors separately. The common bottom copy injects by the group norm, completing the argument. Here the tensor condition follows by applying each generator minus one to the displayed penultimate powers. The image is in the common norm copy, and the coefficient of each norm is exactly the corresponding directional derivative.

(iv) Write \(\iota_{\rm triv}\) for transfer from the trivial quotient
and use the same notation for the opposite kernel. Removing trivial-character components makes the summands of \(K_G\) orthogonal, whence \(\det\beta_G=\det(\beta_G|\iota_{\rm triv}K_1)^{-5}\prod_i\det(\beta_G|\iota_iK_{G_i})\). Since \(\langle\iota_iy,\iota_ix\rangle_G=5^{N-a_i}\langle y,x\rangle_{G_i}\), we get \(v(\det\beta_G)=\sum_i((N-a_i)r_i+v(\det\beta_{G_i}))-5(4N+v(\det\beta_1))\). With \(\ell_{G_i}=\ell_1=0\) and \(r_G=\sum_ir_i-20\) this yields \(\ell_G=W-Nr_G+\sum_ia_ir_i\). \hfill\(\square\)

\textbf{The closed formula.} \(W(Y)\) is a sum of weights over cyclic subgroups, classified by the direction of a generator modulo five:

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccc}\toprule
direction & number of subgroups of order \(5^j\), \(z=5^{j-1}\) & weight \\
\midrule
25 regular & \(z^2\) each & 4 \\
4 special, \(j\ge2\) & \(z^2\) each, one fifth distinguished & \(8\); \(8+\nu\) at distinguished lifts (Lemma T2) \\
2 axial, \(j\ge2\), transverse depth \(a=1,\dots,j-1\) & \(25^{j-a}-25^{j-a-1}\) each & \(2+2\cdot5^a\) (by (G6)) \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

The pure axes, and the four special lines for \(j=1\), are singular and do not enter \(W\). Summing gives 100 for \(j=1\) and \((160+\bar\nu/5)z^2-24z-4\) for \(j\ge2\); with \(N=3n\), \(l_T=l_U=n\), \(r=4q+16\) this is the second formula of Theorem T(3). For \(\bar\nu=8\) and \(n=1,2,3\) it gives 48, 3560, 101312, as in the table of Theorem B.

\textbf{Proof of Theorem T(4).} Here \(r=36\), the number of generators of \(T\) is \(76-36=40\), and \(\ell=100-3\cdot36+12+12+32=48\). Each of the 31 cyclic quotients of order five has torsion-free cokernel: by (i) for the six exceptional lines, and because \(B=S\cdot M(S)\) with \(M(0)\) invertible modulo five on the 25 regular lines. Multiplication by the norm element of a subgroup \(\mathsf N\) of index five factors through the cokernel for \(G/\mathsf N\), so it kills \(T\). The 31 norm elements add up to \(25+6\nu_G\), where \(\nu_G\) is the norm element of \(G\), which kills \(T\) as well. Thus \(25T=0\), and 40 generators with length 48 give \(T\simeq(\mathbb Z/5)^{32}\oplus(\mathbb Z/25)^8\). \hfill\(\square\)

\subsection*{5. The upper filtration}
The cyclic proof in Section~\ref{gen:cyclic} below proves the remaining assertion T(5), under G1--G7. It uses the calculation in Lemma T3, the local forms,
the integral kernel lattice and the residue formula for the torsion
pairing. G2 gives the transverse evenness in reflection coordinates,
G5 bounds the vanishing orders \(\nu\), G6 controls the near-axis block and G7 the regular
directions. Neither T(3) nor Section~\ref{gen:length} is required.
The final assertion of T(5) also uses T(4). In particular this proof covers \(\nu=1\) as well as \(\nu=2\).

\subsection*{6. Normalising the residual pencil}

For \(\mathcal S=\operatorname{diag}(s,t)\), \(R_0=\operatorname{diag}(r_1,r_2)\) and \(P=\operatorname{diag}(R_0,\mathcal S^{-1}R_0)\), direct multiplication gives
\begin{fitmath}P^{-1}D_A(C,sT,tU)P=D_{R_0^{-1}\mathcal S^2AR_0}(C,T,U).\end{fitmath}
At the level of the series ring the two changes are group powers. Choose \(s,t\) to make both diagonal entries one. Now \(\Delta/(ad)\) is 2 or 3 by G6. The value 2 fails G7 at \(C=1,\ T^2=U^2=4\), whereas 3 gives \(2,3,3,1\) at the four pairs of nonzero squares. Thus \(bc/(ad)=3\), and scaling \(r_2/r_1\) gives the representative
\begin{fitmath}A_*=\begin{pmatrix}1&1\\3&1\end{pmatrix}.\end{fitmath}

%% file: proofs/cyclic.tex
\section{Cyclic quotients and transfer of the upper filtration}\label{gen:cyclic}
We work under G1--G7.
Use \(Y\) for a finite character subgroup, \(G=Y^\vee\),
\(N=\log_5|Y|\), \(Y_k=Y[5^k]\),
\(N(k)=\log_5|Y_k|\), \(w=N(1)\), \(n=\log_5\exp Y\).
Let \(M_Y\) be the cokernel of \(B=CI_4-Z\) over \(\mathbb Z_5[G]\)
and \(T_Y\) its torsion. Stars below refer to the transposed matrix.
The \(5\)-rank \(w\) measures the number of independent directions,
not the Mordell--Weil rank.

\textbf{Theorem.} For \(2\le k\le n\), \(w\ge2\), one has
\begin{fitmath}5^{N-k-1}T_Y \simeq 5^{N(k)-k-1}T_{Y_k}.        \qquad\text{(1)}\end{fitmath}
For \(w=3\) this also holds at \(k=1\). In particular the two top
slots \(5^{N-1},5^{N-2}\) throughout a two-direction tower of
exponent at least 25 are determined by its second truncation,
including the possibility of zero multiplicities. The bound
\(k\ge2\) is necessary in general for \(w=2\).

We now prove this assertion, which includes T(5), by taking residues first on cyclic quotients. For \(w=3\) the argument also applies at \(k=1\) because every order-five direction is present.

\subsection*{1. Cyclic quotients}

Put \(R=\mathbb Z_5[[S]]\), \(\omega_i=(1+S)^{5^i}-1\).
On a cyclic quotient of order \(5^j\) write each coordinate as
\((1+S)^d-1\). After choosing a generator we may normalise a unit
exponent to 1. The following description also supplies the list of
singular characters.

\par\noindent\(\bullet\)\enspace Away from the residual quartic, \(B/S\) is invertible. On a pure
  axis the matrix is equivalent to \(\operatorname{diag}(SI_2,0_2)\)
  by G3. These quotients have free cokernel.
\par\noindent\(\bullet\)\enspace At a near-axis direction \((c,1,u)\), let
  \(a=\min(v_5(c),v_5(u))\) with \(1\le a<j\). As in the proof of Lemma T3, split
  \(Z(S,Sz)/S\) at the rank-two zero block. By G3 the restriction
  is \(zV(S,z)\). Substitution of \(z=U/S\) is legitimate since its
  constant term is \(u\in5\mathbb Z_5\). The complementary block
  gives two unit pivots after division by \(S\). The remaining block
  of \(B\) is \(CI_2-UV(S,U/S)\). Both coordinates are divisible by
  \(\omega_a\), with quotients of constant terms \(c'=c/5^a\) and
  \(u'=u/5^a\). Write \(V_0=V(0,0)\bmod 5\). By the calculation in T3,
  \(\det(xI_2-V_0)=x^2-\Delta/a_T\), with \(a_T\) the first diagonal
  parameter. After division of the block by \(\omega_a\), its determinant
  modulo \((5,S)\) is \(c'^2-(\Delta/a_T)u'^2\), nonzero by G6 since
  at least one of \(c',u'\) is a unit. The other axis is identical
  with the diagonal parameters exchanged. Again there is no torsion.
\par\noindent\(\bullet\)\enspace For a special direction take the active exponent to be 1, say
  \(T=S,\ C=(1+S)^l-1,\ U=(1+S)^u-1,\ u\in5\mathbb Z_5\).
  The other choice of active axis works identically. Put \(z=U/S\)
  and split \(Z(S,Sz)/S\) over \(\mathbb Z_5[[S,z]]\) along the
  simple eigenvalue with residue \(l\bmod5\), by Hensel lifting.
  Write that scalar as \(h(S,z)\), the right column as \(r\) and
  the left row as \(b\), normalised by \(br=1\).
  These are formal series, chosen once on the chart. The other three
  entries of \(B\) give \(SI_3\) up to equivalence. By G2, \(h\)
  is unchanged by \(z\mapsto-z/(1+Sz)\), by uniqueness of the
  corresponding simple root. In particular
  \(h(S,z)=h(S,0)+z^2 h_2(S,z)\).
  The remaining entry after substitution is
  \begin{fitmath}C-S h(S,U/S)=\omega_1 H,\qquad H\in R.           \qquad\text{(2)}\end{fitmath}
  Indeed G4 gives divisibility on the axis, and the correction
  \(U^2/S\) is a multiple of \(\omega_1\) since \(\omega_1\mid U\).
  It changes \(H\) modulo five only in degrees at least four.
  Let \(\tilde\lambda\) be the signed integral lift in G4 for this
  branch and \(m=(l-\tilde\lambda)/5\). By G4,
  \begin{fitmath}
  (1+S)^{-\tilde\lambda}H\equiv
  \frac{(1+\omega_1)^m-1}{\omega_1}-g(S)
  \equiv m-g(S)\pmod{(5,S^4)}.
  \end{fitmath}
  Thus \(H\) is a unit unless \(l\equiv\tilde\lambda+5g(0)\pmod{25}\).
  In that class G5 gives \(\operatorname{ord}_S\bar H=\nu\in\{1,2\}\).

The special order-five quotient has free cokernel of rank 8. For
\(j\ge2\) define \(\Psi_j=\omega_j/\omega_1\), and set \(\Psi_1=1\).
Only the last case with nonunit \(H\) contributes torsion. It is
precisely
\begin{fitmath}R/(H,\Psi_j)\simeq(\mathbb Z/5^{j-1})^\nu,             \qquad\text{(3)}\end{fitmath}
embedded by multiplication by \(\omega_1\) in \(R/(\omega_j,\omega_1 H)\).
In fact \(R/(H)\) is free of rank \(\nu\), and in that ring
\(\omega_1\in5R/(H)\), \(\Psi_j=5^{j-1}\) times a unit.
The quotient by the displayed submodule is the free order-five ring.
This also proves that the only singular characters are the trivial one,
the nontrivial pure axes and the special order-five lines. In particular
the nontrivial characters supporting free summands in different
exceptional directions are disjoint.

\subsection*{2. Perfection, projections and the lattice}

Use the coefficient of 1 in the group-ring dot product. This is a
perfect pairing and multiplication by a scalar of the group ring is
self-adjoint. The torsion pairing
\begin{fitmath}[y,x]_Y=\langle y,v\rangle\bmod\mathbb Z_5,\qquad
  Bv=x\quad\text{over }\mathbb Q_5[G],
  \qquad (y,x)\in T_Y^*\times T_Y\end{fitmath}
is well defined and perfect by Smith reduction. For \(D\subseteq Y\)
write \(\pi_D\) for projection to the quotient with character group
\(D\), and \(\iota_D\) for transfer by coset sums. These operations
commute with the matrices and are adjoints, also in the torsion
pairings. Their composite \(\mathcal N_D=\iota_D\pi_D\) acts in the
rational group ring by \(5^{N-\log_5|D|}\) on characters in \(D\),
and by zero elsewhere.

Here are the details needed to pass from surjection on modules to
surjection on torsion. For any \(Y\), take the sublist of the two
maximal nontrivial axial quotients and the four special order-five
quotients that occur. The kernels of \(B\), respectively \(B^t\),
are obtained by amalgamating the kernels of this list over the
bottom \(\mathbb Z_5^4\). If the list is empty use the bottom alone.
For each quotient this kernel is
\(\mathbb Z_5^{4-d}\oplus\mathbb Z_5[G_i]^d\) with \(d=2\) on
an axis and 1 on a special line, by step 1. Its invariants are exactly
the bottom embedded by the norm. The rational assertion follows by
disjoint supports.

For the integral assertion reduce the free amalgam modulo 5. An
invariant modulo the bottom in a regular summand of size \(m\) is
represented by \(X^{m-2}\), \(X=\sigma-1\), since the norm reduces
to \(X^{m-1}\). In the ambient cyclic presentation its penultimate
coefficient \(u_i\) belongs to \(\ker D(\lambda_i)\), where \(\lambda_i\)
is the residual direction. Indeed the differential has zero constant
term and its coefficient of \(X\) is \(D(\lambda_i)\). Reduction of
the embedding of each individual kernel is injective since the
kernel is saturated. For a class represented by \((v_i)_i\) in the amalgam
modulo five, invariance means that for each \(\sigma\in G\) all
\((\sigma-1)v_i\) lie in the respective bottom copies and sum to
zero after identification. Applied to the penultimate powers this gives
\(\sum\lambda_i\otimes u_i=0\). In the normalised block form the
four special kernel vectors are independent. On \(T\) they are
\((1,0,\pm1,0)\), on \(U\) they are \((0,1,0,\pm1)\).
For the transpose the upper pairs are the two rows of \(A\) up to
sign, and the lower entries separate each sign. Thus the cyclotomic
coordinate kills the special terms and the two other coordinates kill
the axial terms. This works for every sublist. Invariants are therefore
just the bottom, on which the norm into the full group ring is injective
modulo five. A nonzero kernel after reduction would contain an invariant
by nilpotence of the augmentation ideal. This proves saturation and
hence the integral assertion by equality of ranks.

Now restrict these kernel lattices to \(H_k=5^kG\), \(k\ge1\).
Only the two long axial regular summands can be nontrivial on \(H_k\).
Their two bottom rank-two summands are complementary when both occur:
modulo five they are \(\ker X,\ker Y_0\) for \(Z_0=TX+UY_0\), and
\(\Delta\ne0\). For the transpose they are complementary coordinate
planes. This follows also by reducing the norm vectors in the
axis splitting at \(S=0\). The bottom in each kernel \(K_i\) is saturated,
since it is \(K_i^{G_i}\) and \(K_i\) is torsion-free.
Choose a bottom basis adapted to the active
summands, split off trivial complements from the inactive quotients,
and amalgamate. The result is a permutation lattice over \(H_k\):
each active regular summand absorbs its own bottom part, and all
other summands are trivial. Its integral dual with the adjoint action
also has free coinvariants.

In particular \((M_Y/T_Y)_{H_k}\) is free, since the free quotient
is dual to the opposite kernel. The right-exact coinvariant sequence,
with \((M_Y)_{H_k}=M_{Y_k}\), now gives
\begin{fitmath}T_Y\twoheadrightarrow T_{Y_k}.
                                                               \qquad\text{(4)}\end{fitmath}
The image is torsion, and every torsion class maps to zero in the free
right-hand quotient. This proof applies to both orientations.

\subsection*{3. A formula in a ring of rank at most two}

Take representatives \(x,y\) in the group ring for a fixed pair of
torsion classes of \(Y\). Their augmentations vanish since the bottom
matrix is zero. Lift them to polynomials in the three variables with
zero constant term. For a distinguished cyclic quotient \(D\) use the
exponents \(l,u\) of step 1 and let \(x_D,y_D\) denote these substitutions
in \(R^4\), before truncation. Then
\begin{fitmath}b x_D=\omega_1 a,\qquad y_D^t r=\omega_1 a^*,\qquad
    F=\frac{aa^*}{1+S}.                                  \qquad\text{(5)}\end{fitmath}
The divisibilities hold because the projected torsion vanishes on the
free order-five quotient in (2). All other summands in the local
splitting are torsion-free. With the same polynomials and integer
exponents one can evaluate at all lower levels.

For \(H=u_H P\), \(P\) distinguished monic of degree \(d\), \(u_H\)
a unit, define
\begin{fitmath}\rho_H(A)=[S^{d-1}]\big(u_H^{-1}A\bmod P\big).\end{fitmath}
Use the unique polynomial remainder. For the estimates involving the varying factors
we use \(d=\nu\) or \(2\nu\). The residue identities also apply
to the auxiliary factors involving \(\Psi_j\). For two such factors one has
\begin{fitmath}\rho_{HH'}(H A)=\rho_{H'}(A),\qquad
 \rho_{HH'}(H' A)=\rho_H(A).                              \qquad\text{(6)}\end{fitmath}
Indeed multiplication of a remainder by the other monic polynomial
puts its top coefficient in the new top degree. No coprimality is
needed here.

For \(j\ge2\) put \(U_j=\Psi_j/5^{j-1}\) evaluated in \(R/(H)\).
The normalised cyclic value is
\begin{fitmath}R_j(l,u)=-\rho_H(F U_j^{-1})\in\mathbb Z_5,\qquad
 [\pi_D y,\pi_D x]_D\equiv 5^{1-j}R_j(l,u)\pmod{\mathbb Z_5}.       \qquad\text{(7)}\end{fitmath}
On \(\ker b\) the block is \(S\) times an invertible matrix.
Since \(x_D\in SR^4\), its component there has an integral preimage
and contributes zero modulo \(\mathbb Z_5\). On the simple summand
solve \(H v=a\bmod\Psi_j\) over \(\mathbb Q_5\).
This gives a rational preimage of \(\omega_1 a\) under the scalar
in (2). The pairing on this component extracts the group coefficient
of 1 in \(\omega_1 a^*v\). For \(g=1+S\) this equals the top coefficient
in the order-\(5^j\) ring of \(\omega_1 a^* v/g\), by cyclically
shifting the \(g\)-basis and using monicity. Cancelling the factor
\(\omega_1\) gives \(\rho_{\Psi_j}(F/H)\). Since \(\Psi_j\) is
invertible modulo \(H\) over \(\mathbb Q_5\), decomposition by these
two factors and (6) give
\begin{fitmath}\rho_{\Psi_j}(F/H)+\rho_H(F/\Psi_j)=\rho_{H\Psi_j}(F)\in\mathbb Z_5 .\end{fitmath}
The right side is integral by preparation. This proves (7), including
the unit factor of \(H\) and the normalising \(1+S\). In the splitting
the input uses the left row \(b\), and the transpose test the right
column \(r\), exactly as in (5).

There is a useful precision fact. In \textbf{any} of the rings \(R/(H)\)
and \(R/(HH')\) used in comparing two distinguished lifts of the same
branch, \(S^4\in5R_{\rm quot}\) because the distinguished degree is
at most four. Hence \(\omega_1\in5R_{\rm quot}\). All these rings are
free over \(\mathbb Z_5\), and
\begin{fitmath}\Psi_j=5^{j-1}U_j,\qquad U_j\equiv1\bmod5,\qquad
 U_j\equiv U_{j-1}\bmod 5^{j-2}\quad(j\ge3).              \qquad\text{(8)}\end{fitmath}
Indeed \(\omega_i\in5^i R_{\rm quot}\) inductively, and the quotient
\(\omega_{i+1}/(5\omega_i)\), meaning the polynomial quotient divided
by 5, equals \(1+2\omega_i+2\omega_i^2+\omega_i^3+\omega_i^4/5\).
The units in (8) are compatible under quotient maps. For the same
exponents, \(R_j(l,u)\equiv R_{j-1}(l,u)\bmod5^{j-2}\).
This precision suffices for (11), since the constant difference occurs
\(5^{w-1}\) times and \(w\ge2\).

\subsection*{4. Summing the last digits}

For a direction of order \(5^{j-1}\) that lifts in \(Y\), there are
\(5^{w-1}\) cyclic lifts of order \(5^j\). Indeed a chosen generator
has a fibre under multiplication by five that is a coset of \(Y_1\),
and the generators in each lift over it form a coset of the same
order-five line. In the active normalisation the final two digits
therefore vary over an affine space of dimension \(w-1\). One can
normalise to active exponent 1 first and remove that line by linear
projection on the last digits.

\textbf{The step \(j\ge3\).} All lifts are distinguished or all are not.
Nondistinguished, regular and near-axis quotients contribute zero
by step 1. Fix a distinguished lift \(l,u\) and write the others as
\begin{fitmath}l'=l+5^{j-1}c,\qquad u'=u+5^{j-1}d,\qquad
 G_0=\Psi_{j-1}.\end{fitmath}
The pairs \((c,d)\bmod5\) form the image of \(Y_1\) under
\((c,t,d)\mapsto(c-\bar l t,d)\) in active-axis coordinates.
Indeed renormalising the active exponent subtracts \(t\) times
\((\bar l,1,0)\), the generator of the kernel line.
Keep the same chart, polynomial lifts and normalisations. Let primes
on \(H,F\) indicate the changed exponents. We claim
\begin{fitmath}H'-H=G_0 A,\quad F'-F=G_0 B_0,\qquad
 A,\ B_0\bmod(5,S^{2\nu})\text{ are linear in }(c,d).   \qquad\text{(9)}\end{fitmath}
In fact the changes of \(C,U\) are \(\omega_{j-1}=\omega_1 G_0\)
times integral series with residues linear in \(c,d\) to the required
order, by \(((1+\omega_{j-1})^c-1)/\omega_{j-1}\).
The change of \(z\) is \((\omega_1/S)G_0\) times such a series.
In (2) the factor \(S\) on \(h\) cancels this denominator. In (5)
each of \(x_D,y_D\) contains \(S\) by zero augmentation, so that a
difference of \(b\) or \(r\) costs no denominator either. The changes
of the polynomial columns are themselves multiples of \(\omega_{j-1}\).
Dividing by \(\omega_1\) gives the factor \(G_0\) throughout. In each
divided difference a second change has order at least
\(5^{j-1}-1\) modulo five before any further division. Products from
(5) after taking out one \(G_0\) have a second factor of order at
least \(5^{j-1}-5\). These orders exceed \(2\nu\), proving (9).

Apply (6) in the ring of the product \(HH'\) and use (8). We get the
\textbf{exact difference}
\begin{fitmath}R_j(l',u')-R_j(l,u)=
 -5^{j-2}\rho_{HH'}\big((U_{j-1}/U_j)(B_0H-FA)\big).     \qquad\text{(10)}\end{fitmath}
Modulo five, \(\rho_{HH'}\) is independent of the lift. Indeed
\(\bar H'-\bar H\) starts at degree \(5^{j-1}-5\ge20\), and the
functional needs only the unit factor of \(\bar H\bar H'\) through
degree \(2\nu-1\) after removing \(S^{2\nu}\). Thus the quotient of
(10) by \(5^{j-2}\) is linear in the last digits modulo five. Its sum
vanishes modulo five on any nonzero direction space over \(\F_5\).
The constant difference between levels in (8) is multiplied by
\(5^{w-1}\). For \(w\ge2\) this proves
\begin{fitmath}\sum_{D:\,5D=D_0} R_j(D)
       \equiv 5^{w-1} R_{j-1}(D_0)\pmod{5^{j-1}} .       \qquad\text{(11)}\end{fitmath}
Here the same chosen lower exponents can be used in (7) at level
\(j-1\), and changing representatives does not change its residue.

\textbf{The step \(j=2,\ w=3\).} For each special line
contained in \(5Y\), all 25 cyclic lifts occur. Lines outside \(5Y\)
give no terms in (12).
Only one cyclotomic digit is distinguished, leaving five lifts
\(u=5d\) with fixed \(l\). Modulo five,
\(z=dS^4+O(S^9)\), and the correction from \(h(S,z)-h(S,0)\)
to \(H\) has order at least 4. Thus \(\rho_H\bmod5\) is independent
of \(d\), since it needs \(H\) only modulo \(S^{2\nu}\).
In (5) each of \(a,a^*\bmod(5,S^\nu)\) is affine in \(d\).
Indeed the change in \(U\) starts with \(dS^5\), the change in the
eigenvectors starts at \(z\), and the columns vanish at \(S=0\).
After division by \(S^5\) the terms quadratic in \(d\) have order at
least four. Finally \(U_2\equiv1\bmod5\). The cyclic value \(R_2\)
modulo five is a polynomial in \(d\) of degree at most two.
Its sum over \(d\in\F_5\) is zero. This proves the required cancellation at
the bottom step, where the order-five quotient has no torsion.

\subsection*{5. From the cyclic sum to the filtration}

Let \(e_j\in\mathbb Q_5[G]\) denote the projector onto characters of
\textbf{exact} order \(5^j\). The following is a group-ring identity checked
at every character:
\begin{fitmath}5^{N-j}e_j=\sum_{|D|=5^j,\ D\ {\rm cyclic}}
                       \left(\mathcal N_D-\tfrac15\mathcal N_{5D}\right).
                                                               \qquad\text{(12)}\end{fitmath}
Each primitive character belongs to exactly one such \(D\) and all
other contributions cancel. Grouping terms over \(D_0=5D\) replaces
the coefficient of its norm by \(-5^{w-2}\), so the expression is
integral for \(w\ge2\). Pair its action with any opposite torsion
class. By adjunction, (7) and (11), the grouped terms are zero in
\(\mathbb Q_5/\mathbb Z_5\). For \(j=2,\ w=3\) use the separate
calculation above. By perfection, \(5^{N-j}e_j\) kills \(T_Y\).

Sum over \(j>k\) after multiplying by \(5^{j-k-1}\). This gives an
identity of endomorphisms on \(T_Y\):
\begin{fitmath}5^{N-k-1}\mathrm{id}
          =5^{N(k)-k-1}\iota_{Y_k}\pi_{Y_k}.\end{fitmath}
By (4), projection is onto torsion in both orientations. Consequently
transfer on torsion is injective by adjunction and perfection.
Taking images proves (1), with the stronger canonical equality
\(5^{N-k-1}T_Y=\iota_{Y_k}(5^{N(k)-k-1}T_{Y_k})\) inside \(T_Y\).
In particular the action on this subgroup factors through the quotient
with character group \(Y_k\). For \(w=2,k=1\) there need not be five
distinguished lifts of a given special line. The failure can actually
occur, as exhibited in Section~\ref{gen:comparison}.

%% file: proofs/length.tex
\section{The integral correction for arbitrary character subgroups}\label{gen:length}
Assume G1--G7. Use Section~\ref{gen:cyclic}, steps 1--2 for notation, the cyclic
forms and the two kernel lattices. Let \(5^{t_T},5^{t_U}\) be the
orders of the pure axial subgroups of \(Y\) (allow \(t_i=0\)).
Write \(b\) for the number of order-five special lines in \(Y\).

\subsection*{1. Rank and weight}

The rank and the torsion length \(\ell\) are
\begin{fitmath}r=4+2\sum_{i=T,U}(5^{t_i}-1)+4b,\qquad
 \ell=W(Y)-Nr+\sum_{i=T,U}t_i(2+2\cdot5^{t_i})+8b.       \qquad\text{(1)}\end{fitmath}
Here \(W(Y)\) sums one weight for \textbf{each nontrivial cyclic subgroup}.
For its primitive generators reduce the direction modulo 5, and use
the following rules.

\par\noindent\(\bullet\)\enspace A regular direction has weight 4.
\par\noindent\(\bullet\)\enspace A pure axis has weight zero. At a near axis of transverse depth
  \(a<j\) with cyclic order \(5^j\), the weight is \(2+2\cdot5^a\).
\par\noindent\(\bullet\)\enspace A special order-five direction has weight zero. For \(j\ge2\)
  take weight \(8+\delta\), with \(\delta=\nu\) on the distinguished
  modulo-25 lift of the active slope and zero otherwise.

Indeed the singular list gives the rank. At a primitive point the
valuation of \(S\) is \(1/(4\cdot5^{j-1})\). In a nonunit distinguished
factor of degree \(\nu\le2\), the initial term of that degree has
valuation strictly below the terms divisible by 5. The cyclic
forms in Section~\ref{gen:cyclic} thus give the stated weights on summing
over the \(4\cdot5^{j-1}\) generators. Weights zero mean omission of
the singular characters from this determinant sum.

\subsection*{2. Correction for the integral lattices}

List the maximal nontrivial pure axial quotients and each special
order-five quotient present. Write their groups as \(G_i\), of orders
\(5^{a_i}\), with kernel ranks \(r_i\). All have free cokernel. Choose
a single constant integral matrix \(D\) inducing an isomorphism from
rational kernel to rational cokernel at each singular character.
Such a matrix exists because each nonvanishing condition defines
a nonempty open set over the splitting field (one can extend an
isomorphism of the two spaces), there are finitely many, and integral
matrices are Zariski dense.

For each group \(J=G,G_i,1\) write \(c_J\) for the valuation of the
first nonzero coefficient of \(\det(B_J+tD)\) on the integral lattice.
Smith reduction gives \(c_J=\ell_J+v_5\det d_J\), where \(d_J\) is the
pairing of the kernel with the opposite kernel using \(D\) and the
coefficient of 1. The opposite kernel is the integral dual of the free
cokernel. If the list has \(m\) entries, rational Fourier decomposition
gives
\begin{fitmath}c_G=W(Y)+\sum_i c_{G_i}+(1-m)c_1 .\end{fitmath}
In each of the two amalgamated bases from Section~\ref{gen:cyclic}, step 2,
use a common bottom basis and integral complements for the quotients.
Over \(\mathbb Q_5\), subtract bottom projections from the complements.
This triangular change has determinant 1. Distinct nontrivial supports
are orthogonal, since inversion preserves each support. The restriction
to each quotient scales the original pairing by \(5^{N-a_i}\) since
coset sums followed by projection multiply by the fibre size. The
bottom restriction scales by \(5^N\). Therefore
\begin{fitmath}v_5\det d_G=\sum_i\big((N-a_i)r_i+c_{G_i}\big)+(1-m)(4N+c_1).\end{fitmath}
This includes the empty list. Subtraction proves (1), using
\(r=4+\sum_i(r_i-4)\), \(r_i=2+2\cdot5^{t_i}\) on axes and \(r_i=8\)
on special order-five quotients.

\subsection*{3. First layer and full second layer}

For \(Y=k^3\) there are 25 regular lines, so \(r=36,\ell=48\).
Eliminating \(C\) gives the mod-five map \(Z^5\) with both variables
truncated at degree five. Its initial ranks at \(0,1,2,3\) are
\(4,8,8,4\) (see \texttt{one-long.cjs}). The first two maps are
injective, the last two surjective, so the actual mod-five dimension
is \(100-24=76\). There are 40 torsion summands. For an elementary
quotient of rank two, summing the six order-five subgroup norms gives
five times the identity plus the full norm. The norms factor through
torsion-free cyclic quotients, so the plane torsion is killed by five.
In rank three the analogous sum over the 31 lines of \textbf{the group}
equals \(30\,\mathrm{id}\) plus the full norm. Each norm factors
through a plane, so \(25T=0\). The first layer thus has multiplicities
\(32,8\). By Section~\ref{gen:cyclic} (1) every quotient with \(w=3\) has
\(5^{N-2}T_Y\simeq(\mathbb Z/5)^8\).

For the full second layer the new weights split as follows.
There are \(25\cdot25\) regular cyclic subgroups of order 25. Each of
the two axes has 24 near lifts of weight 12 and one pure lift.
Each of the four special directions has 25 lifts of weight 8 with
an increment \(\nu\) on five of them. Hence
\begin{fitmath}W=100+2500+576+800+5\bar\nu=3976+5\bar\nu,\qquad
 r=116,\quad \ell=W-696+208+32=3520+5\bar\nu.\end{fitmath}

%% file: proofs/weights.tex
\section{Two perturbation weights at exponent twenty-five}\label{gen:weights}
This is a proof about matrices. The notation G1--G7 is that of
Theorem~\ref{paramT}.

We give a separate finite proof of the ranks. In particular, the lower
bound for the second map uses \textbf{two different weights}. It needs neither
an estimate on the inverse at characters nor an equality of integral
presentations.

\subsection*{1. Statement and conventions}

Let \(R=\mathbb Z_5[[T,U]]\), \(\mathfrak m=(T,U)\), \(k=\mathbb F_5\).
Use order in \(T,U\) throughout, without charging for powers of 5. Write
\(\omega(S)=(1+S)^{25}-1\). Suppose \(Z\in\mathfrak m M_4(R)\).
In the following hypotheses we only constrain its \textbf{reduction} modulo 5.

\par\noindent(1)\enspace After unit changes of the two group generators and constant conjugation,
   the linear part is
   \begin{fitmath}Z_0=\begin{pmatrix}0&S\\SA&0\end{pmatrix},
   \qquad S=\operatorname{diag}(T,U),\qquad
   A=\begin{pmatrix}1&1\\3&1\end{pmatrix}.\end{fitmath}
\par\noindent(2)\enspace On each axis \(X=T,U\), the matrix \(\bar Z/X\) splits over
   \(k[[X]]\) into a zero block of size two and two scalar blocks
   \(f_\lambda(X)/X\) with
   \(f_\lambda(X)\equiv(1+X)^\lambda-1\bmod X^5\),
   \(\lambda=1,-1\).

These conditions follow from G1, G3, G4, G6, G7 by
Section~\ref{gen:parameter}. The change \(X\mapsto(1+X)^s-1\)
multiplies the residue of the exponent by \(\bar s\) and preserves the
axis condition. Its inverse has the same form. Hensel splitting uses the
coprime factors for \(0,1,-1\), followed by G3 on the zero factor.

\textbf{Proposition.} Let \(M\) be the cokernel of \(CI_4-Z\) over the full
group ring with \(C,T,U\) of exponent 25, meaning that each satisfies
\(\omega=0\). With \(m_j\) counting cyclic summands of \textbf{exact}
order \(5^j\) in the underlying \(\mathbb Z_5\)-module,
\begin{fitmath}\dim_k M/5=1876,\qquad m_1=776,\qquad m_2=336.\end{fitmath}
All integral terms above the data specified in 1--2 are allowed. There
is no functional equation, parity, singular-character list, length or
top-exponent assumption in this proposition.

\subsection*{2. Elimination, pairings and the first obstruction}

Put \(D=R/(\omega(T),\omega(U))\). Division in \(C\), with \(C\)
acting by \(Z\), presents \(M\) by
\(P=\omega(Z):D^4\to D^4\). Indeed the relation \(C v=Zv\)
reduces all polynomials to constants and evaluation gives the inverse.
The power series converge since \(T,U\) are topologically nilpotent in
this finite free ring. Use the basis \(T^i U^j\), \(0\le i,j<25\).
The pairing extracting the coefficient of \(T^{24}U^{24}\) in the dot
product is perfect by reduction modulo 5. It takes \(P^t\) to the adjoint.

Write \(K=\ker\bar P,\ Q=\operatorname{coker}\bar P\). Filter the reduced
spaces by decreasing order \(F^e\) (degree at least \(e\)), using the
induced filtrations. Let \(\partial_1:K\to Q\) take a lift to its image
under \(P\) divided by 5, reduced in \(Q\). For
\(K'=\ker\partial_1,\ Q'=\operatorname{coker}\partial_1\), define
\(\partial_2:K'\to Q'\) by choosing a lift with image divisible by 25,
dividing the image by 25 and projecting. Changing the lift by 5 times
another vector changes the second answer by a first image. In Smith
coordinates the two ranks are \(m_1,m_2\). Write a star on spaces for the
transposed presentation, with \(Z^t\), \textbf{not} the parameter \(A^t\).
The pairings \(Q\times K^*,Q'\times K'^*\to k\) are perfect and the two
maps in the opposite orientation are the adjoints. This follows by
pairing the corresponding integral lifts before division.

For the graded computation put
\begin{fitmath}V_e=(k[T,U]/(T^{25},U^{25}))^4_e,\qquad
 d_e=4\max(0,\min(e,24)-\max(0,e-24)+1).\end{fitmath}
The top pairing matches degrees \(e,48-e\).
Let \(P_0:V_e\to V_{e+25}\) be multiplication by \(Z_0^{25}\).
The small rank test in step 6 gives maximal rank for every \(e\). It is
injective for \(e<12\) and surjective for \(e\ge12\). Thus a graded
kernel vector lifts to an actual kernel by cancelling all higher degrees
in succession. This also proves strictness of the image with shift 25,
by equality of dimensions. In particular
\begin{fitmath}K_e=\operatorname{gr}^eK=\ker(P_0|_{V_e}),\qquad
 Q_d=V_d/P_0V_{d-25},\qquad \dim K=\dim Q=1876.\end{fitmath}
The kernel starts at 12 and the cokernel ends at 36. These statements
hold in both orientations.

We will also work before truncation on \(R^4\) and its reduction. Define
three block rows by evaluating \(S^{25}, L(S^5), D_2(S)\), respectively,
at \(Z, T I_4,U I_4\), and call them \(F_0,D_1,D_2\). Here
\begin{fitmath}L(z)=z-z^2/2+z^3/3-z^4/4,\quad
 \omega(S)=S^{25}+5L(S^5)+25D_2(S),\quad D_2(S)=S+O(S^2).\end{fitmath}
The integral expansion follows by the binomial theorem (or
\(\binom{25}{5i}/5\equiv(-1)^{i-1}/i\bmod5\) for \(1\le i\le4\)).
The cokernel of \(\bar F_0\) is \(Q\). Its degree-25 initial row
\((Z_0^{25},T^{25},U^{25})\) is onto in target degrees \(\ge37\).
Its image equals the associated graded image in \textbf{every} degree, since
the initial cokernel already has dimension 1876. Thus if an element in
the image has order \(j\) there is a preimage of order at least \(j-25\).
One subtracts an initial preimage and repeats in the complete power
series module.

For \(x\in F^eK,\ e\ge12\), write a relation
\(\bar F_0 y=0\) with \(y_C\) representing \(x\) and all components of
order at least \(e\). Take the ordinary polynomial representative of
\(x\) and divide the remaining error among \(T^{25},U^{25}\).
There is an integral lift \(\tilde y\) of the same order with
\(F_0\tilde y=0\). Indeed the initial error divided by 5 starts in
degree \(e+25\ge37\), and the onto minors just noted lift to units.
Correct successively by 5 times integral solutions in each degree.
Applying \(F_0+5D_1+25D_2\) now shows that \(\partial_1 x\) is represented
by \(\bar D_1 y\) in \(Q\). Terms in the last two columns of the
integral relation row vanish in \(D\).

In particular \(\partial_1\) shifts by at least 5. Its degree-\(e+5\)
map \(B_e:K_e\to Q_{e+5}\) is computed by the coefficient of \(\epsilon\)
in
\begin{fitmath}(Z_0^{25}+\epsilon Z_0^5)x,\qquad
 T^{25}=-\epsilon T^5,\quad U^{25}=-\epsilon U^5,
 \qquad\text{(1)}\end{fitmath}
followed by projection. Use standard monomials and \(\epsilon^2=0\).
Indeed a leading relation with columns \(x,b,c\) gives
\(Z_0^{25}x=-T^{25}b-U^{25}c\), hence the coefficient
\(Z_0^5x+T^5b+U^5c\). Changes of the lift contribute only the old image.
Write \(L_e=\ker B_e\). The ranks from step 6 are
\begin{fitmath}r_{12},\ldots,r_{21}=4,12,20,28,36,44,52,60,64,68,
 \quad r_e=r_{43-e}
 \qquad\text{(2)}\end{fitmath}
with zero outside \(12,\ldots,31\). The sum is 776. For \(e\le21\)
only \(L_{20},L_{21}\) are nonzero, of dimensions 4 and 8. A graded
rank by itself is only a lower bound.

\subsection*{3. Actual lifts and the product ideal}

In this section work over \(k[[T,U]]\), omitting bars. Write
\((V_C,V_T,V_U)=D_1\). There is a matrix \(V\) such that
\begin{fitmath}V-V_C\in\mathfrak m^{25},\qquad
 T^{25}V\equiv Z^{25}V_T\bmod U^5,\qquad
 U^{25}V\equiv Z^{25}V_U\bmod T^5.                 \qquad\text{(3)}\end{fitmath}
To see this put \(U=Tz\) and split \(Z/T\) along the three scalar blocks
at \(z=0\). The block differences are units. At stage \(h\), conjugation
by \(1+z^hH\) removes the off-diagonal blocks of order \(h\) by division
by the block differences. In the resulting basis each block is
\(s(T)I+zN\). Its fifth and twenty-fifth powers modulo \(z^5\)
are \(s(T)^5 I,s(T)^{25} I\), since the two summands commute.
For the two simple blocks, \(s(T)^{25}\equiv\lambda\bmod T^{25}\)
and
\begin{fitmath}L((Ts(T))^5)\equiv\lambda L(T^5)\pmod{T^{25}}\end{fitmath}
by the axis assumption and the truncated logarithm modulo degree 5.
On the zero block both terms vanish. Thus
\((Z/T)^{25}V_T-V_C\) starts in order \(T^{25}\) modulo \(z^5\),
also after conjugating back. Add to \(V_C\) the terms of this difference
of \(z\)-degree \(h<5\), returning \(T^i z^h\) to \(T^{i-h}U^h\).
They lie in \(\mathfrak m^{25}\cap(T^5)\) and enforce the first
congruence. Multiplication by \(T^{25}\) clears the chart denominator.
The other chart adds a correction divisible by \(U^5\), compatible with
the first. This proves (3).

For \(e=20,21\) and any homogeneous \(v\in k[T,U]^4_{e-20}\), use
\begin{fitmath}y=(TU)^{-5}
 \begin{pmatrix}
 T^{25}V_U-U^{25}V_T\\
 U^{25}V-Z^{25}V_U\\
 Z^{25}V_T-T^{25}V
 \end{pmatrix}v .
 \qquad\text{(4)}\end{fitmath}
The quotients exist by (3). The rows \(F_0\) and \((V,V_T,V_U)\)
kill \(y\) by direct cancellation, without commuting \(Z\) with \(V\).
Therefore \(D_1y\) has order at least \(e+25>36\) and vanishes in \(Q\).
The initial first component \((T^{20}-U^{20})v\) is injective in
these degrees after truncation. This supplies all \(4+8\) required
lifts, also for the transpose.

For clarity, split off degrees \(\le21\) in each kernel and take the
remaining subspaces \(F^{22}K,F^{22}K^*\). The latter pair trivially
under \(\partial_1\) since \(22+5+22>48\). The low inputs span at most
\(\sum_{12}^{21}r_e=388\) images by (4). On high inputs the only tests
are low ones, of which the lifted transpose kernels give zero, leaving
at most 388 dimensions. The graded lower bound attains this upper bound.
Consequently \(\operatorname{gr}K'=\bigoplus L_e\) and
\(\operatorname{gr}Q'=\bigoplus Q_d/\operatorname{im}B_{d-5}\). Indeed
the natural inclusion of the associated graded kernel into the kernel
of the graded map has equal total dimensions, and the image statement
follows as well. The induced pairings between these graded spaces and
their opposite kernels are perfect with complementary degrees \(d,48-d\).

Let \(J=(T^5U^5)\) and \(W=J Q'\), with the filtration induced from \(Q'\).
The key control, for a triple of order at least \(u\), is
\begin{fitmath}F_0y\in J+\mathfrak m^j\quad\Longrightarrow\quad
 D_1y\in J+\mathfrak m^{\min(j-20,25+u)}.              \qquad\text{(5)}\end{fitmath}
Here and below ideals acting on a four-column denote four copies.
Modulo \(U^5\), multiply by \(T^{25}\) and use (3) to get
\(T^{25}D_1y=V_TF_0y+T^{25}(V_C-V)y_C\).
The two orders there are at least \(j+5,50+u\). Interchange \(T,U\).
Together the two monomial conditions imply (5). In particular all of
\(\operatorname{im}\partial_1\) lies in \(JQ\), by \(u\ge12\) and
\(Q_{>36}=0\).

\textbf{No extra product directions.} In degree 24 the first map out of
\(K_{19}\) fills the 60-dimensional product space in \(V_{24}\).
Indeed \(r_{19}=60\), (5) gives containment, and there are no target
relations below 25. Each actual image can be represented inside \(J\)
with the same degree-24 part and all tails of order at least 25. This
uses (5) and the fact that all untruncated relations start at 25. Put
\(N=\mathfrak m^{14}JQ\). These images lie in \(N\) and span it modulo
\(\mathfrak m N\). The first map is \(k[[T,U]]\)-linear by lifting scalars
integrally, so Nakayama gives \(N\subset\operatorname{im}\partial_1\).
Hence \(W\) is generated as a vector space in degrees \(10,\ldots,23\).
There are no hidden higher initial terms. If a product representative
has lower terms killed in \(Q'\), subtract the corresponding actual
first images represented in \(J\), one degree at a time. The residual
product of order at least 24 is already zero. Thus
\begin{fitmath}\dim\operatorname{gr}^d W=4(d-9)-r_{d-5}
 \quad(10\le d\le23),
 \qquad \dim W=224,                                  \qquad\text{(6)}\end{fitmath}
and all other pieces vanish. The dimensions in increasing order are
\begin{fitmath}4,8,12,16,20,24,28,28,24,20,16,12,8,4.\end{fitmath}

Let \(E^*\subset K'^*\) annihilate \(W\), and analogously \(E\) annihilate
\(W^*\). On associated gradeds these are precisely the annihilators
of the monomials divisible by \(T^5 U^5\) in complementary degree.
Indeed containment follows by taking leading terms, and equality by
(6) and the perfect graded pairing. In particular every such graded
test has an actual lift annihilating the \textbf{whole} product space.

\subsection*{4. Two different orders in the second obstruction}

Take \(x\in F^eK'\), so \(e\ge20\) for a nonzero leading term. Use \(y_0\)
as in step 2 and write \(\bar D_1 y_0=\bar F_0 y_1\) with \(y_1\) of order
at least \(e-20\), by the strictness of the untruncated row. Use the
exact integral lift of \(y_0\) and any lift of \(y_1\) of this order.
Applying the integral relation row to \(\tilde y_0-5\tilde y_1\) gives
as a representative for \(\partial_2\)
\begin{fitmath}\frac{D_1\tilde y_0-F_0\tilde y_1}{5}
      +D_2\tilde y_0-D_1\tilde y_1\pmod5.               \qquad\text{(7)}\end{fitmath}
The first term has order at least \(e+5\). The second starts at \(e+1\).
The last has order at least \(e-15\), but (5) first for \(y_0\), then
for \(y_1\) with \(j=e+25\), places it in \(J+\mathfrak m^{e+5}\).
Consequently
\begin{fitmath}\partial_2(F^eK')\subset F^{e-15}Q'\ \cap\
          (W+F^{e+1}Q').                               \qquad\text{(8)}\end{fitmath}
Both estimates have content. We specify the two boundary pairings to
avoid any assumption that a degeneration is flat to second order.

\textbf{Weight 20.} For a leading column \(x_e\in L_e\), extend (1) to
\(\epsilon^3=0\), writing the reduced operator as
\(P_0+\epsilon P_1+\epsilon^2 P_2\). Thus \(P_i\) shifts degree by
\(25-20i\). Choose \(u\in V_{e-20}\) with \(P_1 x_e+P_0 u=0\).
Against a transpose test of order \(63-e\), (7) gives the pairing of
\begin{fitmath}H_e x_e=P_2 x_e+P_1u                                    \qquad\text{(9)}\end{fitmath}
with its leading term. A different \(u\) changes the answer by a first
image. To verify (9), take the degree-\(e\) part of \(y_0\) and the
degree-\((e-20)\) part of \(y_1\), denoted \(s,t\). Write
\(f=(Z_0^{25},T^{25},U^{25}),\ h=(Z_0^5,T^5,U^5)\). Then \(fs=0\),
\(ft=hs\), so \((f+\epsilon h)(s-\epsilon t)=-\epsilon^2 ht\).
The last two block columns vanish in the deformed quotient. Take
\(s_C=x_e\) in standard form. The first correction \(-t_C\) may itself
need reduction. The resulting second correction is hit by \(P_0\) and
pairs to zero. This leaves exactly the degree-\((e-15)\) part of (7).
For sums of the two input orders exceeding 63 the pairing vanishes.

\textbf{Weight 24.} Against tests in \(E^*\) the whole product term disappears.
For orders \(e,47-e\) only the degree-\((e+1)\) part of \(D_2 y_0\)
contributes. This equals, modulo \(P_0\), the coefficient \(J_e x_e\) of
\(\tau\) in
\begin{fitmath}(Z_0^{25}+\tau Z_0)x_e,\qquad
 T^{25}=-\tau T,\quad U^{25}=-\tau U,\quad \tau^2=0.     \qquad\text{(10)}\end{fitmath}
Indeed this is the same relation computation as (1) with the row
\((Z_0,T,U)\). Pairings with these annihilator tests vanish when the
orders sum to more than 47. The same statements apply to the transpose.

\subsection*{5. The second rank}

Write \(H=F^{24}K'\), and \(H^*=F^{24}K'^*\). The four lower degrees
\(20,21,22,23\) have dimensions \(4,8,16,28\), summing to 56, in both
orientations. By (8) the restriction to \(H\times H^*\) factors through
the product space on the output side, since \(25+24>48\). It has rank
at most 224. Its radical on the test side contains \(H^*\cap E^*\),
and on the input side \(H\cap E\). Adjoining all low inputs and tests
gives the upper bound \(224+56+56=336\).

For the reverse bound, apply (9) on \(H\times H^*\) to pairs of orders
\(e,63-e\). In order \(e=25,\ldots,38\) the ranks are
\begin{fitmath}4,8,12,16,20,24,28,28,24,20,16,12,8,4.\end{fitmath}
The end pairs \(24,39\) and \(39,24\) give zero. Pick nonsingular
minors at each boundary and lift. The zeroes for sums \(>63\) make
the combined minor triangular after reversing one order. This gives
rank 224. Now pair the low inputs with \(H^*\cap E^*\) using (10).
For \(e=20,21,22,23\) and opposite orders \(27,26,25,24\) the ranks
are respectively \(4,8,16,28\). The graded tests lift by step 3, and
the zeroes for sums \(>47\) give rank 56. Use the transpose for the
other 56. In block form, ordering the two sides by low vectors,
the high minor, and the chosen high annihilator vectors, we have
\begin{fitmath}\begin{pmatrix}
 *&*&B\\ *&A&0\\ D&0&0
 \end{pmatrix},
 \qquad A\in GL_{224}(k),\quad B,D\in GL_{56}(k).\end{fitmath}
The zero blocks are actual zeroes by (8). In particular independence
does not require the two initial forms to occur at the same weight.
This proves the proposition.

\subsection*{6. Reproducing the finite ranks}

In \texttt{comparison/}, run \texttt{node graded.cjs} with no packages. All entries are in \(k\).
This is a finite computational proof of the displayed small ranks,
not a computation on a guessed lift of \(Z\). The following algorithm
specifies it independently of the code.

\par\noindent\(\bullet\)\enspace Index \(V_e\) by the exponent \(j\) of \(U\) in increasing order and
  the four column indices. If \(Z_0=TX+UY\), generate the coefficient
  arrays of \(Z_0^n\) by \(A_{n,j}=XA_{n-1,j}+YA_{n-1,j-1}\), with
  \(A_{0,0}=I_4\). Do this also with \(X^t,Y^t\).
\par\noindent\(\bullet\)\enspace In weight \(w=20\) or 24, for each input monomial multiply by the
  terms of \(Z_0^{25}\) and of the perturbation \(Z_0^{25-w}\) with
  perturbation index 0 and 1 respectively. As long as a resulting
  exponent is at least 25 subtract \(w\) from it, negate the term and
  increase the perturbation index by one. Collect the requested index.
  In this way second-order reduction of \textbf{both} variables is included.
\par\noindent\(\bullet\)\enspace Compute the kernel of \(P_0\) at each order as a basis matrix \(k_e\)
  and check its dimension against \(\max(0,d_e-d_{e+25})\).
  Project the kernel of the block row
  \([P_1 k_e\ \ P_0|_{V_{e-20}}]\) to \(V_e\) by the first coordinates
  followed by \(k_e\). Independent columns give \(L_e\) together with
  a simultaneous choice of \(u\) in (9). The rank loss from \(k_e\)
  is (2).
\par\noindent\(\bullet\)\enspace Extract degree 48 by reversing the monomial order, preserving the
  column index. Pair the product monomials with each \(L_e\), taking
  the kernel on the latter side for the annihilator. Pair (9) with
  the opposite \(L_{63-e}\), and (10) with the opposite annihilator
  at \(47-e\). Row reduction with nonzero pivots gives the ranks in step 5.
  All four lists and the degree-24 span in step 3 are asserted by the code.

The second parameter run, in the unnormalised first example, is a
consistency check. It is not a second independent proof of the theorem.

%% file: proofs/rigidity.tex
\section{Branch orders and the five multiplicities}\label{gen:rigidity}
Here \(T_Y\) is the \(\mathbb Z_5\)-torsion in the specialized cokernel,
\(m_i\) counts summands of \textbf{exact} order \(5^i\), and
\(N_i=\sum_{j\ge i}m_j\). We give separate conclusions for general
presentations, self-dual data and our two arithmetic instances.
No equality between the integral matrices is assumed.

\subsection*{1. Exact dependence on the four orders}

\textbf{Theorem.} For every presentation satisfying G1--G7, at
\(Y^{(2)}=(\mathbb Z/25)^3\),
\begin{fitmath}(m_1,m_2,m_3,m_4,m_5)=(776,336,528-5\bar\nu,112+5\bar\nu,8),
 \qquad m_j=0\ (j>5).                                   \qquad\text{(1)}\end{fitmath}
Here \(\bar\nu\) is a sum, not an average. There are exactly three
possible ordered lists.

\textbf{Proof.} By Section~\ref{gen:weights} the mod-five dimension
is 1876 and the first two multiplicities are 776, 336. The inputs from
T, also derived in Section~\ref{gen:length} and Section~\ref{gen:cyclic},
are the rank \(116\), length \(3520+5\bar\nu\) and
\(5^4T_{Y^{(2)}}\simeq(\mathbb Z/5)^8\). Thus
\begin{fitmath}N_1=1760,\qquad N_2=984,\qquad N_3=648,\qquad N_5=8,\quad N_6=0.\end{fitmath}
Subtracting these four nonzero terms from the length gives
\(N_4=120+5\bar\nu\). Take differences. Reflection gives the indicated alternatives in step 2.

For any finite \(Y\supseteq Y^{(2)}\) of size \(5^N\), T at \(k=2\) now gives
\begin{fitmath}5^{N-3}T_Y\simeq 5^3 T_{Y^{(2)}}
 \simeq (\mathbb Z/25)^8\oplus(\mathbb Z/5)^{112+5\bar\nu}.       \qquad\text{(2)}\end{fitmath}
Only the two highest orders at such \(Y\) are specified here.

\subsection*{2. A single cyclic test on each branch}

Write \(1+f(S)=(1+S)^\lambda(1+\omega_1(S)g(S))\) with
\(\omega_j(S)=(1+S)^{5^j}-1\). In this section \(\lambda\) is an integral
lift of the corresponding simple slope. In the group of cyclic
characters with active coordinate \(S\), take the other anticyclotomic
coordinate zero and the cyclotomic coordinate \((1+S)^l-1\), where
\begin{fitmath}l=\lambda+5c,\qquad c\equiv g(0)\pmod5 .\end{fitmath}
Changing the lift of \(\lambda\) by \(5t\) changes \(g\) modulo
\((5,S^5)\) by \(-t\), leaving \(l\bmod25\) and the first nonconstant
order \(\nu\le2\) unchanged. On this slice the selected entry is a
unit times
\begin{fitmath}\omega_1 H,\qquad H=g-\frac{(1+\omega_1)^c-1}{\omega_1},
 \qquad \operatorname{ord}_S\bar H=\nu.\end{fitmath}
The other three entries are \(S\) times units. This uses the direct
splitting on the axis and the distinct slopes. The group at order 25
has free rank 8. Indeed multiplication by \(\omega_1\) identifies the
kernel of the projection of the last summand to the order-five ring
with
\begin{fitmath}\mathbb Z_5[[S]]/(H,\omega_2/\omega_1).\end{fitmath}
In the quotient by \(H\), free of rank \(\nu\) by preparation,
\(S^2\in5R_H\), so \(\omega_1\in5R_H\) and
\(\omega_2/\omega_1=5\cdot\text{unit}\). The kernel is therefore
\((\mathbb Z/5)^\nu\), exactly the torsion. Equivalently the order of
the sliced determinant modulo five is \(3+5+\nu=8+\nu\).

The reflected branch has the same \(\nu\). In fact G2 gives the opposite
branch by \(S\mapsto S^\iota=(1+S)^{-1}-1\), and the chosen slice becomes
the slice of slope \(-l\). This preserves the order of the determinant
and identifies the unique lift with order greater than 8. Thus
\(\bar\nu=2(\nu_T+\nu_U)\in\{4,6,8\}\).

\subsection*{3. Two sufficient conditions for the rigid value}

Each of the next conditions suffices \textbf{on its own} for \(\bar\nu=8\).

\par\noindent\(\bullet\)\enspace On the distinguished order-25 cyclic quotient of each axis, the
  torsion admits a perfect alternating pairing as a finite abelian
  group. One sign per axis suffices by reflection. Its dimension in step 2
  is even, forcing \(\nu=2\).
\par\noindent\(\bullet\)\enspace With \(F=\det(CI-Z)\) one has
  \(F(C^\iota,T^\iota,U^\iota)=uF(C,T,U)\) for a unit \(u\), even just
  \textbf{modulo five}. The initial form is homogeneous of degree four and
  nonzero, so \(\bar u(0)=1\). Restrict to any slice in step 2. Inversion
  commutes with group powers. A series of order \(8+\nu\) changes its
  leading coefficient by \((-1)^{8+\nu}\). Hence \(\nu\) is even.

 The second test does not require a lift of a pairing or an identification
of higher Fitting ideals. We do not deduce it from G2, which reflects
the two anticyclotomic variables and leaves \(C\) fixed. The first test
uses only cyclic torsion. Even multiplicities at the full field alone
do not distinguish the three possibilities.
\subsection*{4. Sharpness for abstract matrices}

All three values occur with the \textbf{same integral linear part}. In
\(\mathbb Z_5\) take \(A=(1,1;3,1)\), and write the corresponding linear
matrix as \(TX+UY\). For \(D=X,Y\) one has \(D^3=D\), so
\(P_{D,\pm}=(D^2\pm D)/2\) are orthogonal projectors onto the two
simple lines of that axis. For \(i=T,U\) select independently
\(n_i=1,2\), put
\begin{fitmath}f_i(S)=(1+S)(1+\omega_1(S) S^{n_i})-1,\quad
 Z=\sum_{(i,D)=(T,X),(U,Y)}
       (f_i(i)P_{D,+}+f_i(i^\iota)P_{D,-}).\end{fitmath}
Each \(f_i\) has derivative 1 at zero. Thus the linear part is
\(TX+UY\) in every case. Flipping the sign of the third basis vector
interchanges the two \(X\)-projectors and fixes \(Y\), and the fourth
basis vector does the reverse. The zero blocks vanish on the axes.
For the negative sign take exponent \(-1\) and
\(g=- (S^\iota)^{n_i}/(1+\omega_1(S))\). Hence G1--G5 hold, and
G6--G7 follow from the residual calculation. The resulting lists are

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccccc}\toprule
\(\bar\nu\) & \(m_1\) & \(m_2\) & \(m_3\) & \(m_4\) & \(m_5\) & length \\
\midrule
4 & 776 & 336 & 508 & 132 & 8 & 3540 \\
6 & 776 & 336 & 498 & 142 & 8 & 3550 \\
8 & 776 & 336 & 488 & 152 & 8 & 3560 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

These are abstract examples, with no claim that an elliptic curve
realizes the first two.

%% file: proofs/mixed.tex
\section{Two directions of order twenty-five and one of order five}\label{gen:mixed}
We compute the first obstruction for each of the 31 planes. The only machine checks are over
\(\mathbb F_5\) in \texttt{mixed.cjs}. The result applies to arbitrary
lifts of the normalised pencil satisfying the two residual conditions
in Section~\ref{gen:weights}, step 1. In particular we do \textbf{not} assume
that the quartic over \(\mathbb Z/25\) agrees for two different towers.

\subsection*{1. Elimination and result}

Write \(k=\mathbb F_5\), and let \(D(q)\) be the linear matrix
\(CI-Z_0\) evaluated at \(q=(C,T,U)\). Index the group of characters
by a plane \(V\) of long directions in \(k^3\), with all short
directions present. The group has type \((25,25,5)\). In the order
\(0<1<2<3<4\) list projective points by their representatives with
first nonzero entry 1. In lexicographic order take the first
\(x\in V\) with \(D(x)\) invertible, the first \(y\in V\setminus kx\),
and the first \(z_0\notin V\). Use these as columns of exponents of
group coordinates \(R,S,J\), respectively. Thus a coordinate with
row \((a,b,c)\) becomes \((1+R)^a(1+S)^b(1+J)^c-1\).
Variables \(R,S\) have exponent 25 and \(J\) has exponent 5.
Changing the lifts of the long columns by multiples of 5 leaves the
character group unchanged. Write \(a,b\) for the number of axial and
special lines in \(V\).

\textbf{Proposition.} The mod-five dimension is 476. The multiplicity of
order five is given by the last column. \(L_e\) below denotes the kernel
of the leading long obstruction on the graded kernel, \(c\) is an
extension rank, and \(r_{ij}\) is a short rank. The numbers \(R_1\)
and \(m_1\) are ranks, not lengths.

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccccc}\toprule
\(ab\) & number & \(R_1\) & \(\dim L_2,\dim L_3,\dim L_4\) & \(c\) & \(r_{25},r_{34},r_{43},r_{52}\) & \(m_1\) \\
\midrule
00 & 8 & 352 & 0,0,0 & 0 & 0,0,0,0 & 352 \\
01 & 8 & 270 & 0,1,5 & 4 & 0,0,0,0 & 270 \\
02 & 4 & 188 & 0,2,10 & 8 & 0,2,2,0 & 192 \\
10 & 4 & 176 & 2,6,10 & 4 & 0,0,0,0 & 176 \\
11 & 4 & 94 & 2,7,15 & 8 & 2,4,4,2 & 106 \\
12 & 2 & 0 & 4,12,20 & 8 & 4,12,12,4 & 32 \\
20 & 1 & 0 & 4,12,20 & 8 & 4,12,12,4 & 32 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

First multiply the matrix after the coordinate change on the \textbf{left}
by the inverse of its integral linear coefficient of \(R\). This is
invertible by the choice of \(x\). Denote the resulting matrix by \(B\).
Eliminate \(R\) before imposing its truncation. The constant columns
form a basis over \(\mathbb Z_5[[S,J]]\), and \(R\) acts by a matrix
\(Z'\in(S,J)\). Here is one justification that also identifies the
determinants used below. Modulo \((S,J)\) \(B\) is
\(R\) times a unit matrix, so division of any column by this matrix
has a unique quotient and constant remainder. Lift on each
\((S,J)^n/(S,J)^{n+1}\) and pass to the limit. Applying division to
\(R I\) therefore gives \(RI-Z'=B Q\) with \(Q\) invertible and
\(Q(0,0,0)=I\), by the initial left normalisation. In particular
the determinants differ by a power series unit. Modulo five the
linear terms of \(Z'\) are \(SP+JQ_0\), where
\begin{fitmath}P=-D(x)^{-1}D(y),\qquad Q_0=-D(x)^{-1}D(z_0).\end{fitmath}
Our integral operator is \(\omega_2(Z')\) on four copies of the
ring truncated by \(\omega_2(S),\omega_1(J)\), where
\(\omega_i(X)=(1+X)^{5^i}-1\).

\subsection*{2. Two shifts and a pairing}

Over \(k\) work in \(k[S,J]/(S^{25},J^5)\) and use the coefficient of
\(S^{24}J^4\) as perfect pairing. The degree-25 initial map is
\((SP+JQ_0)^{25}\). For source degrees \(0,1,2,3\) it has ranks
\(4,8,8,4\), checked for every plane. Thus the first two slices are
injective and the last two surjective. As in Section~\ref{gen:weights}, step 2
kernels and images lift strictly. The mod-five cokernel has dimension
\(500-24=476\). Its dual is the transpose kernel. The kernel \(K\)
starts in degree 2 and the cokernel ends in degree 26.

From now on bars are omitted for reduced matrices. For
\(X\in F^eK\), \(e\ge2\), choose standard representatives in \(J\)
and a relation
\begin{fitmath}(Z')^{25} X=S^{25} p+J^5 q,\qquad
 \operatorname{ord}p\ge e,\quad \operatorname{ord}q\ge e+20,
 \quad \deg_J p<5.                                      \qquad\text{(1)}\end{fitmath}
Division by the two monomials gives these bounds. The untruncated row
\(((Z')^{25},S^{25},J^5)\) is onto in initial target degrees at least 27
with the corresponding shifts. The same iterative correction as in the
full-layer proof lifts (1) to an exact integral relation of these
orders, without requiring standard representatives for the corrections.
Thus the first obstruction is represented by
\begin{fitmath}L((Z')^5)X - L(S^5)p - L(J)q,\qquad
 L(t)=t-t^2/2+t^3/3-t^4/4.                              \qquad\text{(2)}\end{fitmath}
The two long terms have minimum order \(e+5\). The last has minimum
order \(e+21\). The induced degree-\((e+5)\) map on the graded kernel
is calculated by perturbing the initial operator by
\(\epsilon(SP+JQ_0)^5\), with \(S^{25}=-\epsilon S^5,\ J^5=0\),
\(\epsilon^2=0\), and projecting to the initial cokernel.
Write \(R_1\) for the sum of these ranks and \(L_e\) for the graded
kernels. By adjunction the two input degrees at the boundary add to
\(28-5=23\).

The critical point is to lift \(L_e\) for \textbf{low} \(e=2,\ldots,11\) so
that the long terms together have order at least \(e+25\), beyond the
cokernel. Only for these lifted columns will we use the short pairing.
A calculation of the rank of the first perturbation alone would, for
example, predict zero instead of 32 in the last two rows.

\subsection*{3. Lifting on the chart}

Set \(J=Sz,\ M=Z'(S,Sz)/S,\ M_0=P+zQ_0\). Work temporarily over
\(A=k[[S]][z]/z^5\). The conditions on an initial column \(S^e v(z)\)
of \(L_e\) for \(2\le e\le11\) are exactly
\begin{fitmath}\deg_z v\le e,\qquad \deg_z(M_0^{25}v\bmod z^5)\le e,\qquad
 (M_0^5-M_0^{25})v=0\ \bmod z^5.                       \qquad\text{(3)}\end{fitmath}
The first two conditions restore \(X,p\) to power series in \(S,J\).
There are no target relations in degree \(e+5\) after truncating \(J\)
in this range. Let \(E_0\) denote the last kernel without the degree
conditions, so \(E_0=L_4\). We first show that all of \(E_0\) lifts,
before imposing restoration, to vectors killed modulo \(S^{25}\) by
\begin{fitmath}\mathcal B=L(S^5 M^5)-L(S^5) M^{25}.                  \qquad\text{(4)}\end{fitmath}

Split \(M\) by the coprime factors of the characteristic polynomial of
\(P\), over the complete local ring, with projectors also available
before quotienting by \(z^5\). The eigenvalues in \(k\) correspond to
the exceptional lines \(\lambda x+y\) in \(V\), since \(x\) is regular.
All other factors give no kernel in (3), by the roots of \(u^5-u^{25}\).
The pure axes have multiplicity two and kernel dimension two. A special
line is simple except when \(V\) is tangent at that line, when it is a
double root with kernel dimension one. These facts follow by restricting
the normalised quartic
\(C^4-C^2T^2-C^2U^2+3T^2U^2\) to the plane. At an axis the quadratic
tangent cone has no rational direction of vanishing. At a special point
the tangent plane is \(C=\pm T\) or \(C=\pm U\), and restriction gives
a nonzero scalar times the product of two squares. This is exactly
type 11. The simple eigenvalue calculations below concern the other
types too.

For a \(k\)-root \(\lambda\), let
\(\alpha(S)=((1+S)^{\tilde\lambda}-1)/S\) for an integral lift, and
write \(N=M-\alpha I\) on that block. By the truncated logarithm
\begin{fitmath}L(S^5\alpha^5)-L(S^5)\alpha^{25}=O(S^{25}).\end{fitmath}
Thus (4) on this block is, modulo \(S^{25}\), a multiple of \(S^5 N^5\)
by a commuting matrix. At \(z=0\) we have

\par\noindent\(\bullet\)\enspace \(N\in S^4\) on a simple or axial block,
\par\noindent\(\bullet\)\enspace \(\det N\in S^4\) on the tangent block.

Indeed substitute \(R=S\alpha,J=0\) in the original matrix, divide by
\(S\) and reduce modulo \(S^4\). The row exponents then describe the
corresponding exceptional line modulo five, since exponent changes by
multiples of five have order at least five in \(S\). On the pure axis
the two-dimensional zero block vanishes, and on a special line the
appropriate simple branch agrees through degree four. The other
invariant factors of this specialised matrix are units. The same
statements hold for \(RI-Z'\) by the unit change of basis. In the
axial case the residual block is semisimple of size two, so every
entry of the complementary two-by-two block is zero modulo \(S^4\).
These deductions can also be made by eliminating the unit minors.

On a simple block \(N^5\in S^{20}A\). On an axial block write
\(N=S^4 B+zD\). Although these matrices need not commute, the
summands of \(N^5\) with both types of factors need attention.
For an axis one may take the column lifts \(x,y\) so that its
direction is the \textbf{exact} pure axis at \(J=0\), by lifting that line
as a basis vector and changing the basis back. For two axes do this
simultaneously. More explicitly, write the line as \(\lambda x+y\).
With one axis choose any lift of \(x\) and set \(y=u-\tilde\lambda x\)
for a suitable nonzero axial vector \(u\). With two, solve both equations
for \(x,y\) using the unit difference of the two slopes. This does not
change the finite subgroup or initial pencil. G3 now gives \(N(S,0)=0\)
on the axial block, so \(N^5=0\bmod z^5\). Here only the \textbf{residual}
zero-block assertion is used.

For the tangent block, Cayley--Hamilton gives
\begin{fitmath}N^5\big(N^5-(\operatorname{tr}N)^5 I\big)
       =-(\det N)^5 I\in S^{20}M_2(A).\end{fitmath}
At \(S=0\), \((\operatorname{tr}N)^5=0\) in \(k[z]/z^5\).
The other axial block contributes 10 dimensions to \(E_0\), and
the rank computation gives \(\dim E_0=15\). On the tangent block
\(M_0^{25}=\lambda I\bmod z^5\) since \(N^2\) vanishes modulo
\((S,z)\). Thus \(N^5|_{S=0}\) on the ten-dimensional space has rank
five and square zero. Its image equals its kernel. Lifting five
independent image columns by \(N^5-(\operatorname{tr}N)^5I\)
therefore gives the required lifts for (4). This deals with the
nonsemisimple root.

For restoration, only an initial degree \(e=2\) can require a further
choice. In degree 3 we must kill the two coefficients of \(z^4\)
in \(X\) and \(p=M^{25}X\bmod z^5\), each a four-vector. We may add
\(S^3\) times any lift just constructed. The rank \(c\) of
\begin{fitmath}E_0\longrightarrow k^4\oplus k^4,\qquad
 v\longmapsto ([z^4]v,[z^4]M_0^{25}v)\end{fitmath}
is 8 whenever \(L_2\ne0\), except in type 10. In that type there
is just the axial block at eigenvalue zero with our choice of \(x,y\).
It has \(M^{25}=0\bmod z^5\) after exact alignment. The first
projection alone has rank four, which suffices. Degree 4 and higher
are unrestricted. These procedures work for \(M^t\) too. This
constructs the desired lifts of all low \(L_e\). The long part of
(2) has order at least \(e+25\) by (4), since reduction of
\(M^{25}X\) modulo \(z^5\) is \(p\).

\subsection*{4. The remaining finite pairing}

Take complements in the low degrees to \(L_e\) and lift arbitrarily
to \(K\). The pairing of these complements against high transpose
vectors of order at least 12 has full row rank
\(\sum_{e=2}^{11} r_e\), where \(r_e\) denotes the long rank in
degree \(e\). Indeed at order sum 23 the initial ranks are attained
and beyond this sum the pairing vanishes. High against high is zero.
The low lifts of \(L_e\) pair trivially against all high vectors by
the shift 21. The transpose has the same properties. Eliminating the
matched low/high blocks therefore adds exactly \(R_1\) to the rank,
leaving the actual low-kernel pairing unchanged. To see this directly,
a low-kernel input can be made orthogonal to all complementary low
tests by adding high inputs. These additions do not affect its values
on low-kernel or high tests. The unused high vectors give only radical
directions.

For the chosen low lifts the remaining pairing on \(X,Y\) is
\begin{fitmath}-[S^7 z^8]\,\frac{L(Sz)}{Sz}\ Y^t M^{25}X.             \qquad\text{(5)}\end{fitmath}
Here \(M\) is used \textbf{before} reduction modulo \(z^5\), while \(X,Y\)
are the restored representatives with \(z\)-degree below five.
Indeed (1) gives
\(q=S^{20}(M^{25}X-p)/z^5\). Extract \(S^{28}z^4\) in the last
term of (2) after multiplication by \(Y^t\). The term with \(p\)
cannot contribute because a series restored to \(S,J\) has no
monomial \(S^7z^8\). This also proves vanishing if \(e+e'>7\).
At \(e+e'=7\) the resulting pairing is just
\begin{fitmath}-[z^8]\,w^t M_0^{25}v\qquad(v\in L_e,\ w\in L_{e'}^*).\end{fitmath}
Its four ranks are in the table. They are a simultaneous lower bound
by triangularity.

\textbf{Single block cancellation.} If the two chosen lifts modulo \(z^5\)
belong to the same eigenvalue block (and its transpose) in the chart,
then (5) is zero. Subtracting \(\lambda I\) from \(M^{25}\) does not
change the coefficient, by restoration. On that block
\((M-\lambda I)^2\in(S,z)\), hence
\(M^{25}-\lambda I\in(S,z)^{12}\). The remaining bidegree can have
total order at most \(7-2-2+8=11\). On every other block each
projection contains \(z^5\), so the product contains \(z^{10}\).
This argument uses the lifted projectors over \(k[[S,z]]\) and
works without assuming a constant basis of eigenvectors.

In types 01 and 10 all low lifts can be taken on a single block.
Type 00 has no low kernel. In types 02, 12 and 20 the displayed
short ranks already equal \(2(\dim L_2+\dim L_3)\), an upper bound
since orders at least 4 pair trivially with one another.

It remains to explain type 11. Degree 2 adds at most four to the
rank from the two sides together. With degree 2 removed, degree 3
pairs with degree 4 with rank four in either direction. The two
degree-three kernels have dimension \(7-4=3\) each. The test in
\texttt{mixed.cjs} checks in both orientations that
\begin{fitmath}M_0^{25} v=0\bmod z^5\end{fitmath}
for their initial columns. In these coordinates the axis has
eigenvalue zero, the tangent root has eigenvalue \(-1\), and the
condition is exactly membership in the axial block. Lift these
three columns entirely inside that block as in step 3. They have no
degree-3 restoration correction because they start in degree 3.
The single block cancellation gives zero on the two kernels. With
degrees \(\ge5\) already radical after removing degree 2, ordinary
block elimination gives the upper bound \(4+4+4=12\). It coincides
with the lower bound. This proves the proposition.

\subsection*{5. Verification and consequences}

In \texttt{comparison/}, run \texttt{node mixed.cjs}. The program generates the 31 planes by projective
normal vectors. It inverts \(D(x)\), forms \(P,Q_0\), and generates the
coefficient matrices of \((P+zQ_0)^i\) by left multiplication. It
checks the full-rank cut for the initial operator, forms the first
long perturbation, and computes the kernels, the degree-three
extension test and the four short ranks in both orientations. The
short matrix in the code reduces \(J^5\) to \(-J\) once, discarding
the terms where no reduction occurs. Pairing with the opposite
column then extracts precisely (5) at the boundary. For type 11 it
checks the semisimple zero and the Jordan root of \(P\) and the
extra test on both kernels. No arithmetic heights or known Smith
types enter this computation.

%% file: proofs/comparison.tex
\section{Transport of the complete second layer}\label{gen:comparison}
Write \(Y\le(\mathbb Z/25)^3\) for the finite \textbf{character} group,
\(W=Y_1=Y[5]\), \(V=5Y\), identified with subspaces of \(k^3\),
\(k=\mathbb F_5\). Let \(w=\dim W,\ v=\dim V\). For a subspace \(D\)
write \(a(D),b(D)\) for the number of axes and special lines. Use the normalised pencil of
Section~\ref{gen:parameter} unless explicit arithmetic slopes
are given. The special lines are then \((1,\pm1,0),(1,0,\pm1)\).
Use \(r,\ell\) from Section~\ref{gen:length}, \(m_i\) for the number of
summands of order \(5^i\), \(N_i=\sum_{j\ge i}m_j\) and \(D_5\) for
the mod-five dimension \textbf{including} the free part.

\textbf{Transfer theorem.} For G1--G7 the abstract groups \(T_Y\) at all
subgroups of exponent dividing 25 are determined by the following
data in character coordinates:

\par\noindent(1)\enspace the two axes, the four special lines and their active axes,
\par\noindent(2)\enspace for each special line, the distinguished lift of its active slope
   modulo 25 and the corresponding \(\nu\in\{1,2\}\).

In particular the entire table is the same after a diagonal change
of group generators if both data sets have \(\bar\nu=8\). This is a
statement about group \textbf{types indexed by subgroups}. It asserts
neither an isomorphism of the systems of restriction maps nor an
equivariant isomorphism. Theorem B is the specialisation to the first arithmetic row.
We give rules for arbitrary admissible orders and prove the transfer.
In step 1 we use a one-variable reduction for planes, in step 2 we use the
mixed pairing and the full-layer calculation.

\subsection*{1. Up to two independent directions}

When \(w\le1\), the torsion is elementary of dimension \(\ell\) by
Section~\ref{gen:cyclic}, step 1. For \(w=2,v=0\) the same holds by the norm
identity in Section~\ref{gen:length}, step 3. Write \(a=a(W), b=b(W)\) for
the remainder of this section. Type \((a,b)=(1,1)\) is the tangent
case. Only in this case, and only if the special line belongs to
\(V\), let \(\delta\) be its distinguished increment among lifts in
\(Y\). It is either 0 or \(\nu\) and is constant across these lifts,
since after fixing the active coordinate their difference is purely
on the opposite axis. In all other cases set \(\delta=0\).

For \(v=1\) the formulas are
\begin{fitmath}D_5=\begin{cases}
 20 & V\text{ regular},\\
 60 & V\text{ axial},\\
 40+5\delta & V\text{ special},
 \end{cases}
 \quad u=D_5-r,\qquad
 (m_1,m_2)=(2u-\ell,\ell-u).                              \qquad\text{(1)}\end{fitmath}
For \(v=2\) put
\begin{fitmath}D_5=100,\quad u=100-r,\quad t=20(4-2a-b)-5\delta.
 \qquad (m_1,m_2,m_3)=(t,3u-\ell-2t,\ell-2u+t).           \qquad\text{(2)}\end{fitmath}

\textbf{Exponent bounds.} In \(G\simeq C_{25}\times C_5\) the six
order-five subgroup norms sum to \(5\,\mathrm{id}\) plus the norm of
\(G[5]\). Their quotients are cyclic of order 25 or elementary planes,
so their torsion is killed by five. The last norm factors through an
order-five quotient. Thus \(25T_Y=0\).
In \(G\simeq C_{25}^2\) the 30 cyclic order-25 subgroup norms sum to
\(25\,\mathrm{id}+4N_{G[5]}+N_G\), with \(N_H=\sum_{h\in H}h\).
Indeed a nonzero element of order five belongs to five such subgroups,
and an element of order 25 to one. The quotients by the 30 subgroups
are cyclic. The quotient by \(G[5]\) is an elementary plane, so
\(125 T_Y=0\). These arguments are integral identities on the
cokernel, using projection to a quotient followed by transfer.

\textbf{Regular elimination.} Choose a regular projective point \(x\in W\)
independent of the long generator \(y\) when \(v=1\). Such points
exist, since the seven plane types in Section~\ref{gen:mixed}
all have at least three regular points. Lift \(y\) to an order-25
character in \(Y\), and use \(x\) as a short generator if \(v=1\)
or lift it to order 25 if \(v=2\). Use group variables \(R,S\)
for \(x,y\) respectively, and eliminate \(R\) as in
Section~\ref{gen:mixed}, step 1. The remaining matrix for the
action of \(R\) is \(Z'=SM(S)\) over \(\mathbb Z_5[[S]]\).
Modulo five its constant slope is \(P=-D(x)^{-1}D(y)\).

For \(v=1\) we must take the cokernel of \(S^5 M^5\bmod S^{25}\)
over \(k\). For \(v=2\) the residual operator \((SM)^{25}\) is zero,
giving \(D_5=100\). The first obstruction in this case is the operator
\begin{fitmath}L(S^5M^5)-L(S^5)M^{25}\pmod{5,S^{25}}, \qquad\text{(3)}\end{fitmath}
since the integral relation \(Z'^{25}=S^{25}M^{25}\) is exact before
imposing \(\omega_2\). Its rank gives \(m_1\). Here \(L\) is as in
Section~\ref{gen:weights}.

\textbf{Simple and axial blocks.} For \(v=1\) only the zero eigenvalue
of \(P\) can reduce the rank of \(S^5 M^5\). It is absent for regular
\(y\). It is semisimple of multiplicity two on an axis and simple
on a nontangent special line. On those blocks \(M\equiv0\bmod S^4\)
over \(k\), by setting \(R=0\) and using the axis hypotheses along
the residual line. This gives respectively two or one entire
25-dimensional zero factors, while the other coordinates contribute
five each to the dimension.

For \(v=2\) any block with no eigenvalue in \(k\) contributes 20 per
dimension to (3), since \(M^5-M^{25}\) is invertible at \(S=0\)
there. A semisimple exceptional block of slope \(\lambda\) has
\(M\equiv\alpha I\bmod S^4\) with
\(\alpha=((1+S)^{\tilde\lambda}-1)/S\) over \(k\).
Indeed setting \(R=S\alpha\) gives an axial or special residual
line, all exponents being read modulo five through degree four.
The same unit-minor argument as in Section~\ref{gen:mixed}, step 3
applies. Thus (3) is zero there by the truncated logarithm. In
nontangent planes the exceptional dimensions count \(2a+b\).

\textbf{The double root on the tangent.} In this case choose \(y\) on the
special direction when it is among the long directions under
consideration. Take the active axis to be \(T\). Align the lift so that
\(y=(l,1,0)\) and \(x=(d,e,1)\), \(d\equiv le\bmod5\). In the case of
a short \(x\), adding \(5x\) to the lift of \(y\) is legitimate in
exponent coordinates. These choices follow by adjusting the opposite
coordinate and rescaling by units, as \(x\) is regular. Use
\(R\) for \(x\). The tangent block of \(M\) is a size-two block \(N\)
at eigenvalue zero, with residual rank one. We claim
\begin{fitmath}\operatorname{ord}_S\det N=h=4+\delta,\qquad
    \operatorname{ord}_S\operatorname{tr}N\ge h.           \qquad\text{(4)}\end{fitmath}
To see this, write \(R=S z\) and divide the determinant of the original
presentation by \(S^4\). At \(z=0\) its order is \(3+5+\delta-4=h\)
by (2) of Section~\ref{gen:cyclic}. Its \(z\)-derivative at zero has order
at least \(h\). Indeed \(U=R\), and G2 makes the partial derivative
with respect to \(U\) vanish at \(U=0\). In characteristic five the
remaining \(R\)-variation to first order is exactly motion along
\(C=(1+T)^l-1\), because
\begin{fitmath}1+C=(1+S)^l(1+R)^d,\qquad
  1+T=(1+S)(1+R)^e,\qquad d-le\equiv0\bmod5.\end{fitmath}
Taking \(S\,d/dR\) preserves the lower bound \(h+4\) for the order
of the determinant before division by \(S^4\), since the motion of
\(T\) is \(eS(1+S)\). The same two estimates hold after multiplication
by units and removal of the invertible block of \(zI-M\).
Now take the constant and linear coefficients of \(\det(zI-N)\).
This proves (4).

Cayley--Hamilton gives
\begin{fitmath}N^5=(s^4-3s^2t+t^2)N+(-s^3t+2st^2)I,\quad
 s=\operatorname{tr}N,\quad t=\det N.\end{fitmath}
The first coefficient has order \(2h\), the second at least \(3h\).
Since \(N\) has a unit entry and \(\det(N^5)\) has order \(5h\),
the two Smith orders are \(2h,3h\). For \(v=1\) the two tangent
coordinates thus contribute \(10+5h\) to \(D_5\) (both \(5+3h\)
and \(5+2h\) are below 25), giving (1). For \(v=2\), (3) on this
block is \(S^5N^5\) times a unit matrix, since \(N(0)\) is nilpotent.
Its rank is \(40-5h=20-5\delta\). The other block is axial.
This gives the first entry of (2) also in the tangent case.
Length, generator number and the exponent bounds now give (1)--(2).

\textbf{Why the high reduction can fail at \(k=1\) in rank two.} Take the
full \(C,T\) plane of exponent 25 and \(\bar\nu=8\). Its first
truncation has length zero. Here \(a=1,b=2,r=60,\ell=84\), so
(2) gives \((0,36,4)\). Thus \(5^2 T_Y\ne0\) although \(T_{Y_1}=0\).

\subsection*{2. Three independent directions}

Here \(N=3+v\). By Section~\ref{gen:length}, step 3 and Section~\ref{gen:cyclic}
there are eight summands of order \(5^{N-1}\) and none higher.

\par\noindent\(\bullet\)\enspace For \(v=0\) the multiplicities are \(32,8\).
\par\noindent\(\bullet\)\enspace For \(v=1\) the dimension \(D_5\) is 100, 182 or 276 according as
  the single long line is regular, special or axial. With \(u=D_5-r\),
  \((m_1,m_2,m_3)=(2u-\ell+8,\ell-u-16,8)\).
\par\noindent\(\bullet\)\enspace For \(v=2\) take the \(m_1\) in Section~\ref{gen:mixed}
  for \(a(V),b(V)\). Then \(N_1=476-r,\ N_2=N_1-m_1\),
  \(N_3=\ell-N_1-N_2-8,\ N_4=8\). Take differences. This works also
  with unequal \(\nu\) by using the actual length.
\par\noindent\(\bullet\)\enspace For \(v=3\) use Section~\ref{gen:rigidity} (1).

Here are details for \(v=1\), for one long direction. Eliminate a regular long variable when it is available. The two
short variables have fifth powers zero modulo five, so their ideal
has ninth power zero. The 25th power of the eliminated matrix is
automatic and \(D_5=4\cdot25\).

For the other lines take \(T\) long (or exchange \(T,U\)), \(U\)
short, and \(J=(1+C)/(1+T)^\lambda-1\) short. Take \(\lambda=0\)
for the axis and the distinguished exponent in Section~\ref{gen:rigidity}, step 2
for the special line. Changing the lift does not change the group.
Eliminate \(J\), giving the fifth power of
\(Z'=(1+Z)/(1+T)^\lambda-I\) modulo \((5,T^{25},U^5)\).
Here \(1+Z\) means \(I+Z\). In \(U=Tz,\ z^5=0\), split \(Z'/T\)
by its three scalar blocks at \(z=0\). On each block its fifth power
reduces to the fifth power of the scalar there. The vanishing block
on the axis contributes zero. At the special line the discarded
scalar of \(Z'\) starts at \(5+\nu\ge6\), so its fifth power has
order at least 30 in \(T\). Returning from the chart to the basis
of powers of \(U\) costs at most four, hence this term too vanishes
modulo \(T^{25}\).

Before that cutoff the remaining matrix over \(k[[T]]\) has size 20
and rank \(r'=15\) in the special case and 10 in the axial case.
Entries in block row \(j\), column \(i\) have order at least
\(5+i-j\), with each index \(0,\ldots,4\) repeated four times.
The sum of the orders of the finite Smith factors is therefore at
least 57 or 26, by minimising on maximal minors. None of these finite
orders exceeds nine: invert the unit blocks on the chart, divide by
\(T^5\), put zero on the discarded block, and return to the original
basis. This gives a partial inverse \(B\) with \(ABA=A\) and
\(T^9B\) integral for the retained matrix \(A\). Smith coordinates
give the claimed bound. Thus the cokernel dimensions are at least
\(25(20-r')+57\) or \(25(20-r')+26\), respectively.
The degree-five maps of the initial pencil already give the matching
upper bounds, checked by \texttt{one-long.cjs} on both axes
and all four signs. Indeed their initial images are contained in the
associated graded image of the actual operator.

\subsection*{3. Transport of the distinguished residues}
In a special direction the distinguished exponent in the cyclotomic
coordinate, with active exponent one, is \(f'(0)\bmod25\), by
differentiating G4. It is a unit. With cyclotomic exponent one the
active slope is its inverse. Reflection exchanges the signs.
For each axis choose a sign and multiply the active coordinate by
the ratio of the target slope to the source slope. This identifies
the axes, the special lines and the distinguished lifts in all
subgroups. Reduction modulo five gives exactly the scaling used to
normalise the pencil, up to signs. A unit preserves transverse depths
and exact axial vanishing. Thus the formulas in steps 1 and 2 give
equal groups whenever the corresponding branch orders agree.
In particular this applies when both sums are eight.

%% file: arithmetic/bottom.tex
\subsection{Coordinates and the bottom field}\label{sec:bottom}
We prove Propositions~\ref{arith:points} and \ref{arith:control}
together. We construct the free presentation before determining
its nullities. The point lower bounds and the matrix upper bounds
will meet on cyclic quotients. No statement about complex orders
enters either proposition.

Use \(6\) as generator of \(1+5\Z_5\) and put
\(\lambda=\log_5 6\). At the first places of \(K_{11},K_{19}\)
the chosen square roots are respectively \(2,1\bmod5\).
Write \(\log_6=\log_5/\lambda\), with \(\log_5(5)=0\).
For \(K_i\) principalize the fractional ideal of a finite idele
and take the sum or the difference of the two residual unit
logarithms. Both fields have class number one and units \(\{\pm1\}\).
Pulling these characters back by norm to \(F\), we get in the
order \(++,+-,-+,--\) the local rows at five
\[
 \rho_C=(1,1,1,1),\qquad \rho_T=(1,1,-1,-1),\qquad
 \rho_U=(1,-1,1,-1)
\]
acting on \(\log_6\). Their Gram matrix is \(4I_3\).
These rows therefore give full integral coordinates. The sum
comes from \(\Q\), and the two differences cut out precisely
the two anticyclotomic towers by class field theory. Reversing
the reciprocity convention inverts all three variables together.

The minimal discriminant is 389. Direct point counts give
\(a_3=-2,\ a_5=-3\). The discriminant \(-8\) of the Frobenius
polynomial at 3 is a nonsquare modulo five. Inertia at 389 contains
a transvection with unit parameter by Tate uniformization. By
irreducibility there is a conjugate with a different fixed line
modulo five. In the basis of the two primitive fixed vectors,
powers and closure supply both integral elementary subgroups,
so the image contains \(\mathrm{SL}_2(\Z_5)\). The determinant
is cyclotomic. The argument also works for all three quadratic
twists below: twisting preserves irreducibility and all three
characters are trivial at 389. Indeed \(34^2\equiv-11\) and
\(52^2\equiv-19\bmod389\), so 389 splits completely in \(F\).
In particular the four images are
surjective. Restriction to a solvable normal extension preserves
the perfect subgroup \(\mathrm{SL}_2(\F_5)\) of the residual
image. Taking normal closures shows that there is no 5-torsion
in any of our fields.

Take \(P=(0,0), Q=(1,0)\). Write \(E^u\) for the twist with
\(x'=ux,\ y'=u/2+u\sqrt{u}(y+1/2)\). Transport back the points
\[
 R'_{11}=(-11/4,77/8),\qquad
 R'_{19}=(21781/100,3035629/1000)
\]
with \(u=-11,-19\), respectively, to obtain \(R_i\).
For \(u=1,-11,-19,209\) the twisted equation
\[
 {y'}^2-uy'={x'}^3+u{x'}^2-2u^2x'+u^2(u-1)/4
\]
is integral and minimal since the discriminant is \(389u^6\)
with no valuation reaching 12. At the new bad places the reduction
is of type \(\mathrm I_0^*\), so all component groups have order
prime to five. The four curves are locally isomorphic at five.

\subsubsection*{The modular map used for reduction}
Put \(N_0=389\). We specify the map to avoid any ambiguity about
a multiple of five in its normalization. Write \(f_E=\sum a_n q^n\)
for the normalized newform and use \(q\) locally for the cusp
parameter. For a short Weierstrass curve \(J\) with a point \(A\)
of order \(N_0\), put
\[
 W_s=12N_0 x([s]A),\qquad
 U_{k,r}=\sum_{s=1}^{N_0-1} W_s W_{rs}^{\,k}\quad(k=1,2).
\]
The coefficients of the two linear combinations \(S_{k+1},T_{k+1}\)
of \(U_{k,r}\) are the two halves of the second line of
\texttt{form2.txt} and \texttt{form3.txt}, respectively for \(k=1,2\).
Each first line lists \(r\). The map \(\phi:X_0(N_0)\to E\) is
\[
 x=T_2/S_2,\qquad 2y+1=T_3/S_3 .
\]
Changing the generator permutes the summands. Each \(U_{k,r}\)
is holomorphic of weight \(2k+2\). Indeed, torsion abscissas have
weight two, and at any cusp their Tate expansions at a nonidentity
root of unity or a fractional positive power of \(q\) have no pole.

Here is an integer check of both identities defining the map.
With \(Z\) a nontrivial \(N_0\)-th root of unity the abscissa is
\[
 x_Z=\tfrac1{12}+\frac{Z}{(1-Z)^2}
       +\sum_{a,b\ge1} b(Z^b+Z^{-b}-2)q^{ab}.
\]
In the cyclic coefficient ring, use
\(N_0+6\sum_{s=1}^{N_0-1}s(N_0-s)Z^s\) for the constant term
of \(12N_0x_Z\), as is seen on multiplying by \((1-Z)^2\).
For its square one may use
\(x_Z^2=(Z\partial_Z)^2 x_Z/6+E_4/144\) before specialization.
Summing a power \(Z^a\) over the nonidentity roots gives
\(N_0{\bf1}_{N_0\mid a}-1\).
The calculation in \texttt{forms.py} gives orders \(2,0,3,0\)
for \(S_2,T_2,S_3,T_3\) and initial ratios \(q^{-2},-2q^{-3}\).
With \(\theta=q\,d/dq\), the two forms
\begin{align*}
 &T_3^2 S_2^3-S_3^2(4T_2^3+4T_2^2S_2-8T_2S_2^2+S_2^3),\\
 &(\theta T_2\cdot S_2-\theta S_2\cdot T_2)S_3-f_E T_3 S_2^2
\end{align*}
vanish through \(q^{780}\), including the constant term. The
derivative anomaly cancels because the two forms have equal
weight. The valence bounds in weights 24 and 16 are 780 and
520 since the index is 390. Hence the ratios define a morphism
with \(\phi(\infty)=O\) and \(\phi^*(dx/(2y+1))=f_E\,dq/q\).
The Hecke relation on points follows by pulling back the
differential and evaluating at the cusp. In particular the sum
over the six neighbours at 5 is \(a_5\phi\). The formulas reduce
at any of our marked curves since both evaluated denominators
are checked to be units. Taking one half of the indices modulo
sign multiplies numerator and denominator by the same factor.

\subsubsection*{Ordinary coefficients at the bottom}
Use the full real period. Write \(u_0\Z+\mathrm i w_0\Z\)
for the lattice of \(dx/(2y+1)\) with \(u_0,w_0>0\). For
\(J(z)=\sum_{n\ge1} a_n\exp(2\pi\mathrm i nz)/n\), the real and
imaginary parts at rational cusps are multiples of \(u_0,w_0\).
Indeed the map just constructed has normalized differential and both
cusps have image \(O\). At prime level the cusps are rational,
their difference is torsion by Manin--Drinfeld, and the rational
torsion of \(E\) is trivial. Indeed the groups at \(2,3,5\) have orders
\(5,6,9\), respectively. Reduction at 2 restricts odd torsion
to order dividing five. Reduction at 3 then excludes order five,
and reduction at 5 excludes even torsion.

For \(m=625,3125\) and \(1\le a<m/2,\ 5\nmid a\), use
\[
 z_a(1)=\Re J(a/m)/u_0,\qquad
 z_a(-i)=\sum_{s=1}^{i-1}\left(\frac{s}{i}\right)
               \Im J(a/m+s/i)/w_0 .
\]
The twist formula follows from the Gauss sum \(\mathrm i\sqrt i\)
for \(i=11,19\). The two components in the periods \(2u_0\)
and \(2w_0/\sqrt i\) cancel the factor from opposite residues.
Let \(a^4=6^{4j}\bmod m,\ 0\le j<m/5\), and put
\(s_r(m)=\sum_a z_a\binom jr\). With \(\alpha^2+3\alpha+5=0\)
and \(\alpha\equiv407\bmod625\), the ordinary measure of
\cite[\S3, (3.1)]{SW} gives
\[
 [C^r]L_5(E^u)\equiv
 \alpha^{-5}\big(s_r(3125)-5\alpha^{-1}s_r(625)\big)\pmod{625}.
\]
For the approximation error use \cite[Prop.~3.5]{SW}.
The modular symbols here are 5-integral and \(\alpha\)
is a unit, so the denominator losses \(c_n\) vanish.
For \(1\le r\le2\) and \(n\ge5\) the minimum valuation
of \(\binom{5^{n-1}}j\) over \(1\le j\le r\)
is \(n-1\ge4\). Thus successive approximations from level
five on agree modulo 625. The constant coefficient is unchanged
under projection. For the lower-level term, when \(r\le2\) summing the five lower-level lifts changes
\(5\binom jr\) by a multiple of 625, by using the exponents
\(j+125a'\), \(0\le a'<5\). We choose the ordinary variable
with cyclotomic value 6. Inverting this variable does not change
the unit tests. The final column is the determinant for the
displayed points in the normalized cyclotomic height of
\cite[\S4.1, (4.1) and \S4.4]{SW}.
\[
\begin{array}{r|r|rr|rr}
 u&r&s_r(625)&s_r(3125)&[C^r]L_5\bmod625&\det H_u\bmod625\\\hline
 1&2&41079&3006903&174&66\\
 -11&1&-322&39321&468&303\\
 -19&1&7429&-92272&524&91
\end{array}
\]
For \(u=209\) the sum
\(\sum_{a\in(\Z/209)^\times}\chi_{209}(a)\Re J(a/209)/u_0\)
is 8. The Gauss sum and period \(2u_0/\sqrt{209}\) give
\(L(E^{209},1)/\Omega_{209}=4\), hence an ordinary constant
term \(4(1-\alpha^{-1})^2\), a unit.

Here are details of the integer and height computations.
The supplementary program \texttt{independent/check.cjs} also
computes the two identities by integer convolution and checks
the full edge list by a separate numerical implementation.
The rigorous period enclosures below remain the basis of the proof.

The 390 edges for \(I,ST^k\) have integrals \(J(0)\) and
\(-J(k/389)\) by the Fricke sign. The value \(J(0)\) is zero:
Fricke gives \(2J(\mathrm i/\sqrt{389})\), whose first 500
terms and tail have absolute value less than \(u_0/2\).
For \(k\ne0\bmod389\), let \(s=k^{-1}\bmod389\). Splitting
the path using the matrix with first column \((k,389)^t\)
and lower right entry \(s\) gives
\[
 J(k/389)=J((k+\mathrm i)/389)-J((-s+\mathrm i)/389).
\]
Truncate at 2400. The error for a difference at height \(y\)
after \(B\) terms is at most \(4r^{B+1}/(1-r)\) for
\(r=e^{-2\pi y}\), by \(|a_n|\le2n\). For real roots
\(x_1<x_2<x_3\) of \(4x^3+4x^2-8x+1\), the periods \(u_0,w_0\)
are \(2K(m)/\sqrt{x_3-x_1}\) with elliptic parameters
\(m=(x_2-x_1)/(x_3-x_1)\) and \(1-m\), respectively.
\texttt{farey.py} encloses each quotient by a ball containing
exactly one integer. Continued fractions concatenate the edges,
using the lower row modulo 389 to choose the coset. All further
symbol operations are integral.

For the heights put \(t=-x/(y+a_3/2)\), write the completed
square as \(Y^2=G(x)\), and put \(\omega=W(t)\,dt=dx/(2Y)\).
The ordinary Mazur--Tate sigma function is odd and integral,
with initial term \(t\) and \(D^2\log\sigma_5=c-x\),
\(D=d/\omega\) \cite[pp.~1770--1771]{SW}, \cite{MT}.
For a point \(S\) take \(V=[k]S\) with \(k=9\) on \(E\)
and \(36\) on the negative twists. These multipliers put the
points on the formal group and on all identity components.
Writing \(\delta^2\) for the positive denominator of \(x(V)\),
the normalized self-height is
\[
 -2\log_6(\sigma_5(t(V))/\delta)/k^2 .
\]
The following coefficient rule also fixes the sigma normalization
over the ramified fields used later. Since \(G(x)/x^2=t^{-2}\)
and \(\omega=-t\,dx/(2x)\), substitution in the formal residue
gives
\[
 [t^{2a}]W=[x^{2a}]G^a,\qquad
 [t^{2a}]xW=[x^{2a-1}]G^a
 \quad(a\ge0),\qquad [t^{-2}]xW=1 .
\]
The Laurent series \(D\log\sigma_5\) is integral, so the
coefficient at \(t^{5^b-1}\) of its derivative \((c-x)W\)
is zero modulo \(5^b\). For \(a=(5^b-1)/2\) we obtain
\begin{equation}\label{eq:sigma}
 c\equiv [x^{2a-1}]G^a/[x^{2a}]G^a\pmod{5^b}.
\end{equation}
All denominators in this test are units, checked in the coefficient
calculation. Integrate \((c-x)W\) with constant zero, multiply
by \(W\), subtract \(1/t\) and integrate again with constant zero
to get \(\log(\sigma_5/t)\). At \(t\in5\Z_5\), \(b=3\) and
degree four suffice modulo \(5^5\). Indeed the error from \(c\)
is \(\delta c\,\log_E(t)^2/2\), and in the logarithm of
\(1+t^2\Z_5[[t^2]]\) the \(j\)-th power term has valuation
at least \(2j-v_5(j)\). This leaves precision 625 after dividing
by \(\lambda\). The computation in \texttt{heights.gp} uses this
formula, including polarization on \(P+Q\). On each negative
twist it computes the sigma height on the displayed equation
and again on the reduced minimal equation with the transported
point. For the separate PARI regulator comparison it uses
\texttt{ellminimalmodel} and \texttt{ellchangepoint} before
\texttt{ellpadicregulator}. Both checks give \(303,91\bmod625\)
in the order of the table.

%% file: proofs/bottom.tex
\subsection{Additional twist and height data}\label{gen:bottom}
Write \(K_i=\mathbb Q(\sqrt{-i})\) for \(i=19,91\),
\(F'=K_{19}K_{91}\), \(E:y^2+y=x^3+x^2-2x\) and \(p=5\).
Use \(\log_6=\log_5/\log_5(6)\), with \(\log_5(5)=0\).
All lattice equalities below are at 5. We use exact point witnesses and the ordinary divisibility theorem.

\textbf{Bottom theorem.} Put \(P=(0,0), Q=(1,0)\). For \(d=-i\), set
\(R_i=(a/b,(c\sqrt d/e-1)/2)\), using in order the five integers
\((d,a,b,c,e)\) as follows. For \(d=-19\) the last four are
\((-21781,1900,3045129,180500)\). For \(d=-91\) they are
\[
\begin{aligned}
a&=-108665305372540596654340719485029,\\
b&=37647763725217427061715730568364,\\
c&=719173967870872686812035894387497170483111168769,\\
e&=1101791650337615771789142262014954455805468565124.
\end{aligned}
\]
Both rows are included literally in \texttt{heights.cjs}.
Then
\begin{fitmath}E(F')\otimes\mathbb Z_5=
 \mathbb Z_5 P\oplus\mathbb Z_5 Q\oplus\mathbb Z_5 R_{19}\oplus\mathbb Z_5 R_{91},
 \qquad \Sha(E/F')[5^\infty]=0.\end{fitmath}
The same assertions over \(K_i\) use just \(P,Q,R_i\).
For the positive square-root residues \(1,2\bmod5\) at the first primes of
\(K_{19},K_{91}\), respectively, the height data, in the sign conventions of
Section~\ref{sec:bottom}
and Section~\ref{sec:points}, are
\begin{fitmath}H=\begin{pmatrix}550&128\\128&89\end{pmatrix},\qquad
 D=\operatorname{diag}(91,107),\qquad V=(v_{19},v_{91})=
 \begin{pmatrix}529&217\\95&44\end{pmatrix}\pmod {625}.\end{fitmath}
Here \(H,D\) use the cyclotomic pairing over the rationals, on the original
and the two twisted curves. The columns use the difference character over \(K_i\).
Changing the first prime or negating a point changes the corresponding column sign.

\subsubsection*{1. Curves and local factors}

Use twists indexed by \(u=1,-19,-91,1729\), all fundamental discriminants
(with 1 denoting the trivial character). In completed coordinates the equation is
\begin{fitmath}Y'^2=G_u(X)=X^3+u X^2-2u^2 X+u^3/4,\qquad
 X=u x,\quad Y'=u\sqrt u\,(y+1/2).\end{fitmath}
Putting \(Y'=y'-u/2\) gives the integral model with discriminant \(389u^6\).
It is minimal everywhere by the discriminant valuations. At primes dividing
\(u\) the tame ramified twist of good reduction has type \(\mathrm I_0^*\)
(Tate's algorithm \cite{Tate}, residual cubic separable), so the component order divides four.
At 389 the curve is split multiplicative of type \(\mathrm I_1\):
\(-c_6=856\equiv95^2\). Both 5 and 389 split in \(F'\), as witnessed by the
roots \(1,2\) and \(52,192\) of \(-19,-91\) at the respective primes.
Thus all four curves are locally isomorphic at 5 and 389. In particular
\(a_5=-3,\ \#E(\mathbb F_5)=9\), and the unit root \(\alpha\) is \(2\bmod5\).

The image argument above therefore applies also to the two additional
twists. In particular the same perfect residual subgroup survives over
all finite layers of the second tower.

\subsubsection*{2. A level-25 certificate for the analytic units}

Use Stein--Wuthrich, \cite{SW}
(SW), \S{}3, (3.1), Proposition 3.5, with the full real period.
Use the normalized map of Section~\ref{sec:points}, “The modular map used for reduction”.
That identity for the single curve \(E\) is unchanged. Its proof by valence
bounds and integer expansions is the input for the integral edge lattice.
In particular the map pulls back \(dx/(2y+1)\) to \(f_E\,dq/q\).
Both rational cusps map to the origin by Manin--Drinfeld and trivial rational
torsion (orders at 2, 3, 5 are 5, 6, 9). Thus, with the rectangular period
lattice \(u_0\mathbb Z+iw_0\mathbb Z\), the two coordinates of
\(J(z)=\sum_{n\ge1}a_n e^{2\pi inz}/n\) at each rational cusp are integral
in units \(u_0,w_0\).

\texttt{edges.cjs} reconstructs this lattice table.
Here are the error bounds and conventions.

\par\noindent\(\bullet\)\enspace From the three roots \(x_1<x_2<x_3\) of \(4x^3+4x^2-8x+1\), take
  \begin{fitmath}u_0,w_0=\pi/\operatorname{AGM}(\sqrt{x_3-x_1},\sqrt{\text{gap}})\end{fitmath}
  with gaps \(x_3-x_2,x_2-x_1\) in that order. Disjoint sign brackets,
  integer bisection, square-root brackets and eight AGM steps enclose both.
\par\noindent\(\bullet\)\enspace At 0 use \(2J(i/\sqrt{389})\) by Fricke, truncated at 500, to certify zero.
  The other edges for \(ST^k\), \(1\le k<389\), are
  \(-J(k/389)=J((-k^{-1}+i)/389)-J((k+i)/389)\) by splitting the path
  at height \(1/389\). Use 2400 terms from point counts and Hecke recurrences.
  For each difference, including the doubled value, the tail is bounded by
  \(4r^{B+1}/(1-r)\) for \(r=e^{-2\pi y}\) by \(|a_n|\le 2n\).
\par\noindent\(\bullet\)\enspace All interval endpoints are integers in units of \(10^{-32}\), with
  products and quotients rounded outward. Machin's formula uses 32 terms
  of each alternating arctangent series with error below one unit.
  Exponential, cosine and sine use the first 40 exponential coefficients
  at arguments of magnitude below \(1/2\), with error bounded by one unit.
  After including the tail, each quotient contains a unique integer.
  Remaining integer indices and sums fit in 53 bits (indices below 2401,
  polynomial point-count evaluations below \(10^{11}\), edge coordinates
  of absolute value at most four). Continued fractions use the lower row
  modulo 389 with alternating orientation.

For \(m=25\), \(1\le x<m/2,\ 5\nmid x\), choose \(0\le j<5\)
by \(x^4\equiv6^{4j}\pmod m\). For \(d=19,91\) take
\begin{fitmath}z_x(-d)=\sum_{b\in(\mathbb Z/d)^\times}
 \left(\frac b d\right)\Im J(x/m+b/d)/w_0,\qquad
 z_x(1)=\Re J(x/m)/u_0.\end{fitmath}
The Jacobi symbol for 91 is the product at 7 and 13. The primitive Gauss
sum is \(i\sqrt d\). The twisted differential scales by \(1/\sqrt{-d}\),
and the real period is \(2w_0/\sqrt d\) since the real locus has two components.
Pairing opposite residues cancels the two. For \(u=1729\) the Gauss sum
is \(\sqrt{1729}\) and the period is \(2u_0/\sqrt{1729}\).
This fixes the twist normalization without a choice of numerical eigenvector.

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccc}\toprule
\(u\) & \(s_0,s_1,s_2\) where \(s_r=\sum_x z_x(u)\binom{j}{r}\) & \(r\) & \([C^r]L_5\bmod5\) (full real period) \\
\midrule
1 & \(0,5,11\) & 2 & 4 \\
\ensuremath{-}19 & \(0,-9,-20\) & 1 & 4 \\
\ensuremath{-}91 & \(0,2,31\) & 1 & 3 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

Indeed the measure projected to order five suffices, since
\((1+C)^5-1=C^5\bmod5\). The ordinary correction from modulus 5 has
a common weight on all five lifts of each unit class. Their sum has
factor \(\sum_{j=0}^4(1+C)^j=C^4\bmod5\). Thus through degree two
the coefficient is \(\alpha^{-2}s_r\) modulo 5. This uses integral
symbols throughout and the variable of cyclotomic value 6. Finally
\begin{fitmath}\sum_{a\in(\mathbb Z/1729)^\times}
 \left(\frac a{1729}\right)\Re J(a/1729)/u_0=8.\end{fitmath}
Consequently \(L(E^{1729},1)/\Omega=4\) and the ordinary constant
is \(4(1-\alpha^{-1})^2\), a unit. Only the units in the indicated
degrees are needed. Vanishing in smaller degrees over \(\mathbb Z_5\)
will follow from the point lower bounds and divisibility.

\subsubsection*{3. Exact height certificate}

Work in the completed coordinates above. The input points, transported by
the displayed twist isomorphism, satisfy the equations by integer arithmetic.
For the twisted generators at the primes dividing \(u\), the abscissas
reduce to a nonzero value or the point reduces to infinity. Thus they
are on the smooth identity component. Multiplication by 9 puts all points
on the formal groups at 5 and preserves this component condition.
For \(t=-X/Y'\) use the ordinary sigma function with initial term \(t\).
By the formal residue calculation \eqref{eq:sigma}, for
\(G=G_u\) the constant \(c_u\) in \(D_\omega^2\log\sigma=c_u-X\) satisfies
\begin{fitmath}c_u=[X^{123}]G^{62}/[X^{124}]G^{62}\pmod{125}.\end{fitmath}
Indeed \([t^{2a}]W=[X^{2a}]G^a,\ [t^{2a}]XW=[X^{2a-1}]G^a\)
for \(W\,dt=dX/(2Y')\). The coefficient of \(t^{124}\) in
\((c_u-X)W\) vanishes modulo 125 by integrality of the Laurent primitive.
The denominators are checked units. Since
\(W=1+ut^2-3u^2t^4+\cdots,\ XW=t^{-2}-2u^2t^2+\cdots\),
integration with the initial term prescribed gives
\begin{fitmath}l=(u+c_u)t^2/2+(4c_u u-7u^2)t^4/12,\qquad
 J_u(t)=\sigma(t)/t\equiv1+l+l^2/2\pmod {3125}.\end{fitmath}
Here \(t\in5\mathbb Z_5\). The error in \(c_u\) is multiplied by
\(\log_E(t)^2/2\) in the logarithm, of valuation at least two.
The omitted even terms of the integral sigma unit start in degree six.
For a unit \(z\), write \(d(z)\) for the unique integer in \([0,624]\)
with \(z^4=6^{4d(z)}\bmod3125\). This computes \(\log_6(z)\bmod625\).

For a rational point \(S\), put \(\delta^2=\operatorname{den}X([9]S)\).
The normalized height of \cite{SW} is \begin{fitmath}-2d((t/\delta)J_u(t))/81.\end{fitmath}
Polarize using \(P+Q\). For the mixed height work on \(E/K_i\),
take \(W_0=[9](S+R_i)\), \(S=P,Q\), and choose
\begin{fitmath}(g)=\operatorname{den}(x(W_0)).\end{fitmath} This ideal is a square and the
class number divides two. The computation verifies principality directly.
In the two embeddings take
\begin{fitmath}j_\pm=d((t^2/g)J_1(t)^2),\qquad v_i(S)=(j_+-j_-)/162.\end{fitmath}
This is the difference character evaluated on the polarized idele,
since both separate self-values vanish by reflection. Squaring the
denominator ideal and halving the digit gives the same result.
All local rational denominators are cancelled before reducing units.
For denominator valuation \(a\), Hensel lift the square root through
\(5^{5+a}\), divide by \(5^a\) exactly and invert the remaining unit.

For clarity, if \(x=(A+B w)/n,\ w=(1+\sqrt{-i})/2,\ w^2=w-H_*\)
with \(\gcd(A,B,n)=1\), then \(s+t w\) is in the denominator ideal iff
\(As-H_*Bt=Bs+(A+B)t=0\bmod n\). Take \(eA+fB=d_0=\gcd(A,B)\).
Thus \(s=kt\bmod n\) with \(k=(H_*Be-(A+B)f)/d_0\bmod n\).
Substitution yields the basis \((n,0),(k t_0,t_0)\) with
\(t_0=n/\gcd(n,Ak-H_*B,Bk+A+B)\).
Binary lattice reduction finds a candidate \(g\). Membership and norm
\(nt_0\) certify it, regardless of how it was found.

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccc}\toprule
\(i\) & \(j_+,j_-\) for \(P\) & for \(Q\) & \(h_i\) & \(v_i\) \\
\midrule
19 & 303,230 & 615,225 & 91 & 529,95 \\
91 & 610,456 & 188,560 & 107 & 217,44 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

The computed self-heights of \(P,Q,P+Q\) are \(550,89,270\bmod625\).
This proves the stated matrices and \(\det H=66\bmod625\).

%% file: arithmetic/lattices.tex
\subsection{The six Kummer lattices}
For each \(u=1,-11,-19,-91,209,1729\) let \(g_u\) be the characteristic
series of the ordinary cyclotomic Selmer dual. By surjectivity
of the 5-adic representation proved above and good ordinary
reduction at five, Kato's integral divisibility
\cite[Thm.~17.4]{Kato}, in the form \cite[Thm.~7.3]{SW}, gives \(g_u\mid L_5(E^u)\) in \(\Z_5[[C]]\).
The ordinary order theorem of Schneider and Perrin-Riou
(see \cite{Sch,PR} for the background and \cite[Thm.~6.1]{SW}
for the formulation used here) gives
\[
 r\le\rk E^u(\Q)\le\ord_C g_u\le\ord_C L_5(E^u)\le r ,
\]
with \(r=0\) for 209 and 1729. For the second inequality, ordinary
control \cite{Green} identifies the bottom Selmer corank with the rank of the
cyclotomic coinvariants up to finite errors. This is at most the
length at \((C)\) by localization. The first inequality uses the nonzero
height determinants. Equality of the algebraic order with the
rank gives finiteness of \(A_u=\Sha(E^u/\Q)[5^\infty]\) and
nondegeneracy of the cyclotomic height by \cite[Thm.~6.1]{SW}.
In the good ordinary case its leading coefficient formula reads
\[
 v_5([C^r]g_u)=v_5\!\left(
 (1-\alpha^{-1})^2
 \frac{\#A_u\,\prod_\ell c_\ell(E^u)}
      {(\#E^u(\Q)[5^\infty])^2}
 \operatorname{Reg}_\gamma(E^u/\Q)\right).
\]
Here \(c_\ell\) are the finite Tamagawa numbers and the regulator
uses the full free lattice, dividing the unnormalized regulator
by \(\log_p(6)^r\) for \(\kappa(\gamma)=6\)
\cite[\S4.4]{SW}, with \(p=5\) and the Iwasawa logarithm here.
All six twists are locally isomorphic at five, with
\(\#E(\F_5)=9\) and \(\alpha\equiv2\bmod5\), so the ordinary
Euler factor is a unit. The integral divisibility and equality of
orders give a unit leading coefficient for \(g_u\) since the
computed analytic leading coefficient is a unit. The normalized
pairing on the full lattice is integral by the same multiplication
and sigma formula. In particular multiplication by 36 puts any
rational point on the identity components and in the formal group
at five. The sigma quotient is a unit after cancellation of the
denominator and polarization divides by two. The unit determinants imply saturation, since
a change of lattice contributes the square of the index. In
the valuation formula of the order theorem the regulator,
Euler factors, Tamagawa numbers and torsion denominator are
therefore units. This gives trivial 5-primary groups, including
the rank-zero case with empty determinant one. Restriction and
the four sign idempotents give
\[
 E(F)\otimes\Z_5=\Z_5P\oplus\Z_5Q\oplus\Z_5 R_{11}
                         \oplus\Z_5 R_{19},\qquad A(F)=0 .
\]

The identical decomposition for \(F'\) uses \(R_{19},R_{91}\).
Indeed the Kummer conditions commute with taking sign components
even at ramified primes by restriction and norm, since the degrees
divide four. For the quadratic bases retain just the corresponding
negative line. This proves both bottom lattice assertions.

%% file: proofs/control.tex
\section{One ordinary complex for both pairs}\label{gen:control}
We work uniformly over the two biquadratic fields and their indicated
imaginary quadratic subfields. All matrices \(H,D,V\) use the ordered
pair belonging to the chosen base.
\subsection*{Theorem}

Let \(D_0=K_i\) for \(i=11,19,91\), or let \(D_0\) be either \(F\) or \(F'\), where
\(K_i=\mathbb Q(\sqrt{-i})\). Let \(\Gamma\) be the product of the
cyclotomic and the indicated anticyclotomic tower directions over \(D_0\),
and \(\Lambda=\mathbb Z_5[[\Gamma]]\). Write \(r=3,4\), respectively.
Use \(C,T,U\) for generator minus one, omitting the absent anticyclotomic
variable over a quadratic base. Let \(E\) be 389a1.

\par\noindent(1)\enspace \textbf{N1.} There is a free two-term ordinary complex in degrees 1,2,
   \([\,\Lambda^r\xrightarrow{B}\Lambda^r\,]\), with \(B(0)=0\).
   It computes the finite deformations described below. At every finite
   quotient \(G=\operatorname{Gal}(M/D_0)\) the specialized cokernel over
   \(\mathbb Z_5[G]\) is \(\operatorname{Sel}_{5^\infty}(E/M)^\vee\).
   Both constant modules have the two trivial signs and one sign per
   quadratic generator. In compatible bases, with \(S=\operatorname{diag}(T,U)\),
   the linear part over either biquadratic base, with \(D\) diagonal and \(V\) the mixed columns for that pair, is
   \begin{fitmath}B_{\rm lin}=\begin{pmatrix}4CH&2VS\\2SV^t&4CD\end{pmatrix}\end{fitmath}
   in the height convention of Section~\ref{sec:points}. For \(K_i\), retain its three
   coordinates and divide by two. All linear equalities here are integral.
\par\noindent(2)\enspace \textbf{N2.} Let \(L\) be the base or any finite layer of its tower, \(m=5^n\),
   \(n\ge1\), and let \(\rho_j\) be integral additive idele class characters
   unramified away from five. Use the free \(\mathbb Z/m\)-module \(J\)
   on \(e_1,\ldots,e_s,e\) with \(g e_j=e_j+\rho_j(g)e,\ ge=e\)
   via reciprocity. If the Kummer classes of points \(X_j\in E(L)\)
   have a common ordinary lift to \(E[m]\otimes J\) under projection off \(e\),
   then for every \(Y\in E(L)\)
   \begin{equation}\label{eq:joint}\sum_j p_{\rho_j}(X_j,Y)=0\bmod m.\end{equation}
   The pairing \(p\) is defined in step 3. For the divided-character computation
   in the quintic extensions the polarized certificate uses \(2p\), an
   equivalent vanishing test.

We establish N1 \textbf{without}
assuming equality of Mordell--Weil ranks and Selmer coranks in the tower.
That equality is a subsequent use of point witnesses. No axis argument,
G4 or G5 enters this theorem.

\subsection*{1. Coordinates and local cohomology}

The coordinates for the first pair were treated in Section~\ref{sec:bottom}. The reduced positive forms of discriminants \(-19,-91\) are respectively
\((1,1,5)\) and \((1,1,23),(5,3,5)\), by \(A\le\sqrt{|d|/3}\),
\(|B|\le A\le C\), positive boundary sign. Thus the class numbers \(h\)
are 1 and 2. For a finite idele \(x\) of either quadratic field set
\((g)=\mathfrak a(x)^h\), using its valuation ideal, and take
\(h^{-1}\log_6(x_v^h/g)\) at each of the two places over 5.
The generator ambiguity is \(\pm1\). This kills principal ideles, is additive,
and vanishes on local units away from five. Since \(5\nmid h\), the
two local unit characters determine all characters to \(\mathbb F_5\)
unramified outside five. Indeed a character vanishing there factors
through the class group. The two unit logarithms modulo 5 are independent
by \((1+5\mathbb Z_5)^5=1+25\mathbb Z_5\).
The sum is cyclotomic and the difference anticyclotomic.
Pull back by norm. On the four copies of the local units at five over either biquadratic base
the rows in order \(++,+-,-+,--\) are
\begin{fitmath}(1,1,1,1),\quad (1,1,-1,-1),\quad(1,-1,1,-1).\end{fitmath}
The Gram matrix is \(4I_3\), or \(2I_2\) at a quadratic base.
The maps are surjective integrally. This proves the coordinate assertion
for the chosen tower, without an assertion about all mod-5 characters of \(F'\).

Use global cochains unramified outside \(5,389,\infty\) over \(D_0\),
with \(T_5E\) tensored with the inverse tautological deformation.
For finite coefficients take any finite \(\Lambda\)-module annihilated
by a power of its maximal ideal \(\mathfrak m\). Take the mapping fibre of
the map to ordinary quotient cochains at 5 and full cochains at 389.
Archimedean Tate terms vanish. The following verifications justify this
model both before and after finite Shapiro induction.

\par\noindent\(\bullet\)\enspace At five the residual unramified quotient has Frobenius \(2^f\ne1\)
  for residue degree \(f\) a power of five. The connected line has
  nontrivial residual inertia, since the tame cyclotomic character of
  order four survives ramification of 5-power degree. Thus neither line
  has invariants, also with filtered deformations. Local duality for
  the two lines identifies the ordinary image and its dual condition
  as exact annihilators. For \(E[5^n]\) this image equals the local
  Kummer subgroup. Reduction has order prime to five, so each class
  comes from a formal point, whose division points can be taken in the
  formal group. Both orders are \(5^{n[L_v:\mathbb Q_5]}\) by the local
  point rank and the Euler characteristic for the connected line,
  whose dual also has zero invariants.
\par\noindent\(\bullet\)\enspace At 389 the extension is unramified over the split bottom primes.
  The Tate parameter has valuation one. Inertia fixes exactly the
  cyclotomic line on \(E[5]\), and \(389^f=-1\bmod5\). Consequently
  \(H^0=H^2=0\) by local duality, and \(H^1=0\) by the local Euler
  characteristic. Filtration gives acyclicity for the deformations.
\par\noindent\(\bullet\)\enspace Elsewhere \(E\) has good reduction, including at 2, 7, 11, 13 and 19.
  Good reduction persists over the ramified bottom field. The unramified
  condition equals the Kummer image by good reduction and is preserved by
  unramified induction in the tower. The additive reduction of some
  \textbf{twists over the rationals} does not enter these local complexes.

\subsection*{2. Minimal model over the integral algebra}

Use the mapping-fibre description and Poitou--Tate duality for Selmer
complexes \cite[Thm.~6.3.4 and Prop.~6.7.7]{Nek}.
The inversion lemma in Section~\ref{gen:first} spells out the local
argument. Its residual version uses the same lines over \(\F_5\)
and works also over each quadratic base.
Modulo \(\mathfrak m\) there are no global invariants on the module or
its dual, by the residual image in the bottom theorem. The local checks
give cohomology only in degrees 1 and 2, respectively the bottom
5-Selmer group and its dual. Both dimensions are \(r\) by that theorem.

Here are details ensuring reduction also works for nonflat coefficients.
Take the inverse limit of the mapping fibres modulo
\(\mathfrak m^s\). In each degree, continuous cochains at finite level
are the union over finite clopen partitions of functions constant on each
part. The graded piece in degree \(j\) of the coefficient filtration is
the residual cochain space tensored with
\(\mathfrak m^j/\mathfrak m^{j+1}\), as modules. Lifting the finitely
many values of each member of a residual basis therefore gives a basis
modulo every power, by induction. The completed terms are completions of
direct sums. This partition argument also gives coefficient change to
any finite module, with the induced differential.

Split the residual terms into boundaries, representatives \(A^i\)
of cohomology and complements \(U^i\) of cycles. Lift \(A^i,U^i\)
and use the actual images \(dU^{i-1}\) for the boundary summand.
These three families still form bases at every finite stage by the
graded argument. The subcomplex \(dU^{i-1}\oplus U^i\) contracts by
\(du\mapsto u,\ u\mapsto0\). It is degreewise split, so quotienting
retains this equivalence after every finite base change. The quotient
has the claimed ranks and a differential zero modulo \(\mathfrak m\).

For the reflections use the Shapiro model over \(\mathbb Q\) induced from
the base, summing over the primes above each local place. Enlarge the
set of places downstairs by the ramified primes of \(D_0\) and retain
the unramified local complexes upstairs there. Localization gives the
same Selmer complex \cite[Prop.~7.8.8(ii)]{Nek}.
At a ramified base prime among 7, 11, 13 and 19, inertia downstairs can
permute the induced summands. Each orbit stabilizer acts trivially on
its coefficient by good reduction and unramifiedness over \(D_0\).
Invariants give one copy per orbit and commute with coefficient change
(the permutation action factors through a group of order prime to 5).
Local double cosets and Shapiro over the residue field therefore recover
the sum of the upstairs unramified complexes. The tower over \(\mathbb Q\) has a complement of
order two or four by Schur--Zassenhaus, acting semilinearly by deck
transformations. Average the residual splittings over that group and
project each lifted sign vector by its sign idempotent. These operations
preserve the residual bases since the group order is a 5-unit. The
cancellation is then equivariant, carrying a nonstable quotient to its
conjugate. No commuting absolute Galois lifts are required.

At \((\mathbb Z/5^n)[G]\) Shapiro and duality identify kernel and cokernel
with the finite Selmer group and its dual, using coefficient of the identity
and inversion to identify the group ring with its dual. Reduction in \(n\)
on the cokernel is dual to inclusion of Selmer groups, and quotient maps
of groups correspond dually to restriction. Taking the limit in \(n\)
gives the asserted specialized presentation. The same presentation works
over \(\Lambda\) by the cofinal finite group-ring quotients and compactness
of the free terms (the image is closed). Equivalently take the dual of the
direct limit of the finite-level Selmer groups. At augmentation the
cokernel is free of rank \(r\) by the bottom theorem, so \(B(0)=0\).
The constant source is the completed point lattice and the target its dual.
This fixes their signs. We next identify the linear coefficients without
assuming a Bockstein comparison up to an unknown scalar.

\subsection*{3. Ordinary splitting, including ramified completions}

We use Mazur and Tate \cite{MT83,MT}. We include the relevant integral
splitting argument. Put \(\mathcal L=\mathcal O_E([O])\), with canonical
section \(s\) and rigidification \(e_0=(s/t)(O)\), \(t=-x/(y+1/2)\).
For fixed \(Y\) let \(D_Y\) be the complement of the zero section of
\begin{fitmath}\tau_Y^*\mathcal L\otimes\mathcal L^{-1}
 \otimes\mathcal L_Y^{-1}\otimes\mathcal L_O,\qquad \tau_Y(T)=T+Y.\end{fitmath}
The theorem of the square on the degree-zero bundle gives the extension
of \(E\) by \(\mathbf G_m\). Rigidification fixes the scalar in the group
law and the associativity comparison. Interchanging variables gives
the symmetric biextension.

After multiplying all points by a common integer prime to five they are
formal at all primes over 5, by step 1. Write
\(\epsilon=s/\sigma_5,\quad b_Y(T)=\epsilon(T+Y)e_0/(\epsilon(T)\epsilon(Y))\).
This is a Galois-equivariant homomorphic section on formal points,
including geometric formal torsion. In fact for
\(g_Y(T)=s(T+Y)e_0/(s(T)s(Y))\) the group law gives
\begin{fitmath}\frac{g_Y(S)g_Y(T)}{g_Y(S+T)}
 =
 \frac{\sigma_5(S+Y)\sigma_5(T+Y)\sigma_5(S+T)}
 {\sigma_5(S)\sigma_5(T)\sigma_5(Y)\sigma_5(S+T+Y)}.\end{fitmath}
To see the scalar, first take complex sigma in the invariant logarithm.
The right side is elliptic in \(S\) by cancellation of the quasi-periods.
Its divisor is \([-Y]+[-T]-[O]-[-T-Y]\) and initial term \(1/t(S)\),
as on the left. After clearing denominators this is a formal identity:
changing the constant in the sigma equation multiplies sigma by the
exponential of a quadratic in the invariant logarithm, which cancels
from this ratio. The odd solution with constant zero and leading term
\(t\) has rational coefficients. Thus the identity also holds for the
ordinary sigma. In the section \(b_Y\) the quotients use integral units
\(\sigma_5(t)/t\), so the identity extends across zero sums and converges
at every argument of positive valuation. Indeed \(s/t\) is an invertible
frame on the formal neighbourhood of the origin on the good integral
model, so \(\epsilon=(s/t)/(\sigma_5(t)/t)\) is integral with value \(e_0\)
at zero. Rigidified addition is integral there. The section identity
descends from characteristic zero by injectivity of inverting 5 on the
integral power series ring. It thus specializes even at geometric formal
torsion over ramified extensions, with \([m]b_Y(Z)=b_Y(O)=1\) for
\(Z\in V_m^+\).

Away from five use integral generators of the fibres over the smooth
identity component. The vertical difference for the addition isomorphism
is supported on the irreducible special fibre there and is zero by
rigidification along the identity. At the only bad places the type
remains \(\mathrm I_1\), so no component correction is required.
Choose a global lift of \(X\) in \(D_Y(L)\) by Hilbert 90. Apply \(\rho_v\)
to its ratio to the local section and sum over \(v\). The sum is finite
and the principal idele relation makes it independent of the lift.
This gives \(p_\rho(X,Y)\), divided by the square of the preliminary
multiplier if used. Bilinearity and symmetry follow from the two group laws.

For a point \(X\) formal at five let \(Q_\rho(X)\) be the character of
the idele given by \(\sigma_5(t(X))\) at five and with valuations
\(\max(0,-v(x(X))/2)\) elsewhere. Put \(Q_\rho(O)=0\).
The latter valuations are the intersections with the zero section.
The lift \(g_Y(X)\) gives the polarization
\(p_\rho(X,Y)=Q_\rho(X+Y)-Q_\rho(X)-Q_\rho(Y)\)
when the arguments are nonzero. Evenness and the substitutions
\((X,X),(-2X,X)\) give \(p_\rho(X,X)=2Q_\rho(X)\) and the remaining
cases (the order-two case follows by a prime-to-five multiplier).
The pairing is integral, even over the quintic layers for the divided
character: if a primitive character cuts out the first layer modulo 5,
its restriction there, or equivalently its pullback by norm, has image
in \(5\mathbb Z_5\).

\subsection*{4. Joint obstruction with finite coefficients}

Let \(V_m=E[m]\), \(W=D_Y[m]\). There is an exact sequence
\(0\to\mu_m\to W\to V_m\to0\).
Multiply \(X_j,Y\) and the given lift as in step 3. Choose global lifts
of the \(X_j\) to \(D_Y\). Put
\begin{fitmath}A=V_m\otimes J,\qquad
 P_* = A\times_{V_m^{\oplus s}}W^{\oplus s}.\end{fitmath}
The difference map \(A\oplus W^{\oplus s}\to V_m^{\oplus s}\) is onto.
Its long exact sequence matches the ordinary lift and the Kummer classes
of the chosen global lifts in \(H^1(L,P_*)\), uniquely since
\(H^0(L,V_m)=0\). In the further sequence
\begin{fitmath}0\longrightarrow e\mu_m\longrightarrow W\otimes J
       \longrightarrow P_*\longrightarrow0\end{fitmath}
only the \(e\)-coordinate in \(W\) needs choosing above its image in \(V_m\).
The boundary of the matched class lies in \(H^2(L,\mu_m)=\mathrm{Br}(L)[m]\).

Scaling the local lifts by \(t_j\) changes
the matched pair by \((0,(\kappa_m(t_j))_j)\) up to a matching ambiguity.
Lifting this difference by \(f(g)=\sum e_j\kappa_m(t_j)(g)\) gives
\begin{fitmath}df(g,h)= e\sum_j\rho_j(g)\,g\kappa_m(t_j)(h)\end{fitmath}
in additive notation, with differential \(gf(h)-f(gh)+f(g)\).
Take \(t_j\) to be the actual lift divided by its reference and
\(\kappa_m(t)(g)=g(\sqrt[m]{t})/\sqrt[m]{t}\). Thus the character
comes first in every cup product. With the reciprocity convention of
\cite[(11.3.5.2)]{Nek}, and \(a\bmod m\mapsto a/m\bmod\mathbb Z\),
\begin{fitmath}\operatorname{inv}_v(\bar\rho_j\cup\kappa_m(t_j))
 =\bar\rho_j(\operatorname{rec}_v(t_j))/m
 =\rho_{j,v}(t_j)/m\pmod{\mathbb Z},\end{fitmath}
where the bar denotes reduction modulo \(m\). Inverting reciprocity or
reversing cup order changes all signs together. The inverse tautological
action likewise replaces the positive first-order cocycle by its negative,
absorbed by replacing the single common \(e\) by \(-e\). Only the resulting
kernel inclusion is used.

We justify the zero contribution of the reference classes, including
the matching ambiguity.

\par\noindent\(\bullet\)\enspace At five the ordinary lift comes from the connected line tensored with
  \(J\), uniquely on its image because the quotient has no invariants.
  The section \(b_Y\) maps connected \(m\)-torsion to \(W\).
  Tensoring with \(J\) lifts the entire matched class. Indeed formal
  division points identify its projected classes with the Kummer classes
  of \(b_Y(X_j)\). There is no matching ambiguity because \(V_m\)
  satisfies \(H^0(L_v,V_m)=0\) at every finite layer by step 1, since
  neither the connected line nor the ordinary quotient has residual invariants.
\par\noindent\(\bullet\)\enspace At other good places use integral generators. The modules and reference
  classes are unramified since multiplication by \(m\) on the smooth
  extension is étale there. Inflation on \(H^1\) is injective, hence
  matching works over the residue field. A different match differs by
  the boundary of an invariant in \(V_m^{\oplus s}\), which also inflates
  from the residue field. The further boundary vanishes by its
  5-cohomological dimension one.
\par\noindent\(\bullet\)\enspace At 389 the \(V_m\) and deformed cohomology vanish by step 1.
  Divide \(X_j\) locally by \(m\), lift to an integral generator and
  multiply back. The discrepancy from a reference generator is a unit
  killed by the unramified character. There is no archimedean term.

Use the ratios of the global lifts to the reference lifts as \(t_j\).
Global reciprocity annihilates the sum of local invariants, giving N2
after cancelling the square of the common unit multiplier. This argument
does not require a class number computation in any quintic field.

\subsection*{5. One integral identification of the target}

Let \(B_a\) be the coefficient of variable \(a\) in \(B\), and let
\(H_a\) be the matrices of \(p_{\rho_a}\) on the bottom point basis.
For the coordinate characters the variables on \(J\) send \(e_a\)
to \(e\), with all other products zero, up to one simultaneous sign.
Since \(B(0)=0\), the ordinary lifting condition in the minimal model
is exactly \(\sum B_a X_a=0\bmod m\). The point basis fills all
source coordinates modulo \(m\). Applying N2 and testing against the
full basis gives
\begin{fitmath}\ker(\sum B_a X_a)\ \subseteq\ \ker(\sum H_a X_a)
 \quad\text{over }\mathbb Z/5^n\text{ for every }n .\end{fitmath}

For clarity we spell out the field factors in \(H_a\).
The positive local logarithm gives the negative of the normalized
SW cyclotomic form on rational points by step 3. This applies to twists
as well. Indeed on \(K_i\) transport \(X'=d x,\ t'=t/\sqrt d\),
\(d=-i\). Ordinary sigma satisfies
\(\sigma_d(t/\sqrt d)=\sigma_1(t)/\sqrt d\) by the coefficient
rule for the constant at every precision and the differential equation.
For a multiple on the smooth identity components of the rational twist,
at each \(\ell\mid d\) one has \(v_\ell(X')\le0\), since \(X'=0\)
in the reduced affine cubic is singular. Thus for the rational
abscissas \(\operatorname{den}(x)=|d|\operatorname{den}(X')\).
Taking the two logarithms of the squared sigma quotient cancels the
extra factor (a sign is killed). The pullback over \(K_i\) therefore
gives twice the rational cyclotomic self-pairing, and over either biquadratic base
four times. Alternatively this follows by norm compatibility of the
rigidified sections.

For the pair \((11,19)\) the following gives the mixed columns
in the same convention. Write \(h_i\) for the rational twist
height and set \(D=\operatorname{diag}(h_i)\) in the indicated order.
On \(K_i\) the difference character pairs \(P,Q\)
with \(R_i\) in a column \(v_i\). In detail take
\(V=[9](S+R_i)\), \(S=P,Q\), let \(g\) generate the denominator
ideal of \(x(V)\) and use the first embedding followed by its
conjugate. With \(z=t(V)\) one obtains
\[
 v_i(S)=\frac{1}{2\cdot9^2}\log_6
 \frac{\sigma_5(z)^2/g}{\sigma_5(\bar z)^2/\bar g}.
\]
The denominator ideal is principal in \(K_i\). Its generator
is unique up to sign. This formula follows by evaluating
\(Q_\rho(V)\), since the difference character kills both
self-pairings. The values from \texttt{heights.gp} modulo 625 are
\[
 H=\begin{pmatrix}550&128\\128&89\end{pmatrix},\quad
 (v_{11},v_{19})=\begin{pmatrix}608&529\\146&95\end{pmatrix},
 \quad(h_{11},h_{19})=(303,91).
\]

For the second pair the mixed columns are computed in
Section~\ref{gen:bottom}, step 3, since \(Q_\rho\) vanishes
on either sign separately by evenness and reflection. Pulling up from
\(K_i\) to the biquadratic field doubles the column by norm. Other entries vanish by
the two sign actions. Hence \(H_C\) is invertible by the three unit
determinants. Setting the other inputs to zero modulo 5 in the kernel
inclusion makes \(B_C\) invertible. Taking \(X_C=-B_C^{-1}B_a X_a\)
at every precision for each other variable gives
\(B_C^{-1}B_a=H_C^{-1}H_a\) integrally. Left multiplication by
\(H_C B_C^{-1}\) identifies the targets simultaneously. Multiplying
all forms by \(-1\) and negating both twist basis vectors gives exactly
the signs in N1. In particular \(\det B\ne0\), so \(B\) is injective
over \(\Lambda\). This finishes both proofs.

\subsection*{6. Passage to the parameter matrix}

Over either base the mixed-column matrix \(V\) is invertible modulo 5.
Normalize on the left by the inverse cyclotomic coefficient and conjugate
by the block diagonal change of basis with blocks \(-H^{-1}V/2,I_2\)
(new-to-old convention). The linear term becomes
\begin{fitmath}\begin{pmatrix}CI_2&-S\\-SA&CI_2\end{pmatrix},\qquad
 A=D^{-1}V^t H^{-1}V/4.\end{fitmath} For the second base this gives \begin{fitmath}A\equiv
 \begin{pmatrix}456&121\\173&596\end{pmatrix}\pmod{625}.\end{fitmath}
Its determinant is \(218\bmod625\). Thus
\((a,b,c,d)=(1,1,3,1)\bmod5\), \(\Delta=3\).
For G6 both ratios are 3. For G7 at \(C=0\) the mixed monomial is
nonzero when \(TU\ne0\). At \(C=1\), the values at the four ordered
pairs of nonzero squares \((1,1),(1,4),(4,1),(4,4)\) are \(2,3,3,1\).

For the first base, before the block conjugation but after
normalising the pure cyclotomic coefficient, the reduction is
\begin{equation}\label{eq:D}
 D=CI_4-TX-UZ,\quad
 X=\begin{pmatrix}0&0&3&0\\0&0&2&0\\2&4&0&0\\0&0&0&0\end{pmatrix},
 \quad Z=\begin{pmatrix}0&0&0&2\\0&0&0&1\\0&0&0&0\\3&0&0&0\end{pmatrix}.
\end{equation}
To put \eqref{eq:D} in this form, conjugate first by
\(\operatorname{diag}(B,I_2)\), with \(B=\left(\begin{smallmatrix}3&2\\2&1\end{smallmatrix}\right)\).
The upper right block of the action becomes \(S\).
The lower left block is
\(S\left(\begin{smallmatrix}2&4\\3&0\end{smallmatrix}\right)B\).
Thus the first tower has \(A=(4,3;4,1)\) in row notation, so in the notation of Section~\ref{gen:parameter} use \(\mathcal S=(2,1),R_0=(1,3)\) in diagonal notation. Here \(\Delta=2\), so \(\Delta/a=3\) and \(\Delta/d=2\)
are nonsquares (G6). The indicated substitution carries the
pencil to \(A_*\) and preserves \(TU\ne0\), giving G7 by the
same four evaluations. The second tower already has \(A_*\). This change of generators concerns a linear pencil with variable coefficients. Indeed the two numerical matrices alone have different traces.

For reference, the initial determinant in either case, divided by
the pure cyclotomic coefficient, is
\begin{equation}\label{eq:initial}
 C^4+\ell_i C^2T^2+\ell_j C^2U^2+\det(A)T^2U^2,\qquad
 \ell_i=-A_{11},\quad\ell_j=-A_{22}
\end{equation}
for the ordered pair \((i,j)\). Over \(K_i\) it is
\(C(C^2+\ell_i T_i^2)\). In particular for \(11,19,91\)
the three values of \(\ell\) modulo 625 are \(536,169,29\).
To check that the linear calculation applies to the presentation of
Theorem~\ref{paramT}, write the normalized matrix as
\(\sum_{j\ge0} C^j B_j\) over \(\mathbb Z_5[[T,U]]\).
With \(I=(T,U)\), \(B_0\in IM_4,\ B_1\equiv I_4\bmod I\).
The map \(Z\mapsto-(B_0+\sum_{j\ge2}Z^jB_j)B_1^{-1}\)
is a strict \(I\)-adic contraction on \(IM_4\). Its unique fixed point
gives \(B=(CI_4-Z)P\) by factoring \(C^jI_4-Z^j\) on the left.
The constant matrix of \(P\) at the origin is the identity, so this
factorization preserves every cokernel. The linear part of \(Z\) gives
G1. For each reflection \(\eta\), the averaged sign bases give
\(B^\eta=\varepsilon B\varepsilon'\) with diagonal sign matrices.
After normalising the pure linear \(C\)-coefficient the two signs agree.
Thus \(Z^\eta\) and \(\varepsilon Z\varepsilon^{-1}\) solve the
same reflected fixed-point equation. Uniqueness gives G2. No zero-block hypothesis
was used. On either axis the matrix divided by its sole variable has
residual characteristic polynomial \(x^2(x^2-a_i),\ a_i=-\ell_i\), so the two simple
lines and the rank-two summand are defined integrally by coprime lifting.
Showing the rank-two block itself vanishes is the separate G3 argument.

%% file: arithmetic/axes.tex
\subsection{Two point orbits on each axis}\label{sec:orbits}
We need a nonzero projection at each exact conductor, with each
of two reflection signs. A test in a group of order five is
enough. In particular, we can avoid computing the index of a
Heegner point or dividing a norm-compatible class by an
augmentation variable.

\subsubsection*{The propagation test}
Fix \(\{i,j\}=\{11,19\}\). Write \(K_{i,h}\) for the degree
\(5^h\) layer of the anticyclotomic tower of \(K_i\) and put
\(M_h=F K_{i,h}\). Write \(\sigma\) for a compatible generator
over \(F\). The reflection \(c_j\) acts trivially on \(K_{i,h}\)
and commutes with \(\sigma\).
For \(h>0\) put \(\tau_h=\sigma^{5^{h-1}}\), acting on \(M_h\).

\begin{lemma}\label{lem:propagate}
Suppose \(\mathcal P_h\in E(M_h)\), \(h\ge0\), and
\[
 \Tr_{M_{h+1}/M_h}\mathcal P_{h+1}=a_5\mathcal P_h-\mathcal P_{h-1}\quad(h\ge1).
\]
If \((\sigma-1)\mathcal P_1\ne0\) in \(E(M_1)/5\), then
\((\tau_h-1)\mathcal P_h\ne0\) in \(E(M_h)/5\) for every \(h>0\).
The projection of \(\mathcal P_h\) to each primitive character of
\(\operatorname{Gal}(M_h/F)\) is nonzero.
\end{lemma}
\begin{proof}
Restriction on points modulo five is injective throughout the
tower. Indeed any fifth division point in the larger field is
unique there since there is no 5-torsion, hence descends. If
\(\mathcal P_{h+1}\) were invariant modulo five under \(\tau_{h+1}\),
its trace would vanish modulo five even downstairs. Applying
\(\tau_h-1\) to the recurrence contradicts the induction hypothesis
since \(a_5=-3\). A torsion difference would be divisible by five.
Thus \(\mathcal P_h\) has a nonzero component outside the preceding layer
over \(\Q\). All primitive characters form one rational orbit.
\end{proof}

\subsubsection*{The two systems of points}
First let the pair be \((11,19)\). Use the CM curve of maximal order in \(K_i\) with invariant
\(-32768\) or \(-884736\), respectively. Both class numbers
are one, as follows from the Minkowski bound and inertness of 2.
Choose one of the two horizontal \(N_0\)-kernels. It stays marked
under the isogenies below. Write \(C_i(f)\) for the ring class
group of conductor \(f\). The exact sequence for orders and
\(\mathcal O_{K_i}^\times=\{\pm1\}\) give
\[
 C_i(f)=
 (\mathcal O_{K_i}/f)^\times/(\Z/f)^\times,\qquad
 C_i(j5^s)=C_i(j)\times(\Z/5^s)^\times\quad(s\ge1).
\]
At 5 the last factor uses the ratio of the two components.
The main theorem of complex multiplication \cite{Shim}
identifies these
ideal actions with the Galois orbits of the marked pairs.
Concretely, in an eigenbasis of the split order at 5, quotient
by the line \((1,u)\) modulo \(5^s\), \(u\) a unit. Rescaling
the lattice gives \(y\equiv ux\bmod5^s\), locally free of rank
one over the order of conductor \(5^s\). Multiplication changes
\(u\) by the component ratio. The five outward neighbours are
the five lifts of \(u\). At \(j\), the nonhorizontal lines are
exactly the lines generated by units of \(\mathcal O_{K_i}/j\)
under a rank-one identification. This follows by excluding the
two coordinate lines in the split case. In the inert case every
line qualifies. The actions at \(j\) and at 5 commute.

For the plus system take conductor \(5^{h+1}\), apply \(\phi\)
to an outward compatible path, and sum over \(\mu_4\) in the
last factor. Denote the resulting point by \(\mathcal P_h^+\).
For the minus system start at conductor \(j\). Use the quadratic
character \(\rho=\chi_{-j}\circ N_{K_i/\Q}\) on \(C_i(j)\).
It is trivial on rational ideles, has conductor \(j\mathcal O_{K_i}\),
and cuts out \(F/K_i\). Let \(Z_i\) be the sum at conductor \(j\)
weighted by \(\rho\). At conductor \(j5^{h+1}\) sum over
\(C_i(j)\) with the same weights and over \(\mu_4\), obtaining
\(\mathcal P_h^-\). These sums lie in \(E(M_h)\) with \(c_j\)-signs
\(+,-\), respectively. In particular the minus sum uses no
division by \(|C_i(j)|\), which is 20 or 10.

We spell out the Heegner trace relation
\cite{Gross} for the two sums. For \(h\ge1\) one inward neighbour accounts for the subtracted
point in Lemma~\ref{lem:propagate}. Summing the five outward
neighbours gives precisely the trace. At the root of the minus
system the two horizontal moves act trivially on the weighted
sum because 5 splits in \(K_j\). At the next step each of the
four outward paths has one parent. Thus
\[
 \mathcal P_0^-=(a_5-2)Z_i=-5Z_i,\qquad
 \Tr_{M_1/F}\mathcal P_1^-=a_5\mathcal P_0^--4Z_i=11Z_i .
\]
Consequently \(Z_i\notin5E(F)\) suffices for the minus test:
an invariant modulo five upstairs would have zero trace modulo five.

\subsubsection*{Four finite witnesses}\label{sec:witness}
Here \(\ell\) is a prime of reduction and \(m_\ell=\#E(\F_\ell)\).
The data satisfy \(\ell=(1+fl)^2+i(fr)^2\), so the prime
splits completely in the ring class field of conductor \(f\).
For \(f=j\) this includes \(F\). For \(f=25\) the plus test
already takes place over \(K_{i,1}\), and its nonvanishing persists
over \(M_1\) by restriction. Define \(d_\ell(B)\) by
\[
 [m_\ell/5]B=[d_\ell(B)]\, [m_\ell/5]P .
\]
In each row \(5\Vert m_\ell\) and the point on the right before
multiplying by the digit has order five. The result column gives
the five digits for the plus orbit or one digit for the minus
base sum.
\[
\begin{array}{rrrrrrl}
 i&f&\ell&l&r&m_\ell&\text{result}\\ \hline
 11&25&105048101&362&58&105041470&(0,1,4,4,1)\\
 19&25& 45712301& 96&58&45710915 &(2,3,4,1,0)\\
 11&19&18535793&-22&68&18532590 &4\\
 19&11&188827&25&7&188140&4
\end{array}
\]
Here are the details needed to reproduce and interpret the table.
The coordinate triples \(A,L,R\) and the scaling of the quotient
by \(A\) are specified in \texttt{certificates/axes.py}. The
test verifies primality, the order of \(A\), and all \(f^2\)
distinct linear combinations of \(L,R\) on the auxiliary curve.
For each of the 70 terms the supplementary file
\texttt{independent/expected.jsonl} records the line, coefficient
and image coordinates. The separate check sums these points
before projecting each total to its group of order five.
The target order follows by factoring \(m_\ell\), checking the
order of \(P\) by multiplication, and verifying that this order
exceeds the width \(4\sqrt\ell\) of the Hasse interval.

Ring class splitting alone does not give a rational mark.
On each source we check \(A\ne O,\ [389]A=O\) directly.
In table order \(\ell\bmod389\) is \(207,133,332,162\).
Frobenius fixes \(A\) and has determinant \(\ell\), hence has
distinct eigenvalues \(1,\ell\bmod389\). Since \(\ell\) splits
in \(K_i\), Frobenius commutes with the CM order. Its fixed
line is therefore stable under that order and is horizontal. Good reduction identifies the prime-to-\(\ell\)
torsion with that of a CM lift, allowing a quadratic twist of the
model. The horizontal quotient is isomorphic to the original
curve. Scaling back gives the reduction, up to sign and conjugation,
of the norm-\(N_0\) endomorphism
\[
 (15+11\sqrt{-11})/2\quad\text{or}\quad(25+7\sqrt{-19})/2 .
\]
Indeed both primes above \(N_0\) are principal and neither
special fibre has extra automorphisms. Denote this endomorphism
by \(\eta\). In the basis \(L,R\), the two columns of its action
modulo \(f\), in table order, are
\[
 ((14,0),(0,1)),\quad ((19,0),(0,6)),\quad
 ((16,10),(16,7)),\quad ((4,2),(6,4)).
\]

For \(f=25\) the eigenvalues differ by a unit. For each unit \(u\)
sum the image for kernel \(L+uR\) in slot \(b\) if
\(u^4=6^{4b}\bmod25\). Each slot contains four images. These are
the conjugates of \(\mathcal P_1^+\), up to a common shift and reversal.
For \(f=j\) take one vector \(V\) on each projective line and
use the weight
\[
 \left(\frac{\det(V,\eta V)}{j}\right).
\]
In the quadratic algebra modulo \(j\), the determinant is the norm
of \(V\) times the determinant for the vector 1, since multiplication
by \(V\) commutes with \(\eta\). The second factor is a unit because
the discriminant of \(\eta\) is prime to \(j\). Thus the weight
drops the horizontal lines and gives the genus character on all
others up to one common sign. Choosing the other horizontal mark
at \(N_0\) changes the image by Fricke and a class translation.
Fricke acts as \(-1\) since \(a_{389}=1\) and the rational cusp
difference has zero image (the rational torsion is trivial by
the reduction argument in Section~\ref{sec:bottom}). These choices
preserve the two tests.

For clarity, the isogeny calculation on \(y^2=x^3+ax+b\) uses
one representative \((s,t)\) per pair of opposite nonzero kernel
points. Set \(v=2(3s^2+a)\), \(w=4t^2\). The quotient has
coefficients \(a-5\sum v,b-7\sum(sv+w)\), with map
\[
 X=x+\sum\big(v/(x-s)+w/(x-s)^2\big),\qquad Y=y\,dX/dx .
\]
These are the paired addition formulas of V\'elu \cite{Velu}. Apply them
also to the mark and evaluate the two modular ratios of
Section~\ref{sec:bottom}. For each of the 70 images a second
evaluation uses
\(x(B)+\sum_{0\ne V\in H}(x(B+V)-x(V))\) for the quotient
abscissa of every multiple \(B\) of the mark and sums the
\(U_{k,r}\) directly. Both target coordinates agree.
A fifth multiple has digit zero. The two nonconstant tuples
therefore certify the plus tests, and the two nonzero sums
certify the minus tests. Lemma~\ref{lem:propagate} gives both
projections at every positive conductor.

%% file: proofs/axes.tex
\subsection*{The class-number-two correction}

For the second pair the order class group has a contribution
from the maximal order at discriminant \(-91\). We keep that
subgroup in the orbit sums. The propagation test remains unchanged.

\subsubsection*{The orbits and traces}

Let \(\{i,j\}=\{19,91\}\) and \(C_i(f)\) be the class group of the
order of conductor \(f\) in \(K_i\). The exact sequence for orders is
\begin{fitmath}1\to(\mathcal O_{K_i}/f)^\times/(\mathbb Z/f)^\times
 \to C_i(f)\to\mathrm{Cl}(K_i)\to1.\end{fitmath}
For \(f=a5^{h+1}\) with \(a=1\) or \(j\), the kernel of
\(C_i(f)\to C_i(a)\) is the ratio group \((\mathbb Z/5^{h+1})^\times\).
The orders of \(C_{19}(91),C_{91}(19)\) are
\((7-1)(13+1)=84,\ 2(19-1)=36\), respectively. Thus the entire
5-primary subgroup is the cyclic order \(5^h\) part of the ratio
group. Complex conjugation acts on this group by inversion.
The corresponding field of degree \(5^h\) over \(K_i\) is the
anticyclotomic layer \(K_{i,h}\), by the local ratio and Section~\ref{gen:control}, step 1.
The prime-to-five subgroup \(D_f\) maps onto \(C_i(a)\) with kernel
of size four. This suffices without splitting the class group sequence.

Choose a horizontal 389 mark, then a compatible outward path at five
starting at conductor \(a\). Use the main theorem of complex multiplication
for the marked pairs as in Section~\ref{sec:orbits} \cite{Shim}
and the prime-level modular map of Section~\ref{sec:bottom}.
The local lines at five are \((1,u)\) for units \(u\) modulo \(5^{h+1}\).
The five lifts of \(u\) give precisely the outward neighbors, while
the parent is the unique inward neighbor for positive 5-depth.
For \(a=1\), sum the images over \(D_f\) to get \(\mathcal P_h^+\).
For \(a=j\), weight that sum by the pullback of the genus character
\(\rho=\chi_{-j}\circ N_{K_i/\mathbb Q}\) of \(C_i(j)\), giving \(\mathcal P_h^-\).
This character is trivial on rational ideles, has conductor \(j\)
over \(K_i\) since the discriminants are coprime, and cuts out
\(F'/K_i\). Consequently the sums lie in \(M_h=F'K_{i,h}\) with
opposite signs under the reflection of \(K_j\).
Write \(Z_i\) for the weighted sum at conductor \(j\).

The degree-five kernel at consecutive levels acts transitively on
the five lifts. The prime-to-five subgroups project isomorphically,
so the Hecke sum over the six neighbors gives, for \(h\ge1\),
\begin{fitmath}\operatorname{Tr}_{M_{h+1}/M_h}\mathcal P_{h+1}^\pm
 =a_5\mathcal P_h^\pm-\mathcal P_{h-1}^\pm .\end{fitmath}
At the root of the negative system both horizontal moves have weight
one since 5 splits in \(K_j\). At the next step there are four parents
counted with multiplicity over each conductor-\(j\) pair. Thus
\(\mathcal P_0^-=(a_5-2)Z_i=-5Z_i\) and
\(\operatorname{Tr}_{M_1/F'}\mathcal P_1^-=a_5\mathcal P_0^--4Z_i=11Z_i\).
These are the usual Heegner trace relations \cite{Gross}, also directly obtained by the marked-kernel count above.

\subsubsection*{Finite witnesses and their interpretation}

Use the two programs below from the package root. The second reads
the two coefficient lists in \texttt{inputs/norm-one/toric/}.

\par\noindent\texttt{node second-instance/bottom/cm.cjs}

\par\noindent\texttt{node second-instance/bottom/axes.cjs}

\texttt{cm.cjs} certifies the class polynomials
\begin{fitmath} X+884736,\qquad X^2+10359073013760X-3845689020776448.\end{fitmath}
For \(-91\) use the principal form and \((7,7,5)\), which represents
the nonprincipal ramified ideal \(\mathfrak q_7\) since no element has
norm 7. These exhaust the two classes. The arguments for \(j\) have
\(q=-\exp(-\pi\sqrt i/A)\) for \(A=1\) or 7. Use
\(1728E_4^3/(E_4^3-E_6^2)\), enclosing through 40 terms. For
\(|q|<1/64\) each tail is bounded by
\(1008\cdot41^6/64^{41}<10^{-50}\) since \(\sigma_5(n)\le n^6\)
and the ratio of successive majorants is below one half.
All enclosures use outward integer rounding at scale \(10^{50}\),
42 arctangent terms and 60 exponential terms after dividing the
argument by 64. Six squarings restore the exponential. Integrality
of the class polynomials and unique integers in the resulting intervals
prove the coefficients.

\texttt{axes.cjs} uses one prime per witness.
Here \(p\) in the table is the auxiliary residue characteristic.
The right column gives digits with respect to the reduction of \(P\),
after multiplication by \(\#E(\mathbb F_p)/5\).

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccccc}\toprule
\(i\) & sign & conductor & \(p\) & \(\#E(\mathbb F_p)\) & counts per slot & digits \\
\midrule
19 & + & 25 & 45712301 & 45710915 & 4 & 2,3,4,1,0 \\
19 & \ensuremath{-} & 91 & 12305345599 & 12305212040 & 84 & 3 \\
91 & + & 25 & 91826321651 & 91826146980 & 8 & 4,0,4,2,0 \\
91 & \ensuremath{-} & 19 & 1183499171 & 1183519805 & 36 & 4 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

Here are details of the certificate.

\par\noindent(1)\enspace Put \(n=f\) for \(i=19\), \(n=7f\) for \(i=91\).
   The last four calls in the program specify \(l,r\) with
   \(p=(1+nl)^2+i(nr)^2\). Thus the prime splits completely in the
   ring class field at conductor \(f\). Primality is checked by trial
   division, and the target group order by factoring the proposed order,
   verifying annihilation and the exact order of \(P\), which exceeds
   \(4\sqrt p\). The target has 5-valuation one.
\par\noindent(2)\enspace Choose a curve at a root of the class polynomial, allowing a quadratic
   twist, and verify a rational mark of order 389. Its Frobenius eigenvalues
   are \(1,p\) distinct modulo 389. As the source is ordinary split CM,
   the marked line is horizontal. The horizontal quotient is isomorphic
   to the source since the primes above 389 are principal, generated by
   \((25+7\sqrt{-19})/2\) or \(5+2\sqrt{-91}\), up to conjugation.
   The program constructs the endomorphism by the paired Vélu formula
   of Section~\ref{sec:orbits} (Four finite witnesses) and a scaling back, checking the resulting curve. All
   prime-to-\(p\) kernels lift with the CM curve. Changing the horizontal
   orientation acts by a class translate and Fricke (sign \(-1\) on \(E\)),
   so preserves both nonvanishing tests.
\par\noindent(3)\enspace At \(i=91\), the degree-389 endomorphism on 7-torsion has just one
   eigenline, the kernel of the ramified ideal. Indeed the nonconstant
   term \(\pm2\sqrt{-91}\) is nonzero nilpotent modulo 7 in the maximal
   order and 7-torsion is free of rank one over that algebra. The code
   checks a vector on the eigenline, allowing either sign of the
   endomorphism. Adjoining this order-7 kernel to an order-\(f\) line
   gives the second CM class, with the transported mark. In the
   order of conductor \(f\), this ideal still squares to the principal
   rational ideal \((7)\), so it gives the same 5-primary label.
   In the negative sum its character is \(\chi_{-19}(7)=1\).
   Thus both classes contribute with the same relative weight.
\par\noindent(4)\enspace Write \(\eta\) for the endomorphism used to read the quadratic algebra.
   At \(i=19,f=91\) the 389 endomorphism is scalar modulo 7. Instead
   use the verified self-isogeny of degree 5 with trace \(\pm1\),
   generating the maximal order. Elsewhere use degree 389. The code
   obtains a cyclic vector \(T_0\) by verifying that all \(f^2\)
   combinations of \(T_0,\eta T_0\) are distinct, and tests the quadratic
   relation on it. At 25 the eigenvalues are distinct modulo 5.
   In an eigenbasis the slot of the line \((1,u)\) is
   \(u^4=6^{4s}\bmod25\), up to translation and reversal.
   At squarefree \(f=j\) take one projective representative \((a,b)\)
   per prime factor, combined by CRT. Its norm
   \(a^2+ab\operatorname{Tr}\eta+b^2\deg\eta\) has Jacobi symbol zero
   exactly when a local line is horizontal. Otherwise that symbol is the
   weight up to a common sign, by multiplication in the quadratic algebra.
   The nonhorizontal counts are \(6\cdot14\) and \(2\cdot18\).
\par\noindent(5)\enspace The quotient map carries the original mark to each target mark.
   To evaluate the modular map, sum the paired products of abscissas
   over \(1\le s\le194\). The other half is identical and cancels in
   the ratios. Both denominators are checked invertible and all image
   points satisfy the target equation. The negative sums are nonzero
   after projection, so \(Z_i\notin5E(F')\). The positive tuples
   are nonconstant, hence certify noninvariance modulo 5. This uses
   only nonvanishing and does not identify a global scalar from
   reduction at one prime. The negative digit 4 in the final row
   differs by the permissible common sign from 1 in the
   original implementation.

\subsubsection*{Propagation and G3}

For the pair \((19,91)\), replace \(F\) throughout the propagation test by \(F^\prime\) and apply Lemma~\ref{lem:propagate} to
the two systems above. The first positive test is nonconstant and
the trace of the first negative point is nonzero modulo five by
the certificate for \(11Z_i\). Thus both systems satisfy the same
noninvariance test used for \((11,19)\). For clarity, if a lift were
fixed modulo five by the last subgroup of order five then its trace
would vanish modulo five downstairs. Restriction is injective modulo
five since a fifth division point, if present, is unique. Applying
\(\sigma^{5^{h-1}}-1\) to the trace recurrence contradicts the
preceding noninvariance since \(a_5=-3\) is a unit. The two opposite
signs therefore supply the primitive components at each exact conductor.

Write \(F_0\) for either biquadratic base.
\subsubsection*{Exhaustion on the axes}
Over \(F_0\) the resulting lower bound at level \(h\) is
\(4+2(5^h-1)\). On specializing \(B\) to the axis, divide by
the parameter \(X=\sigma-1\). The constant matrix has rank two
modulo five. Eliminating two pivots and restoring \(X\) leaves
\(XI_2\) and a two-by-two block. The first contributes two to
the rational corank at level \(h\), and the second at most
\(2\cdot5^h\). The point lower bound forces equality. The remaining
block, including its factor \(X\), vanishes also at the trivial
character. Thus the entire block is zero modulo \(\omega_h=(1+X)^{5^h}-1\) since this
quotient is free over \(\Z_5\). As \(\omega_h\) tends to zero
in the maximal-ideal topology, the block vanishes identically.
The two signs and the asserted multiplicities follow. Over \(K_i\)
the same calculation uses the plus orbit and a single residual
row and column.

In the Hensel splitting of the monic matrix the two simple lines
already account for the two unit pivots. The same corank bound
forces the remaining block itself to vanish modulo every
\(\omega_h\), proving G3.

%% file: arithmetic/cyclic.tex
\subsection{The three quintic certificates}
Write \(D_0=K_i\) or \(F_0\) as above and use \(r=3\) or \(4\).
For a primitive direction \(\rho=(x,y,z)\) substitute
\((1+X)^x-1,(1+X)^y-1,(1+X)^z-1\) in \(B\), dropping
the unused variable over \(K_i\). We work in \(\Z_5[[X]]\).
The zero set of the normalized determinant \eqref{eq:initial}
on \(\mathbb P^2(k)\) consists of the two axes and the four
listed points. This follows by testing the squares \(0,1,4\).
The four points with \(x\ne0\) are simple. Over \(K_i\) one
must also allow \(x=0\), the single axis. Elsewhere the
presentation is \(X\) times an invertible matrix.

\subsubsection*{Quintic fields and points}
For \(i=11,19\), respectively, define \(L_i\) by a root of
\begin{align*}
 f_{11}(y)&=y^{10}+20y^8-50y^7+95y^6-450y^5+850y^4\\
 &\hspace{13mm}-750y^3+915y^2-1225y+801,\\
 f_{19}(y)&=y^{10}-y^9+5y^8-11y^7+19y^6-36y^5\\
 &\hspace{13mm}+52y^4-60y^3+77y^2-68y+23 .
\end{align*}
Here are the finite tests in \texttt{points/ten.gp}. Each
\(f_i\) is irreducible over \(\Q\) and has five roots
in \(L_i\). All five automorphisms fix \(w=\sqrt{-i}\).
Orient \(w\) by the condition that the principal prime in the
third column has five degree-one factors. Write \(u_1,u_2\) for
the images of this generator at the first and second places over five,
respectively, with \(w\equiv2\) for 11 and \(w\equiv1\) for 19
at the first place modulo five.
\[
\begin{array}{r|r|c|c|c}
 i&\operatorname{disc} L_i& \text{generator}&
       (\log_6 u_1,\log_6 u_2)\bmod5& b\bmod25\\\hline
 11&-11^5\,5^{16}& (1+w)/2 &(3,1)&3\\
 19&-19^5\,5^{8} & (7+w)/2 &(0,1)&11
\end{array}
\]
Thus \(L_i/K_i\) is cyclic of degree five and unramified away
from five. By class number one and the equality
\((1+5\Z_5)^5=1+25\Z_5\), any degree-five character here is
a linear form in the two local unit logarithms modulo five.
The nonzero row of digits of the split prime forces that form,
up to scale, to be
\[
 \rho_b=(1+b)\log_6 u_1+(1-b)\log_6 u_2 .
\]
We use the same symbol for the indicated lift. As a check independent of the choice of a lift modulo 25,
\eqref{eq:initial} predicts \(b^2=-1/\ell_i\bmod5\).
The values \(\ell_{11}\equiv1,\ell_{19}\equiv4\bmod5\) give
\(\{\pm2\},\{\pm1\}\), respectively. The split-prime rows above
give \(3,1\bmod5\), one member of each pair. This checks the
relative normalizations of the height columns and the two unit
characters. The two choices in the last column will be justified
by the determinant below. The file \texttt{independent/points.json}
gives coordinates in the power basis for an alternative verification
of the fields, automorphisms and points below.

For the point certificate take the two integer polynomials
\texttt{p11}, \texttt{p19} in \texttt{points/ten.gp}. Each is irreducible
of degree ten and has five roots in the corresponding field.
For a root \(x_0\), the polynomial
\(z^2+z-x_0^3-x_0^2+2x_0\) has two roots there. Fix one
point \(Z_i'\) so obtained. All choices differ by an
automorphism and a sign, which preserve the height test below.
Fix the automorphism \(\sigma\)
whose image of the field generator has coefficient of \(y^9\)
equal to \(-6421433696/619437456981\) or \(-178/187\),
respectively. The following test will show directly that the
new component is nontorsion.

\subsubsection*{A divided character and its height}
On \(L_i\) put
\(\rho_L=\rho_b\circ N_{L_i/K_i}/5\). This is integral on
the entire idele group because \(L_i\) is cut out by
\(\rho_b\bmod5\). Use \(h_L=2p_{\rho_L}\) and
\(H_L(S)=p_{\rho_L}(S,S)\). Take
\[
 V_{11}=Z'_{11},\qquad
 V_{19}=(1-3\sigma-\sigma^2+2\sigma^3-\sigma^4)Z'_{19}.
\]
For \(i=19\) the unramified place above five is inert.
Indeed \(f_{19}\bmod5\) has the factor \((y-2)^5\)
and an irreducible quintic. On the latter factor the specified
automorphism acts as \(\varphi^4\), as one checks by reducing
the image of \(y\) and comparing with \(y^{625}\), where
\(\varphi\) is the fifth-power Frobenius. The point count is
\(\#E(\F_{3125})=3069=9\cdot11\cdot31\).
On the order-11 and order-31 subgroups, respectively,
\(\varphi\) acts by 4 and 8, the common roots of
\(x^2+3x+5\) and \(x^5-1\) in the respective prime fields.
Substitution of \(4^4\) and \(8^4\) in the polynomial defining
\(V_{19}\) gives zero modulo 11 and 31, respectively.
Thus multiplication by nine suffices on the resulting reduction. Write \(V=V_i\).
For \(S=V,V+\sigma V,V+\sigma^2V\) the three checks
\(v(x([9]S))<0\) at all places over five put \([9]S\)
in the formal groups. Let \(t_S=t([9]S)\). For
\(a=x([9]S)\), compute
\[
 1+\sum_{h=1}^5 a_h Z^h=\prod_\tau(1+\tau(a) Z),\qquad
 (g)=(1,a_1,\ldots,a_5)^{-1}\quad\text{in }K_i .
\]
This is the relative norm of the denominator ideal. Indeed
the Gauss norm is multiplicative, and the valuation of a
conjugate over a place with ramification \(e\) and residue
degree \(f\) occurs \(ef\) times with denominator \(e\).
The computation verifies the ideal equality for the chosen
generator. After removing this principal idele one needs
only the two 5-adic components of
\[
 J_S=\frac{N_{L_i/K_i}(t_S)^2}{g}
              N_{L_i/K_i}\!\left(\sigma_5(t_S)/t_S\right)^2.
\]
The first quotient is calculated exactly before reducing the two
units. In \eqref{eq:sigma} take \(b=5,\ a=1562\), obtaining
\(c=2917\bmod3125\). Double integration and exponentiation give
\[
 \sigma_5(t)/t\equiv 1+84t^2+31t^4+87t^6+11t^8+
                 102t^{10}+72t^{12}+97t^{14}\pmod{125,t^{15}} .
\]
Through degree thirteen the formal logarithm loses at most
one factor of five by integration. Its constant term is zero,
so through degree fourteen its square divided by two loses at
most two. Since \(\delta c\in5^5\Z_5\), the change
\(\delta c\log_E^2/2\) and the nonconstant terms of its exponential
vanish modulo 125. Integrality handles the remaining degrees:
\(t_S^{15}=0\bmod125\), since the ramification indices are at
most five. The equation order has index prime to five, checked
with the discriminant, so these operations may be done modulo
\((125,f_i)\).

Write \(J_{S,a}^4=6^{4j_a}\bmod125\), \(r_a=j_a/81\bmod25\).
The two components of \(J_S\) are the 5-part of the principalised
norm of the square of the idele defining \(Q_{\rho_L}([9]S)\).
Thus \(\rho_b(J_S)=2\cdot5Q_{\rho_L}([9]S)=5\cdot81\,p_{\rho_L}(S,S)\),
using \(2Q(X)=p(X,X)\). Hence
\[
 H_L(S)\equiv ((1+b)r_1+(1-b)r_2)/5\bmod5 .
\]
The numerator here is divisible by five. The results of
\texttt{points/height.gp}, with triples in the indicated order, are
\[
\begin{array}{r|ccc|c}
 i&J_V&J_{V+\sigma V}&J_{V+\sigma^2 V}& H_L\text{ values}\\\hline
 11&(99,1)&(49,1)&(71,41)&4,2,0\\
 19&(76,51)&(124,14)&(1,21)&1,1,2
\end{array}
\]
The last column can be checked directly from the six pairs.
For each entry \(J\) find the unique \(0\le j<25\) with
\(6^{4j}=J^4\bmod125\), then use \(81^{-1}=21\bmod25\)
in the preceding formula. For instance \((99,1)\) gives
\(j=(5,0)\), hence \(r=(5,0)\) and \(H_L(V)=4\bmod5\)
at \(b=3\). By invariance and polarization the values
\(h_L(V,\sigma^s V)\), \(s=0,1,2\), are \((3,4,2)\)
and \((2,4,0)\). In particular
\begin{equation}\label{eq:difference}
 h_L((\sigma-1)^2V,V)\equiv 2,\ 4\pmod5
 \quad\text{for }i=11,19,\text{ respectively}.
\end{equation}
Since a bilinear map into \(\Z_5\) kills torsion, each orbit
has a nonzero component in the unique nontrivial irreducible
rational representation of \(C_5\), hence supplies four new
dimensions. This persists over \(F L_i/F\) since
\(F\cap L_i=K_i\). The opposite reflection fixes the points.
Conjugating by \(c_i\) supplies the negative slopes.

%% file: proofs/realization.tex
\subsection*{The additional point for 91}

Use the preceding calculation
for \(K_{19}\) alone, and the point calculation below
for \(K_{91}\). Denote by \(L_i/K_i\) the cyclic quintic field in each
certificate, by \(\sigma\) its indicated generator, and by \(U_i\)
the \textbf{filtered} point obtained by applying
\(1-3\sigma-\sigma^2+2\sigma^3-\sigma^4\) to the respective raw point.
The \(U_{19}\) here is called \(V_{19}\) in the preceding calculation. Use the embedding in which
the first prime above five is ramified. The opposite embedding conjugates the point and
negates the slope. For both 19 and 91 take
\(\sigma\) acting as \(z\mapsto z^{625}\) on the residue field
at the inert place above five. For 91 the defining polynomial is
\begin{align*}
 f_{91}(y)={}&y^{10}-3y^9+11y^8-30y^7+41y^6-78y^5\\
 &+253y^4-556y^3+725y^2-546y+217 .
\end{align*} The coefficient vector for the primitive
character \(\rho_b\) on the two local logs is \((1+b,1-b)\).

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccc}\toprule
\(i\) & \(b\bmod25\) & \(H_L(U_i),H_L(U_i+\sigma U_i),H_L(U_i+\sigma^2 U_i)\) & \(2p((\sigma-1)^2U_i,U_i)\bmod5\) \\
\midrule
19 & 11 & 1,1,2 & 4 \\
91 & 16 & 3,4,0 & 4 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

Here \(p=p_{\rho_b\circ N_{L_i/K_i}/5}\) and \(H_L(S)=p(S,S)\).
The discriminants are \((-i)^5 5^8\), the defining degree-ten polynomials
are irreducible with five automorphisms fixing \(K_i\), and precisely
the first place above five ramifies. Thus the mod-5 character is determined
up to scale by the two unit logarithms and the unramified second place
(Section~\ref{gen:control}, step 1). It is the reduction of \(\rho_b\) in each row.
The bottom height matrix fixes the lift modulo 25 through the simple-root condition proved below.

For reproducibility, the second row uses \texttt{final.gp}
with \texttt{height91.gp} and
the point coordinates.
The last output label in \texttt{final.txt}
refers to the input \(V\) of the routine. Its actual polar row concerns
\(U_{91}=\alpha V\). For \(X=x([9]S)\), the inverse coefficient ideal of
\(\prod_{\tau}(1+\tau(X)Z)\) is the relative norm of the denominator
ideal by multiplicativity of the Gauss norm. A generator of its square
is checked by ideal equality. With \(t=t([9]S)\), the local units used are
\(N(t)^4/g_2\) times \(N(\sigma_5(t)/t)^4\), where \(g_2\) is this generator.
The first quotient is formed exactly. At 5 the defining order has index
prime to five, \(t^{15}=0\bmod125\) and the sigma unit through degree
14 is the one used in the preceding divided-character calculation.
The constant \(2917\bmod3125\) suffices since each formal logarithm through
degree 14 loses at most one factor of five in its coefficients,
hence its square loses at most two as above.
The squared unit pairs modulo 125 are \((76,101),(101,76),(99,4)\).
If \(z^4=6^{4j}\bmod125\), take \(j/(2\cdot81)\bmod25\) for each:
this gives \((20,10),(10,20),(15,12)\). Multiply by \((17,-15)\),
sum and divide by five to get the row. The factor \(1/2\) compensates
for squaring. Polarization and Galois invariance give \(1,3,4\) for
\(2p(U_{91},\sigma^s U_{91})\), \(s=0,1,2\).
As a check on the chosen lifts, both height routines test
\(\sum_{s=0}^4 2p(V,\sigma^s V)=0\bmod5\) for their filtered
inputs (using the original point for 11), denoted here by \(V\). The three sums from the
polar rows are \(15,10,15\) before reduction. This checks the
augmentation independently of the second difference. In fact substitute the five lifts of each slope modulo five
in increasing order in the unit formulas above. If the three
height values are \(h_0,h_1,h_2\), the sum is
\(-6h_0+2h_1+2h_2\). The resulting rows modulo five are
\((0,2,4,1,3),(4,2,0,3,1),(2,3,4,0,1)\) respectively.
The unique zeros select \(3,11,16\bmod25\), independently
confirming the simple-root calculation below.
These checks require neither a bound on
a search lattice nor the rank of a 2-Selmer group.

\subsubsection*{Lifting on a simple branch}
In the following argument use the point \(V=V_i\) for \(i=11,19\)
and \(V=U_{91}\) for \(i=91\). Thus \eqref{eq:difference} is
understood with the additional residue 4 in the third case.
In all cases the point has a nontorsion nonconstant component by
the nonzero polar difference. Its orbit contributes four dimensions
by irreducibility of \(\Phi_5\) and these persist after base change
of degree two. The opposite sign of the slope follows by conjugation.
Normalize \(x=1\) at a simple zero modulo five. Eliminate a
unit minor of size \(r-1\) in \(B/X\), using simplicity. Write
the last entry after restoring \(X\) as \(XG\). At height one
the first entries contribute \(r-1\) to the corank and the last
at most five. The points just constructed attain \(r+4\).
Thus multiplication by \(XG\) is zero over the torsion-free
ring \(\Z_5[[X]]/(\omega_1)\). We have
\[
 B\sim\operatorname{diag}(X I_{r-1},\omega_1 H_b),\qquad
 G(0)=5H_b(0).
\]
By \eqref{eq:initial}, \(G(0)\) is a unit times
\(1+\ell_i b^2\bmod25\), where \(b\) denotes the relevant
slope. The other slope is divisible by five and enters quadratically.
The simple roots lift precisely to \(\pm3,\pm11,\pm16\bmod25\),
for indices 11, 19 and 91 respectively. Away from these lifts \(H_b\) is a unit.

At a distinguished lift let \(\nu=\ord_X\overline H_b\),
allowing infinity. The first layer over \(D_0\) is
\(L=L_i\) or \(F_0 L_i\) up to conjugacy. If \(\nu\ge3\),
the reduction of the kernel over \(k[X]/X^{10}\) to the kernel
over \(k[X]/X^5\) contains the latter's \(X^2\)-multiple.
Indeed the first \(r-1\) components downstairs are killed by
\(X\), and the last kernel upstairs is generated by
\(X^{\max(0,5-\nu)}\) with exponent zero for infinity.

All basis changes here are made over \(\Z_5[[X]]\)
before reducing to either ring. They therefore commute with
reduction and preserve multiplication by \(X^2\). In the
last component the upstairs equation is
\(X^{5+\nu}u=0\bmod X^{10}\) up to a unit when \(\nu\)
is finite. Downstairs that component is unrestricted.

This reduction has a specific cohomological meaning. The restriction
of the direction to \(L\) divided by five is the integral character
\(\rho\circ N_{L/D_0}/5\). Induce its dual-number deformation
back to \(D_0\) in characteristic five. The resulting coefficient
module is \(k[X]/X^{10}\), since \((1+X)^5=1+X^5\) and the
five cosets give a free basis over \(k[\epsilon]/\epsilon^2\)
with \(\epsilon=X^5\). Setting \(\epsilon=0\) gives the displayed
reduction. More explicitly, write \(\Gamma_\rho\)
for the procyclic quotient, \(\gamma\) for the generator of
character value one and \(\Gamma_L=\langle\gamma^5\rangle\)
for its closed index-five subgroup. With the positive action
convention the induced coefficient ring is
\[
 k[[\Gamma_\rho]]\otimes_{k[[\Gamma_L]]}
     k[\epsilon]/(\epsilon^2)
 \simeq k[[X]]/X^{10},\qquad
 \gamma\mapsto1+X,\quad \gamma^5\mapsto1+\epsilon .
\]
Indeed the five powers \(1,\gamma,\ldots,\gamma^4\)
form a basis over the subgroup algebra. A subgroup element
of exponent \(5u\) acts as \(1+\bar u\epsilon\).
The inverse action replaces the parameter by a unit times
itself and negates the first-order character. Tensor induction
with \(E[5]\) by the projection formula. Under specialization
the coefficient map is the quotient to the regular module
\(k[\Gamma_\rho/\Gamma_L]\), not its augmentation to \(k\).
Shapiro commutes with the local cochain maps, so
the statement about kernels applies to ordinary lifts in
\eqref{eq:joint}. Inverting a generator or replacing it by any
other generator preserves the square of the augmentation ideal.

In particular the image of reduction in degree one
contains the square of the augmentation ideal acting on the
ordinary Selmer group of \(L\). This uses the two-term model
for both coefficient rings, so there is no quotient by incoming
boundaries to lift separately. The Kummer map is equivariant.
For the specific automorphism \(\sigma\) used in the point
test, \(\sigma-1\) generates that same ideal, even if the
generator used for Shapiro acts inversely. Consequently the
class of \((\sigma-1)^2V\) admits a dual-number lift.
With \(Y=V\), the necessary vanishing concerns \(p_{\rho_L}\),
while \eqref{eq:difference} uses \(2p_{\rho_L}\).
The two tests are equivalent since two is a unit.

Over \(K_i\) the lifting conclusion contradicts
\eqref{eq:difference} by \eqref{eq:joint} with \(m=5\).
Changing \(b\) by \(25\Z_5\) leaves the divided character unchanged
modulo five. Over \(F_0\) the first contribution doubles by norm
compatibility, and the other anticyclotomic direction, even
after division, has zero pairing on these points by the opposite
reflection. Hence the contradiction holds for every choice of
the third coordinate divisible by five. Indeed writing this
coordinate as \(5c\) leaves after division a multiple by \(c\)
of the other character. Its pairing is equal to its negative
since the opposite involution fixes both arguments and negates
that character. The main summand is multiplied by
\([F_0L_i:L_i]=2\), still a unit. Conjugation transports both
arguments and the character to the other sign of the slope.
Thus \(1\le\nu\le2\).

The preparation theorem makes \(R'=\Z_5[[X]]/(H_b)\) free of
rank \(\nu\) over \(\Z_5\), with \(X^2\in5R'\). Thus
\(\omega_1\in5R'\), and successive quotients
\(\omega_{a+1}/\omega_a\) for \(a\ge1\) are five times units
in \(R'\) by expansion in \(\omega_a\). At height \(h\) the
last summand maps onto \(\Z_5[[X]]/(\omega_1)\), with kernel
\(R'/(\omega_h/\omega_1)\) by cancellation. It has length
\((h-1)\nu\). The points already account for the free rank,
so the kernel is dual to the finite primary group. This already suffices
for the rank calculation at every height. To compute exact
weights, take height two. The Cassels--Tate pairing is
antisymmetric by \cite[Cor.~6]{PS}, hence alternating on the
5-primary part since 5 is odd. By Cassels's nondegeneracy theorem \cite{Cass}
as recalled in \cite[Introduction]{PS}, the radical on the full group
is its maximal divisible subgroup. Distinct primary parts are orthogonal,
so the radical on the finite 5-primary part is zero. Consequently the
group has square order, so its length \(\nu\) is even and
\(\nu=2\).

Finally take the transverse coordinate zero and the format \(CI-Z\)
of the control theorem. On the active axis the simple eigenvalues of
\(Z(S)/S\) lift separately. Among the factors of the determinant
after division by \(X^r\) only the chosen simple line can be nonunit.
Write \(f(S)\) for its eigenvalue in \(Z(S)\). Then
\(X-f((1+X)^b-1)\) is \(\omega_1 H_b\) times a unit.
Use the invertible substitution \(1+S=(1+X)^b\) and choose
\(\tilde\lambda\equiv b^{-1}\bmod5\). Reduction modulo \(\omega_1\)
gives G4, namely \(1+f(S)=(1+S)^{\tilde\lambda}(1+\omega_1(S)g(S))\).
For \(b\tilde\lambda=1+5m\), dividing the difference by \(\omega_1(X)\)
gives up to a unit
\(m+(\omega_1(S)/\omega_1(X))g(S)+O(\omega_1(X))\).
The ratio is \(b\bmod(5,X^5)\). At the distinguished lift the
constant cancels modulo five. Since the order is two, and \(S/X\)
is a unit, the order of \(\bar g-\bar g(0)\) is also two.
This comparison concerns orders, not equality of the residual series
after an unspecified unit change. It proves G5 on the four lines.

\subsection*{Exhaustion and the arithmetic hypotheses}
The conclusion of Lemma T3 now applies to both pairs. It excludes
all additional characters, including those approaching an axis.
The points attaining its nullities over cyclic quotients persist
in every layer in which their characters occur. At a special point
the opposite reflection is trivial because the point is already
defined over the corresponding quadratic tower. The two axial signs
were verified above. This proves Propositions~\ref{arith:points}
and~\ref{arith:control}, including the character assertions needed
for descent. Both presentations satisfy G1--G7 with all orders two.

%% file: proofs/application.tex
\section{Comparison of the arithmetic tables}\label{results}
By N1 and the character calculation the torsion of each presentation
is the Pontryagin dual of the corresponding primary group. Duality
preserves elementary divisors. Theorem~\ref{paramT} now gives
the rank, length and generator formulas of Theorems A and B and
their equal-depth counterparts over \(F'\). For the upper filtration
apply T(5) at \(k=2\) and the full-layer formula of
Section~\ref{gen:rigidity} with \(\bar\nu=8\). The last two orders
at depth two are \(5^5,5^4\), of multiplicities 8 and 152.
Multiplication by \(5^3\) leaves just these factors, of reduced orders
25 and 5. Hence at degree \(5^N\) over the base,
for every finite \(M\supseteq F[2]\) in the tower (so
\(Y_2=Y^{(2)}\)) and likewise over \(F'\),
the corresponding orders are \(5^{N-1},5^{N-2}\).

\subsection*{The character map}

In active coordinate \(S\) the distinguished cyclotomic exponent is
\(l\equiv f'(0)\bmod25\) by G4. In coordinates with cyclotomic
exponent 1 this is the active slope \(l^{-1}\). Reflection identifies
the opposite signs. For the actual examples the squared cyclotomic
exponents are the corresponding diagonal entries of the integral
parameter matrix. More explicitly, the integral linear block in the basis of the two bottom characters is \(D^{-1}V^tH^{-1}V/4\), with the conventions for \(H,D,V\) of the corresponding bottom calculation. This follows by squaring the off-diagonal linear term and reading its action on the two negative lines. In the two cases, respectively, this gives
\[
  \begin{pmatrix}89&373\\459&456\end{pmatrix},\qquad
  \begin{pmatrix}456&121\\173&596\end{pmatrix}\pmod{625}.
\]
The factors in the denominator come from the cyclotomic scaling by four on both diagonal blocks and the mixed scaling by two on each off-diagonal block. In particular the diagonal entries are the squares of the simple derivatives. Thus the active
slopes in the two pairs are respectively
\begin{fitmath}(\pm3,\pm11),\qquad(\pm11,\pm16)\pmod{25}.\end{fitmath}
On \textbf{character exponents} use the following map from the second
tower to the first:
\begin{fitmath}(c,t,u)\longmapsto(c,2t,21u).                   \qquad\text{(D)}\end{fitmath}
On the dual group generators the map in the same direction
is the inverse dual, given by
\(\gamma'_C\mapsto\gamma_C,\ \gamma'_T\mapsto\gamma_T^{13},\
\gamma'_U\mapsto\gamma_U^6\) modulo 25, since \(2\cdot13\)
and \(21\cdot6\) are both 1 modulo 25. Thus (D) transports
the second tower's \(K_{19}\) direction to the first tower's
\(K_{11}\) direction. It does not identify the shared \(K_{19}\)
direction with itself. It sends \(11\) to \(-3\) and \(16\) to \(11\) on the indicated axes.
It respects the residual scaling, axes, both distinguished residues
and the orders. The inequalities distinguishing exact axes from
near-axes are unchanged. The rules in Section~\ref{gen:comparison} now apply to
corresponding subgroups. More generally, the ratios of the two chosen
active lifts on each axis supply such a scaling for any pair with
the same respective orders. The signs are immaterial. In (D) one can use any two units
congruent to 2 and 21 modulo 25, respectively.

\par\noindent\textit{Remark (beyond Theorems B and C).}
Let \(Y'\) have \(w\ge2\) and exponent at least 25. For any
lift \(\widetilde d\equiv d\bmod25\) in \(\operatorname{GL}_3(\Z_5)\),
\((\widetilde dY')_2=d(Y'_2)\). The exponent-25 comparison just
proved identifies the two truncated groups. Apply
Section~\ref{gen:cyclic}, (1), at \(k=2\) on each side and use
duality. This identifies the groups after multiplication by
\(5^{N-3}\), so the multiplicities of \(5^{N-1},5^{N-2}\) agree.
Indeed a cyclic factor of order \(5^s\) survives precisely for
\(s>N-3\), with new order \(5^{s-N+3}\).
These multiplicities may vanish for \(w=2\). This gives no
comparison of lower slots or of actions.

\begin{table}[ht]
\caption{Both bases, \(w=3,v=2\). Here \(a,b\) count axes and
special lines in \(V\), respectively.}\label{tab:planes}
\centering\small
\begin{tabular}{ccrrr}
\toprule
\(a\)&\(b\)&number&\(N_3\)&\((m_1,m_2,m_3,m_4)\)\\
\midrule
0&0&8&40&(352,48,32,8)\\
0&1&8&68&(270,102,60,8)\\
0&2&4&100&(192,148,92,8)\\
1&0&4&24&(176,200,16,8)\\
1&1&4&64&(106,230,56,8)\\
1&2&2&100&(32,268,92,8)\\
2&0&1&40&(32,288,32,8)\\
\bottomrule
\end{tabular}
\end{table}
In Table~\ref{tab:planes}, \(r=36+40a\),
\(\ell=576+80a+110b\) by Section~\ref{gen:length}.
Use \(N_1=476-r,\ N_2=N_1-m_1,\ N_4=8\), and
\(N_3=\ell-N_1-N_2-N_4\), taking \(m_1\) from
Section~\ref{gen:mixed}. Adding the individual line effects would
give \(40-16a+28b\), hence 52 for one axis and one special line.
The actual value is 64. At \((a,b)=(0,2),(1,2),(2,0)\)
the predictions are \(96,80,8\), compared with \(100,100,40\). The rows with two special lines have the
same top two multiplicities but very different numbers of factors
of order five.
\subsection*{Exhaustion and verification}

Recall the flag \(V=5Y\subseteq W=Y[5]\) and its dimensions \(v,w\). Choose \(V\subseteq W\subseteq k^3\), then a basis of \(V\). Its
lifts differ independently by \(k^3/W\), so there are \(5^{v(3-w)}\)
subgroups for each flag. For a fixed projective line in \(V\) its
cyclic lifts inside a given subgroup are indexed by \(W\) modulo
that \textbf{line}, hence number \(5^{w-1}\). The two counts are different.
\texttt{fields.cjs} enumerates these flags and constructs each
subgroup key from all order-five and order-25 cyclic subgroups. It
computes the rank, weight, lattice correction and Smith multiplicities
in both towers and checks transport, uniqueness and exhaustion. Its
optional comparison reads the first enumeration only after computing
both new tables. All ten strata in lexicographic \((w,v)\) order have
sizes
\begin{fitmath}1,31,775,31,930,775,1,31,31,1 .\end{fitmath}

The total is 2,607, with 43 distinct types in each tower.
The accompanying \texttt{fields.csv} uses the first coordinates.
The program \texttt{comparison/fields.cjs} constructs both tables
before reading this reference file. Independently \texttt{audit.py}
enumerates the subgroups by Hermite normal form. This proves the
group assertion in Theorem C. The remaining question is whether
any choice of generators can preserve the action.

%% file: proofs/conjugacy.tex
\section{A homogeneous commutator calculation}\label{gen:conjugacy}
Let \(O=\mathbb Z_5,\ R=O[[T,U]],\ \Lambda=R[[C]],\ J=(T,U)\),
and \(Z\in J M_4(R)\). Use \textbf{G1--G3 and G6} of
Theorem~\ref{paramT}.
In fact the part of G6 used here is just \(bc\Delta\ne0\bmod5\).
Write \(F_Z=\det(CI-Z)\) and \(M_Z=\operatorname{coker}(CI-Z)\).

We need a commutator equation only through degree four. We prove it in all positive degrees where it holds, keeping the linear step separate. The full power-series classification is unnecessary for the separation argument.

\subsection*{1. The integral first term}

Denote the linear term by \(D=TX+UY\). Over the residue field the
standard form is
\begin{fitmath}D=\begin{pmatrix}0&S\\SA&0\end{pmatrix},\qquad
 S=\operatorname{diag}(T,U),\quad
 A=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad \Delta=ad-bc.\end{fitmath}
All of \(a,b,c,d,\Delta\) are units. In this section \(D\) omits
the \(CI\) term. The common centralizer of \(X,Y\) over the residue
field consists of scalars. Indeed a commuting operator preserves
\({\rm im}\,X=\langle e_1,e_3\rangle\) and
\({\rm im}\,Y=\langle e_2,e_4\rangle\). On each of these planes it
is a scalar plus a multiple of the corresponding invertible
two-by-two restriction. The off-block \(b e_3 e_2^t\) of \(X\)
forces both multiples to vanish and both scalars to agree.
Successive reduction and division by 5 prove the assertion over
\(O\) for the actual linear term.

Take the constants of the two conjugators in G2. On the linear term
one changes the sign of \(X\) alone and the other the sign of \(Y\)
alone. Modulo 5 they are scalar multiples of the involutions changing
the signs of \(e_3,e_4\), respectively. Scale them first to remove
these residual scalars. Their squares are now scalars congruent to 1,
so divide by square roots to make both involutions over \(O\). Their
commutator is scalar, congruent to 1 and of square 1, so they commute.
The four simultaneous projectors have ranks \(2,1,1,0\).
Consequently each operator only exchanges the common positive plane
and its own negative line. The two images of generators of the
negative lines are a basis of the positive plane by reduction.
This gives exactly the displayed block form \textbf{over \(O\)}.
This step does not require constant conjugators for the higher terms.

\subsection*{2. A homogeneous commutator lemma}

Let \(e\ge2\) and \(H\) be a matrix of binary forms of degree \(e\).
Put \(P=I-X^2/a,\ Q=I-Y^2/d\), the projections onto the zero spaces.
Then \(H=[D,K]\) for some homogeneous \(K\) of degree \(e-1\)
if and only if
\begin{fitmath}\begin{aligned}
 &\operatorname{tr}(D^jH)=0\quad(0\le j\le3),\\
 &P H(1,0)P=0,\qquad Q H(0,1)Q=0.                       \qquad\text{(1)}
 \end{aligned}\end{fitmath}
Necessity is immediate. We give a dimension proof of sufficiency
modulo five, followed by an integral lift.

Define the linear matrix
\begin{fitmath}V=TV_1+UV_2=\frac{D^3-(aT^2+dU^2)D}{TU}
    =-\Delta TU D^{-1}
    =\begin{pmatrix}
    0&-\operatorname{adj}(A)\operatorname{diag}(U,T)\\
    -\Delta\operatorname{diag}(U,T)&0
    \end{pmatrix}.\end{fitmath}
The equality using the inverse is over the fraction field. Replace
the four trace tests by those against \(I,D,D^2,V\).
Their \textbf{eight constant coefficient matrices} are independent.
In the off-diagonal blocks the upper right entries in positions
\((1,2),(2,1)\) of that block detect \(V_1,V_2\) by \(b,c\),
and \(X,Y\) are independent. In the diagonal blocks an identity
\begin{fitmath}rI+sX^2+tY^2+h(XY+YX)=0\end{fitmath}
first gives \(h=0\) in the lower right block, then \(s=t=0\)
by the upper left off-diagonal entries and finally \(r=0\).

Over the rational function field \(D\) is cyclic. Indeed its first
four powers are independent by the block parity, independence of
\(I,D^2\) and invertibility of \(D\). Its centralizer has basis
\(I,D,D^2,V\), since for a cyclic operator the image of a cyclic
vector determines a commuting map. These generators also freely
generate the polynomial centralizer. To see that no denominator
is needed, take dual constant functionals to the eight matrices
above. For a rational coefficient of \(D\) or \(V\), both its
products by \(T,U\) are polynomial. For the coefficient of \(D^2\)
use \(T^2,U^2\). In each case coprimality suffices. Thus the kernel
on \(K\) has dimension \(e+2(e-1)+(e-2)=4e-4\).
The commutator image has dimension \(12e+4\).

The trace tests have rank \((e+1)+2(e+2)+(e+3)=4e+8\).
Indeed the trace duals of the eight coefficients allow arbitrary
independent outputs. Binary forms of degree \(e+j\) are spanned by
degree-\(j\) monomials times forms of degree \(e\), for \(j=0,1,2\).

Here is the additional rank from the two axes. Write \(W\) for the
span of the eight matrices. Then
\begin{fitmath}W\cap P M_4 P=\langle P,V_1\rangle,\qquad
 W\cap Q M_4 Q=\langle Q,V_2\rangle.                      \qquad\text{(2)}\end{fitmath}
For the first, membership in \(P M_4 P\) is \(XB=BX=0\).
For the diagonal combination displayed above, vanishing on \(e_3\)
gives \(h=0,\ r+as=0\). Applying \(XB\) to \(e_1\) gives \(tbc=0\).
For a combination of \(X,Y,V_1,V_2\), vanishing on \(e_3\) kills
the coefficients of \(V_2,X\) in that order, then vanishing on
\(e_1\) kills that of \(Y\). Direct multiplication gives
\(XV_1=V_1X=0\). The other axis follows by exchange.

The trace tests already impose two of the four conditions on each
zero block, from \(P,V_1\) or \(Q,V_2\). Conversely \(B\mapsto PBP\)
on \(W^\perp\) for the trace form has rank \(4-2=2\) by (2),
and likewise for \(Q\). The polynomials \(T^e B\) and \(U^e B'\)
with \(B,B'\in W^\perp\) vary these images independently without
changing any trace. Hence (1) has rank \(4e+12\), leaving
\(16(e+1)-(4e+12)=12e+4\) dimensions as required.

Lift \(K\) arbitrarily from the residual solution, subtract its
commutator and divide by 5. All the equations (1) survive.
Iteration gives an integral solution. The argument also works with
coefficients truncated at a fixed power of five, stopping when the
precision is exhausted. For \(e=1\) the dimensions differ by one,
which is why step 1 is separate. \texttt{conjugacy.cjs}
checks these ranks for all 16 residual pencils allowed also by G7,
in degrees 1 through 8. The proof does not use this enumeration.

%% file: proofs/first.tex
\section{The action on the first layer}\label{gen:first}
\subsection*{Integral duality for the two arithmetic presentations}

\textbf{Lemma (inversion).} For either biquadratic base in
Section~\ref{gen:control}, the ideal generated by the determinant of
the N1 differential is stable under the involution \(\iota\) inverting
every element of \(\Gamma\).

\emph{Proof.} The symbols \(X,Y,W_v,J\) are local to this proof.
Work over the base itself with \(S\) the places over
\(5,389,\infty\). Apply \cite[Prop.~6.7.7]{Nek}, the local-error
form of Theorem~6.3.4 there, directly over \(R=\Lambda\).
The hypotheses of \cite[\S5.1]{Nek} hold since the base is a number
field, all places over 5 and infinity are included and \(5\ne2\).
Let \(\kappa\) be the tautological quotient character into
\(\Gamma\subset R^\times\). Take the two modules
\[
 X=T_5E\otimes_{\Z_5}R(\kappa^{-1}),\qquad
 Y=X^\iota=T_5E\otimes_{\Z_5}R(\kappa).
\]
They are unramified outside \(S\). They and the local submodules
below are continuous finite free modules in degree zero, hence
admissible (the image algebra is contained in a finite endomorphism
module over the Noetherian ring \(R\)). In case 6.7.5(B) take \(J=\omega^\bullet\) and \(n=0\).
The complete regular local ring \(R\) has finite residue field
and is Gorenstein of dimension four. Thus a bounded injective
resolution of \(R\) in degrees zero to four serves as
\(\omega^\bullet\) by \cite[2.5(ii), 2.7(iii)]{Nek}.
Use this \(J\) in \cite[5.2.2, 6.2.1]{Nek}. The Weil pairing and cancellation of
the inverse twists give \(\pi\colon X\otimes_R Y\to R(1)\to J(1)\).
The adjoint is a quasi-isomorphism by perfectness of the Weil pairing.
Thus \(\pi\) is a perfect duality in the sense of \cite[6.2.6]{Nek},
as required by Theorem~6.3.4 and Proposition~6.7.6 underlying
Proposition~6.7.7.

Use the local maps of \cite[6.7.1--6.7.6]{Nek}. For \(v\mid5\)
take the connected lines with their respective twists as
\(X_v^+,Y_v^+\). They pair to zero and are direct summands over
\(R\). The rank-two alternating pairing identifies \(X/X_v^+\)
with \(\operatorname{Hom}_R(Y_v^+,R)(1)\). Thus the local map
(6.7.4.2) is a quasi-isomorphism and its fibre \(W_v\) vanishes.
For \(v\mid389\) take both plus modules zero. Orthogonality still
holds, but now \(W_v\simeq X\) locally. We need \(R\Gamma(D_{0,v},W_v)=0\).
Both bases split completely at 389 since the squares of
\(34,52,192\) are \(-11,-19,-91\) respectively modulo 389.
The residual module is \(E[5]\). The Tate parameter has valuation
one, so its inertia invariants
are the cyclotomic line and Frobenius acts there by
\(389\equiv-1\bmod5\) at the split primes. Local duality and the
local Euler formula give vanishing in degrees two and one as well.
Filter \(X/\mathfrak m^s X\) by maximal-ideal powers to obtain
acyclicity at every \(s\). It passes to continuous cochains by
inverse limit since cochains lift degreewise by lifting their
finitely many values. No further finite places occur in the triangle.

The two Selmer complexes are the N1 mapping fibre \(P^\bullet\)
and its scalar twist. Quotient cochains at five compute the cones
of the plus maps. Indeed the underlying module sequences split
and an \(R\)-linear section is continuous, so taking continuous
cochains preserves their exactness.
All local error terms in Proposition~6.7.7 therefore vanish, giving
\[
 P^\bullet\simeq
 \operatorname{RHom}_\Lambda((P^\bullet)^\iota,\Lambda)[-3].
\]
For the free model in degrees one and two this identifies the
degree-two cokernels of \(B\) and \((B^\iota)^t\) (a differential
sign is immaterial). Their zeroth Fitting ideals coincide. Both
matrices are square, so \((\det B)=(\iota(\det B))\) integrally.
The monic reduction in Section~\ref{gen:control} changes this
generator only by a unit. \hfill\(\square\)

This argument uses duality of complexes over \(\Lambda\).
Input (8) in Appendix~A concerns global classes with prescribed
localizations in the formal proof and is not invoked here.

\subsection*{The first-layer invariant}
For the first layer assume G1--G4, G6 and G7 of Theorem~\ref{paramT}
and stability of the determinant ideal under total group inversion.
Write \(k=\mathbb F_5,\ G_1=C_5^3\). Normalise the residual linear
pencil as in Section~\ref{gen:parameter}, so \(A=(1,1;3,1)\).
Let
\begin{fitmath}h(g)=(g-g^{-1})/2,\qquad l(g)=h(g)-h(g)^3/6 .\end{fitmath}
Use \(c,x,y\) for \(l(g_C),l(g_T),l(g_U)\) after normalising.
This integral change of variables agrees with log through degree four.
Each single-variable group power acts by scalar multiplication in
the corresponding truncated variable modulo its fifth power over \(k\).

Make the presentation monic in \(c\), writing \(cI-Z_l\).
Thus \(Z_l=l(I+Z)\) in the new variables, by the unit divided
difference as in the monic reduction (the identity \(l(1+C)-l(I+Z)=(CI-Z)U\) has \(U(0)=I\) by the scalar divided difference). Its determinant is
even separately in \(x,y,c\). Indeed \(l(g^{-1})=-l(g)\).
G2 gives the two separate axial reflections and the lemma gives
simultaneous inversion of the ideal. Their composition gives the
\(c\)-reflection. Each reflected polynomial is still distinguished
and monic of degree four in \(c\), hence equal by Weierstrass uniqueness.
The expansion modulo five starts as
\begin{fitmath}c^4-(x^2+y^2)c^2+3x^2y^2
 -\rho c^2x^2y^2+\sigma x^4y^2+\tau x^2y^4
     +O((c,x,y)^8).                                         \qquad\text{(1)}\end{fitmath}
Indeed on each axis G4 gives the roots \(0,0,\pm x+O(x^5)\)
or their \(y\) analogues. We take (1) in the \textbf{series ring}
before imposing the finite group relations.

\textbf{Theorem.} In fixed normalised coordinates the module
\(T_1/5T_1\) of dimension 40 determines and is determined by
\((\rho,\sigma,\tau)\in k^3\). Up to arbitrary group isomorphisms
the further identifications are generated by the two operations
\begin{fitmath}(\rho,\sigma,\tau)\longmapsto(-\rho,-\sigma,-\tau),\qquad
 (\rho,\sigma,\tau)\longmapsto(\rho,\tau,\sigma).\end{fitmath}
Thus a common sign change negates \textbf{all three} coefficients.

\subsection*{1. A normal form through order four}

Write \(D=xX+yY=\left(\begin{smallmatrix}0&S\\SA&0\end{smallmatrix}\right)\)
with \(S=\operatorname{diag}(x,y)\). Over \(k\) define the cubic
matrix \(H=H(\rho,\sigma,\tau)\) by its only possibly nonzero block,
the lower left,
\begin{fitmath}\begin{pmatrix}
                 \rho xy^2&(\rho-\tau)xy^2/3\\
                 -\sigma x^2y&0
              \end{pmatrix}.\end{fitmath}
The characteristic polynomial of \(D+H\) agrees with (1) through
degree seven, by the trace and determinant of the product of its
two off-diagonal blocks. The matrix also has the required zero
blocks on the axes. By the homogeneous lemma of Section~\ref{gen:conjugacy}, step 2,
\(Z_l\) can be conjugated modulo \((x,y)^5\) to \(D+H\).
Indeed apply the lemma in succession for \(e=2,3,4\).
Only the determinant coefficients through total degree \(e+3\)
are used at step \(e\). The needed traces follow by taking the
corresponding terms of Newton's identities.

\subsection*{2. Passing to torsion before reducing}

In the first layer, eliminate \(C\) over
\(S_0=\mathbb Z_5[C_5^2]\) for the two axes, giving
\(M_1=S_0^4/\omega_1(Z)S_0^4\). On either pure axis the relation
matrix is zero by G3--G4, by checking all fifth roots including 1.
Hence \(M_1/TU M_1=(S_0/(TU))^4\) is torsion-free. On any character
with both axial coordinates nontrivial there is no singular factor
by G7, so \(TU M_1\) is torsion. Therefore \(T_1=TU M_1\).
Reduction embeds \(T_1/5T_1\) in \(M_1/5M_1\), with image \(xy\)
times this module. The changes to \(l\)-coordinates multiply the
axis parameters by units and replace \(Z^5\) by \(Z_l^5\) times
a commuting unit after reduction.

Put \(S_4=k[x,y]/(x^4,y^4)\). Multiplication by \(xy\) identifies
\(S_4\) with the ideal \((xy)\) in \(k[x,y]/(x^5,y^5)\).
The entries of \(Z_l^5\) belong to that ideal. Thus \(T_1/5T_1\)
is the quotient of \(S_4^4\) by the columns of \(Z_l^5/(xy)\)
in this sense. Their lowest part is the matrix of cubics
\begin{fitmath}\mathcal R_{\rm cub}=\frac{D^5-x^5X^5-y^5Y^5}{xy}.\end{fitmath}
There is no degree-four correction by step 1. The following ranks
are the ranks of the column multiples of \(\mathcal R_{\rm cub}\) in each degree.
Number the basis by increasing power of \(y\) among the surviving
monomials, then by the four vector indices, starting from zero.

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccccc}\toprule
Degree & Rows & Columns & Rank & Rows / columns of a maximal minor & Value in \(k\) \\
\midrule
3 & 16 & 4 & 4 & 0,3,4,6 / 0--3 & 2 \\
4 & 12 & 8 & 8 & 0--7 / 0--7 & 1 \\
5 & 8 & 12 & 8 & 0--7 / 0--7 & 1 \\
6 & 4 & 16 & 4 & 0--3 / 0,2,4,7 & 3 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

The table follows by ordinary matrix multiplication, also in
\texttt{first.cjs}. All degrees at least five are in the
relation module, by descending from degree six. Hence the higher
terms in the relation columns can be deleted altogether.
In particular the normal form is
\begin{fitmath}S_4^4/\mathcal R_{\rm cub} S_4^4,\qquad c\ \text{acts by } D+H.             \qquad\text{(2)}\end{fitmath}
It has homogeneous dimensions \(4,8,12,12,4\). The group
augmentation filtration agrees with the \((x,y)\)-filtration,
since \(c\) raises degree. Degree five and above also disappear
from the matrix acting by \(c\).

\subsection*{3. Why the three coefficients survive}

An isomorphism respecting \(x,y\) lifts on the four generators
to a matrix \(K_0+K_1+K_2+\cdots\) over \(S_4\), with the subscripts
denoting degree. Its constant term is invertible. Commuting with
the \(c\)-action to degree one forces \(K_0\) to be scalar by
Section~\ref{gen:conjugacy}, step 1. Divide by it. At degree two one has
\([D,K_1]=0\). The condition in degree three now gives
\begin{fitmath}H-H'\in [D,M_4(k[x,y]_2)] + \mathcal R_{\rm cub} M_4(k),           \qquad\text{(3)}\end{fitmath}
where the subscript 2 means homogeneous degree two.
The three coefficient matrices of the parameter family are
independent modulo this space.

For an explicit certificate flatten a cubic matrix by
\(16j+4a+b\) for the entry \((a,b)\) of \(x^{3-j}y^j\), all
indices starting at zero. In each of the next three rows a pair
\((i,w)\) weights coordinate \(i\) by \(w\), with other weights zero.
\begin{fitmath}\begin{array}{l}
(2,1),(8,2),(9,4),(19,3),(23,2),(28,3),(29,3),(34,1),(38,1),(40,1)\\
(2,4),(6,1),(8,2),(9,2),(19,3),(23,4),(28,4),(29,2),(34,3),(38,1),(41,3),(51,3),(55,3),(60,1)\\
(6,1),(8,4),(9,1),(23,4),(28,2),(29,3),(51,3),(55,1),(61,1).
\end{array}\end{fitmath}
Direct multiplication kills the right side of (3) and gives on
the three parameter columns the invertible matrix
\begin{fitmath}\begin{pmatrix}1&2&0\\1&1&4\\0&3&0\end{pmatrix}.\end{fitmath}
Thus the triples agree. Conversely equal triples give the identical
model (2). This is an assertion about the \textbf{module}, without
claiming that its annihilator alone has the same information.

\subsection*{4. Changes of group generators and realisation}

In the map from three first-degree variables times the four
generators to the degree-one quotient of (2), the kernel has
dimension four. Its basis is given by the columns of \(cI-D\).
An intertwiner over any group isomorphism therefore carries this
linear matrix to the other one up to constant row and column
operations. For the normalised quartic the only singular projective points over an algebraic closure are the \(x,y\) coordinate points. Indeed for \(c=0\) this follows from the mixed monomial, and at \(c=1\) the two affine derivatives would force either \(x=y=0\) or \(x^2=y^2=1/3\), neither on the curve. An automorphism must permute the nodes. After a possible exchange it is triangular with \(c'=rc,\ x'=sx+uc,\ y'=ty+vc\). Comparing the coefficients of \(cxy^2,cx^2y\) forces \(u=v=0\), then the two square coefficients give \(s^2=t^2=r^2\). Thus a linear group
change preserving the resulting quartic up to scalar is monomial,
with the two axes possibly exchanged. Once \(A\) is normalised the
axial multipliers are equal to the cyclotomic multiplier \(r\)
up to independent signs. Single-variable powers act linearly on
the truncated coordinates, so take the transformed normal form (2),
conjugate its linear part back by a constant matrix and apply step 3.
Equivalently scale (1) by \(r^{-4}\) after substituting the three
linear changes. The three new coefficients are multiplied by
\(r^2\in\{1,-1\}\), and the last two are exchanged if the axes
are. For this last calculation one uses the \textbf{linear} substitutions
on a formal lift of (2). The substitutions are exactly linear in the finite ring.
After the constant conjugation the transformed cubic term still
vanishes on the axes, so satisfies the zero-block condition.
Write \((\sigma',\tau')\) for the possibly permuted pair.
By Newton's identities the agreement of characteristic coefficients
through degree six gives the same traces against \(I,D,D^2,D^3\)
as for \(H(r^2\rho,r^2\sigma',r^2\tau')\) (the integers 1 through
4 are units). By Section~\ref{gen:conjugacy}, step 2, with \(e=3\),
their difference belongs to \([D,M_4(k[x,y]_2)]\), as required in (3). Conversely all these changes
are allowed.

%% file: proofs/action.tex
\section{What persists in higher layers}\label{gen:action}
\subsection*{1. Recovering the principal ideal}

For \(n\ge2\) we use all of G1--G7 for the singular list
of Lemma T3, retaining the inversion lemma for the final comparison.
Write \(F=\det(CI-Z)\), \(I=(C,T,U)\), and \(M_n,T_n\) for the full layer modules. In \((\mathbb Z/5^r)[[C,T,U]]\), \(1\le r\le n-1\), put
\(Q=5^{n-r+1}\). The image of the annihilator of \(T_n/5^rT_n\)
in the quotient by \(I^{Q-2}\) is exactly the image of \((F)\).

For one inclusion use the adjugate. Conversely take any lift \(f\)
of an annihilator. The singular list in Section~\ref{gen:cyclic}, step 1
gives \(TU M_n\subset T_n\), where \(M_n\) is the whole cokernel.
Consequently \(TUf\) kills \(M_n/5^r M_n\). Eliminating \(C\) on the four generators gives \(TUf(Z,T,U)\) with columns in the sum of the images of \(\omega_n(T),\omega_n(U),\omega_n(Z)\) modulo \(5^r\). All terms of
\(\omega_n\) of degree less than \(Q\) vanish modulo \(5^r\),
since \(v_5\binom{5^n}{j}\ge n-v_5(j)\). Thus
\begin{fitmath}f(Z,T,U)=0\bmod (T,U)^{Q-2}.\end{fitmath}
Divide by \(F\), monic of degree four in \(C\), with each coefficient
of \(C^i\) of order at least \(4-i\) for \(0\le i<4\). This division
preserves total order and converges in the power series ring. A first
nonzero homogeneous part of the remainder in degree below \(Q-2\)
would give a relation in \(Z_{\rm lin}\) of degree at most three.
These powers are linearly independent over \(k(T,U)\) because the quartic has four distinct roots over an algebraic closure of the rational function field. Its quadratic in the square variable has nonzero constant term and discriminant with nonzero pure fourth powers. For coefficients modulo \(5^r\) divide by
the largest common power of 5 of the coefficients of the proposed
relation and reduce modulo 5. This is again impossible.

The map from the group ring to the stated truncated ring is intrinsic
once generators are chosen, since the group relations vanish there.
The statement is about the ideal, so no choice of a generator up to
unit is required. In the application set \(r=1\).

%% file: proofs/transverse.tex
\section{Separating the towers by transverse heights}\label{gen:transverse}
\textbf{Arithmetic evaluation.} In the precise normalisation of
Section~\ref{gen:first} (1), we obtain
\begin{fitmath}\begin{array}{c|c|c|c}
 \text{ordered axes}&(\sigma,\tau)&\sigma\tau&\sigma+\tau\\ \hline
 (11,19)&(3,1)&3&4\\
 (19,91)&(4,1)&4&0
\end{array}                                                       \qquad\text{(1)}\end{fitmath}
over \(k=\mathbf F_5\). The last column is defined only up to
simultaneous sign change of the two coefficients. In particular the two full first layers
have inequivalent 40-dimensional actions on \(\Sha[5]\), allowing
\textbf{every} isomorphism of the two Galois groups. The seven points and local certificate are given in Section~\ref{gen:certificate}. We need no value of \(\rho\).

\subsection*{1. A pure quintic layer with two varying coordinates}

Let \(F_0=K_i K_j\) be either base, \(K_i=\mathbf Q(\sqrt{-i})\).
Put \(L=F_0 K_{i,1}\), using the first anticyclotomic quintic
layer of \(K_i\). Denote by \(g\) a chosen generator of
\(\operatorname{Gal}(L/F_0)\). Use \(C,T_i,T_j\) for group
parameters before normalisation, with the three idele coordinates
of the two arithmetic calculations. Use \(p_C,p_j\) on \(L\) for the
positive-logarithm heights of the characters
\(\rho_C,\rho_j\) \textbf{pulled back by the norm to \(F_0\)}.
Neither character is divided by 5. They are the two independent
coordinates on the subextension of the tower over \(L\) in which
the \(i\)-coordinate is held at order five.

By the pure axial split and finite control the dual at \(L\)
is free of rank 12 over \(\mathbf Z_5\). Indeed at \(C=T_j=0\)
the pure-axis form \(\operatorname{diag}(SI_2,0_2)\) in
Section~\ref{gen:cyclic}, step 1, gives two copies each of the
trivial and regular modules over \(\mathbf Z_5[C_5]\).
This description holds in the new coordinates as well, since
each odd coordinate differs from the original by a unit factor.
The point exhaustion in the two arithmetic arguments gives rank 12, hence
\(\Sha(E/L)[5^\infty]=0\). Alternatively the bottom rank four
and the two nonzero primitive components below suffice. Each
has a rational orbit of dimension four, with opposite signs under
the reflection of \(K_j\).

Let \(\zeta\) be a primitive fifth root and
\begin{fitmath}\eta=\zeta+\zeta^{-1}-2,\quad
                 \eta^2+5\eta+5=0.\end{fitmath}
We work in the component where \(g\) acts by \(\zeta\). Inversion
makes the opposite convention immaterial. At \(C=T_j=0\) the
specialized matrix has a two-dimensional kernel, since \(T_i\)
is a nontrivial fifth-root parameter. With \(T_i\) held at this
value the determinant has a nonzero quadratic initial form in
\(C,T_j\). We compute the ratio of its \(T_j^2\) and \(C^2\)
coefficients with a minus sign.

\subsection*{2. Why the quadratic form is a height determinant}

Here we justify the use of \textbf{two simultaneous directions} at
a ramified quintic field. It is important that we use the ordinary
heights of the \textbf{actual points on that field}, not the four
bottom heights after a scalar extension.

First fix \(T_i\) at order dividing five in the integral
presentation. As a presentation over
\(\mathbf Z_5[[C,T_j]]\) it has size 20. At augmentation
in these two variables the Smith form has eight unit entries
and twelve zeros by step 1. Eliminate the unit block, giving a
matrix of size 12 with zero constant. Its transpose, with
the dual action convention, presents the equations on Selmer
elements. More explicitly one takes the transpose of the
linear coefficients when describing the dual equations below;
all simultaneous inversions change their common sign only.
Write \(B_C,B_j\) for the maps on the \textbf{source of the equations}
given by these two coefficients. Identify the source with
\(E(L)\otimes\mathbf Z_5\) using Kummer and step 1. The target is a
free module of rank 12. These linear maps are intrinsic as
maps from the constant kernel to the constant cokernel.
One may compute them before contraction by projecting the
coefficient maps between these spaces. In particular their
rational primitive blocks are computed by first splitting the
order-five action into characters and then eliminating the constant
unit block over \(\mathbf Q_5(\zeta)\). The argument applies to
transpose and inverse-character blocks as well.

We record the integral vanishing argument. For \(m=5^a\) let
\(P/L\) have group \(C_m^2\) in the two varying directions, with
generators \(\gamma_C,\gamma_j\) dual to their characters.
For any points \(A_C,A_j\) modulo \(m\), the equation
\begin{fitmath}B_C A_C+B_j A_j=0\bmod m\end{fitmath}
gives one \(z\in\operatorname{Sel}_m(E/P)\) satisfying
\begin{fitmath}(\gamma_b-1)z=\operatorname{res}\kappa_m(A_b),
                         \qquad b=C,j.                         \qquad\text{(2)}\end{fitmath}
In fact take the dual of the finite group-ring presentation
modulo \(m\), identified with functions on \(C_m^2\).
Use the function linear in the two exponents with these constant
differences in the twelve coordinates. This function is well-defined
modulo \(m\). It is killed by all second differences, and substitution
into the equations leaves exactly the displayed linear condition.
Constant functions correspond to restriction by the compatibility
of control with projection. We can reverse both exponent signs
if the dual action requires it. The use of Selmer groups modulo
\(m\) follows from absence of 5-torsion over \(P\).
This proves the implication without any non-flat infinitesimal
control assumption.

For completeness, (2) implies
\begin{fitmath}p_C(A_C,Y)+p_j(A_j,Y)=0\bmod m\qquad(Y\in E(L)).             \qquad\text{(3)}\end{fitmath}
Use the simultaneous lifting argument of Section~\ref{gen:control} with coefficients \(\mathbf Z/m\):
give \(J\) the three basis vectors \(e_C,e_j,e_0\), with
\(h e_b=e_b+\rho_b(h)e_0\) for the pulled-back characters
and \(h e_0=e_0\). The combination of the two constant classes
and \(-z e_0\) descends by inflation-restriction. Its ordinary
conditions descend as there. At five the residual étale eigenvalue
is \(2^f\ne1\bmod5\) with \(f\) a power of five. Connected
torsion has nontrivial tame character. At 389 the type remains
split \(\mathrm I_1\) with odd residue degree and
\(389\equiv-1\bmod5\). At other good places away from five the
extension is unramified. All the required invariant vanishings
for \(m\) follow by the filtration by powers of five, and the
unipotent \(J\) by its flag. For the unique descended lift,
the boundary in \(\operatorname{Br}(L)[m]\) is the one for
\begin{fitmath}0\longrightarrow e_0\mu_m\longrightarrow D_Y[m]\otimes J
       \longrightarrow
  (E[m]\otimes J)\times_{E[m]^2}D_Y[m]^2\longrightarrow0 .\end{fitmath}
The splitting, matching at the good places and local scalar
calculation for \textbf{all} \(m\), including the sign common to
both terms, are those of
Section~\ref{gen:control}, steps 3--4.
Reciprocity gives (3).

Let \(H_C,H_j\) be the two height maps, with target the dual
point space. Over \(\mathbf Q_5\) the map \(B_C\) is invertible:
at the trivial character use the bottom matrix and at a primitive
character use the semisimple zero block and two nonzero eigenvalues.
Taking all \(m\) in (3), then clearing denominators in a rational
kernel vector, gives
\begin{fitmath}H_j=H_C B_C^{-1}B_j .                     \qquad\text{(4)}\end{fitmath}
In particular no integral inverse of the quintic cyclotomic
height and no saturation hypothesis for the two chosen orbits
are needed. The maps are equivariant under \(g\), since the
two varying directions commute with \(g\). At a primitive
character the quadratic initial determinant is a nonzero
constant times \(\det(C B_C+T_j B_j)\) on its two-dimensional
block. This follows by Schur complementation of the invertible
constant part, leaving only the linear part on the kernel.
Equation (4) identifies its coefficient ratio with the height
ratio whenever \(H_C\) on this block is nonsingular.

\subsection*{3. The four calculations}

Take the points \(P,Q\) in the corresponding rows of
Section~\ref{gen:certificate}. Both are fixed by
a reflection \(c_i\) inverting \(g\), and their \(c_j\)
signs are \(+,-\), respectively. For \(a=0,1,2\) set
\begin{fitmath}A_a=p_C(P,g^a P),\qquad B_a=p_C(Q,g^a Q),\qquad
       D_a=p_j(P,g^a Q).\end{fitmath}
The remaining values satisfy \(V_{-a}=V_a\) because the two
characters are fixed by \(c_i\). Only diagonal cyclotomic and
off-diagonal \(j\)-entries survive by the \(c_j\)-signs.
Define
\begin{fitmath}V=V_0+(2+\eta)V_1-(3+\eta)V_2
          \qquad (V=A,B,D).\end{fitmath}
These are the three Fourier entries. Indeed pair
\(\sum\zeta^{-a}g^a P,\sum\zeta^{-a}g^a Q\) with the
opposite character. The matrices are
\(5\operatorname{diag}(A,B)\) and
\(5\left(\begin{smallmatrix}0&D\\D&0\end{smallmatrix}\right)\).
The table shows \(AB\ne0\), so the two projected points
are independent and the cyclotomic block is nonsingular.
Consequently the negative ratio of step 1 is
\begin{fitmath}R=D^2/(AB).                       \qquad\text{(5)}\end{fitmath}

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccccc}\toprule
\(i,j\) & \(A\bmod125\) & \(B\bmod125\) & \(D\bmod125\) & \(R\) & Precision of \(R\) \\
\midrule
11,19 & \(43+22\eta\) & \(56+63\eta\) & \(88+34\eta\) & \(33+67\eta\) & 125 \\
19,11 & \(101+10\eta\) & \(68+94\eta\) & \(71+28\eta\) & \(62+66\eta\) & 125 \\
19,91 & \(101+10\eta\) & \(33+61\eta\) & \(123+46\eta\) & \(38+51\eta\) & 125 \\
91,19 & \(115+90\eta\) & \(94+25\eta\) & \(90+78\eta\) & \(23+4\eta\) & \textbf{25} \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

In the last row \(A=5u\) with \(u\equiv23+18\eta\bmod25\).
This is a unit in \(\mathbb Z_5[\eta]\) since the norm of
\(23+18\eta\) is \(79\). Thus \(v_5(A)=1\) for \(v_5(5)=1\).
Cancel one factor of 5 from \(D^2\) and \(AB\) in (5), then
divide by the unit \(uB\). Inputs modulo 125 guarantee the
ratio modulo 25.
Translation of \(P\) by \((0,0)\) and simultaneous negation
of \(Q\) were tested separately: in these Fourier entries \(A,B\)
stay fixed and \(D\) changes sign. The table above records the ratios in the Frobenius coordinate
to the indicated precisions. Step 4 calibrates that coordinate
and uses only their reductions modulo five.

\subsection*{4. Calibration and passage to the mixed sextic}

The quintic generator \(g\) is Frobenius over \(K_i\) at one
of the primes generated by \((u+\sqrt{-i})/2\). Extend it to
\(L\) by fixing \(K_j\). Only Frobenius in \(K_{i,1}/K_i\)
is used here, even when the rational prime divides \(j\).
Its exponent in the \(\log_6\) anticyclotomic coordinate
is, up to sign,
\begin{fitmath}r_i=\ell\left((u+\delta_i)/(u-\delta_i)\right)\bmod5,
     \quad\delta_i^2=-i,\qquad\ell=\log_6.\end{fitmath}
This follows by evaluating the ray character on the principal
ideal. The other prime reverses the exponent. Use the coordinate
on \(F_0\) pulled back by norm, so its restriction to the
\(K_i\) deck group is this very coordinate, with no factor two.
Equivalently, a deck transformation over \(F_0\) is measured by
its restriction to \(K_{i,\infty}\).

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{ccccc}\toprule
\(i\) & \(u\) & rational prime & \(r_i^2\bmod5\) & \(b_i\bmod5\) \\
\midrule
11 & 9 & 23 & 1 & 3 \\
19 & 3 & 7 & 4 & 1 \\
91 & 1 & 23 & 4 & 1 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

Choose \(b_i\) with \(b_i^2\) inverse to the corresponding residual diagonal entry, using the displayed signs. Thus the
old \(i\)-generator becomes the \(b_i\)-th power of the normalised
one. Let \(x,y\) be the normalised truncated-log variables on
the active and transverse axes and \(c\) the cyclotomic one.
At the chosen character the active group value in the normalised
coordinate is \(\zeta^{1/(r_i b_i)}\), with exponents read
modulo five. Therefore
\begin{fitmath}x^2\equiv (r_i b_i)^{-2}\eta\bmod5,\qquad \eta^2=0\bmod5 .\end{fitmath}
Indeed \((\zeta^a+\zeta^{-a}-2)\equiv a^2\eta\bmod\eta^2\)
and the square of the truncated log agrees with this through
the first power of \(\eta\).

In these coordinates the monic determinant is of the form
\begin{fitmath}c^4-c^2(x^2 a(x^2)+y^2 b(y^2)+x^2y^2 h(x^2,y^2))
                +x^2y^2\lambda(x^2,y^2).\end{fitmath}
Take the negative ratio of \(y^2,c^2\) at the fixed nonzero
\(x\), \textbf{before} reduction. A unit multiplier cancels. This gives
\(b_j^2R=\lambda(x^2,0)/a(x^2)\), since the transverse differential
is scaled by \(b_j\). By Section~\ref{gen:first}, step 1,
\(a(X)=1\bmod(5,X^2)\) and
\(\lambda(X,0)=3+\sigma_i X\bmod(5,X^2)\), where
\(\sigma_i\) is \(\sigma\) or \(\tau\) in the original order.
Hence
\begin{fitmath}b_j^2R=3+\sigma_i(r_i b_i)^{-2}\eta\bmod5 .              \qquad\text{(6)}\end{fitmath}
This is in \(\mathbf F_5[\eta]/\eta^2\), not only in its residue
field. Reading (6) gives (1), and checks the constant 3 four times.

\subsection*{5. Conclusion for every full layer}

\par\noindent\(\bullet\)\enspace By Section~\ref{gen:first}, step 4, the allowed changes of the triple are
  generated by interchanging \(\sigma,\tau\) and simultaneously
  negating \(\rho,\sigma,\tau\). The
  product is invariant, and (1) separates the full first layers.
  Both towers use the convention of N1. The dual of the torsion
  modulo five is exactly \(\Sha[5]\). Duality commutes with transport
  along any group isomorphism, as does twisting by inversion since
  every such isomorphism preserves inverses. A simultaneous change
  of convention therefore preserves the distinction.
  At \(n\ge2\) this same comparison already works on the
  annihilator by Section~\ref{gen:action}: the recovered
  ideal extends through degree six. Its quartic forces the
  same residual monomial linear change. Higher digits of
  that group change start in degree five in truncated-log
  coordinates over \(k\), so cannot affect degree six of the
  determinant. Write the relating unit as \(u_0+u_1+u_2+\cdots\)
  by homogeneous degree. Both determinants have zero quintic part
  by the separate evenness just proved in Section~\ref{gen:first}.
  After constant normalisation the degree-five equation is
  \(u_1\Phi=0\) in the polynomial ring, so \(u_1=0\).
  A unit with nonzero quadratic term would
  change the sextic by a multiple of \(\Phi\). After the
  common scaling, the difference of the two sextics has
  degree at most two in \(c\) and cannot be such a nonzero
  multiple. Thus all positive full layers are distinguished.

%% file: proofs/certificate.tex
\section{Arithmetic verification of the seven points}\label{gen:certificate}
\subsection*{1. Field identification}

Use \(K_i=\mathbf Q(\sqrt{-i})\). For each \(i\) let \(r\)
satisfy the quintic in this table, and put \(H_i=\mathbf Q(r,\sqrt{-i})\).

\begin{center}\begin{adjustbox}{max width=\linewidth}\begin{tabular}{cccc}\toprule
\(i\) & \(f_i(Y)\) & root modulo 5 & calibration prime \\
\midrule
11 & \(Y^5-15Y^3-15Y^2+110Y+143\) & 2 & 23 \\
19 & \(Y^5+35Y^3-40Y^2+160Y-232\) & 2 & 7 \\
91 & \(Y^5+15Y^3-180Y^2+385Y-126\) & 1 & 23 \\
\bottomrule\end{tabular}\end{adjustbox}\end{center}

The check uses the compositum with primitive element
\(\sqrt{-i}-r\). It verifies irreducibility, the two field
discriminants \(i^2 5^8,-i^5 5^{16}\), all ten automorphisms,
the subgroup of order five fixing the square root, a reflection
fixing \(r\) and the dihedral relation. The relative extension
is unramified outside five. For the listed residue \(a\), inspection gives
\(f_i(Y)\equiv(Y-a)^5\bmod5\). The check \(v_5(f_i(a))=1\)
therefore makes the translated quintic Eisenstein at 5. In particular the
power basis suffices locally, with ramification index 5.

To identify this extension, the conductor-discriminant formula
gives four equal conductors for the nontrivial characters
(they have the same kernels locally). The two split primes over
five have equal exponents by reflection. The relative discriminant
has norm \(5^{16}\), so each conductor is \(25\mathcal O_{K_i}\).
The ray sequence at 25 gives a two-dimensional order-five
character space, with a unique anticyclotomic line: the class
numbers are \(1,1,2\), units \(\{\pm1\}\), and the two local
unit coordinates are exchanged by conjugation.
Thus \(H_i=K_{i,1}\). The chosen rational prime has two degree-five
primes. Testing \(w\mapsto w^\ell\) locally on the primitive root
\(w\) picks a unique generator among the five relative automorphisms.
The test checks uniqueness explicitly. The other prime gives
its inverse, with the same symmetric Fourier entries. For the
field \(L=H_i K_j\) extend these ten substitutions by fixing
\(\sqrt{-j}\). This gives the whole relative group since \(K_i\)
is the unique quadratic subfield of \(H_i\).

\subsection*{2. Points and their discovery}

Each group of four lines of the point file consists of a pair
\((i,d)\) and three integer vectors, the coefficients of
\(B,A,W\) in \textbf{increasing} powers of \(r\). They mean
\begin{fitmath}x=A/B^2,\qquad 2y+1=\sqrt d\,W/B^3 .\end{fitmath}
Take \(d=1\) for \(P\), with the positive square root, and
\(d=-j\) for \(Q\). The check verifies \(B\ne0\),
\begin{fitmath}d W^2=4A^3+4A^2 B^2-8AB^4+B^6\end{fitmath}
and that the abscissa changes under \(g\). This proves the field
and reflection requirements. Nonzero primitive \emph{rational}
projections also follow directly from the nonzero height entries.
No claim that a given point is a generator is used.

The seven rows are supplied in \texttt{axis-points.txt}. The following describes
the search, \textbf{not} an extra hypothesis of the verification.
For conductor \(25j\), enumerate index-\(25j\) cyclic sublattices
of a maximal-order CM lattice with the 389 mark, retaining unit
lines at the conductor. Label at five by the ratio of the two
split components modulo 25, projected by \(\ell\) to order five.
At primes dividing \(j\), weight by the quadratic character
of the norm. For 91 as active field use both CM classes,
represented using the ramified prime over 7. For its positive
row use conductor 25 and a difference of opposite conjugates.
This follows the orbit strategy of Section~\ref{sec:orbits}
and the second orbit witnesses. Use reduction by
\(\Gamma_0(389)\) and Fricke before evaluating the elliptic
logarithms. This makes the sum of \(a_n q^n/n\) usable even
at high precision. For the negative rows one can also subtract
a multiple of the rational twist point and take integral
combinations of the conjugates before recognition.

To recover candidate abscissae \(x_a\), take the matrix
\(V=(r_a^b)_{a,\,0\le b<5}\) of the embeddings in a proposed order.
Find small vectors \((u,v)\) with
\(V^{-1}\operatorname{diag}(x_a)V u+v\) small by lattice reduction
after multiplying the expression by a large power of ten and
rounding. Test \(-v(r)/u(r)\) in the curve equation, requiring
the resulting square root after the specified twist to lie in the
quintic field. The largest numerical search used about 4,000
decimal digits. Finally take a short denominator in the quintic
ideal lattice and clear the power-basis denominators. Only the
resulting seven rows are needed. In particular no conclusion
about the exact CM images or the rank of the subgroup generated
by those images follows from the numerical recognition.

\subsection*{3. The relative denominator ideal}

For each row \(i,j\) take the following nine abscissae of points:
\begin{fitmath}\begin{aligned}
  &P,\quad P+gP,\quad P+g^2P,\\
  &Q,\quad Q+gQ,\quad Q+g^2Q,\\
  &P+Q,\quad P+gQ,\quad P+g^2Q.
 \end{aligned}\end{fitmath}
For \(S=U+V\) with \(U=(a,b)\), \(V=(c,d')\) in ordinary
affine coordinates, expand the chord formula as
\begin{fitmath}x(S)=\frac{2(a+c)ac+4ac-4(a+c)+1-(2b+1)(2d'+1)}
                    {2(a-c)^2}.\end{fitmath}
The distinctness check precedes its use. Homogenise in the two
stored pairs of denominators to get integral elements \(N,D\)
of \(L\) with \(x(S)=N/D\). They need not be coprime. For a
single point use \(A,B^2\). Work in \(K_j\) and form
\begin{fitmath}P_S(Z)=N_{L/K_j}(N+ZD),\qquad
   \mathfrak b=(\text{coefficients of }P_S).\end{fitmath}
At each prime the Gauss norm is multiplicative. Thus
\(\mathfrak b=N_{L/K_j}(N,D)\), and the relative norm of
the denominator ideal of \(x(S)\) is
\((N_{L/K_j}D)\mathfrak b^{-1}\). Compute \(g\) with
\((g)=\mathfrak b^2\) by two-dimensional lattice reduction in
the maximal order of \(K_j\). Verify the ideal equality exactly.
This also works for class number two. The sign ambiguity is
irrelevant for the logarithm.

Use a shift \(c\in\{0,\ldots,4\}\) with \(R=g/P_S(c)^2\) a
unit at both primes over five. The search checks this in
each case. Indeed \(P_S(c)\in\mathfrak b\) so the two local
valuations of \(R\) are nonpositive, and their sum must be 0.
It follows at every place upstairs over 5 that \(N+cD\)
has valuation the minimum of those of \(N,D\). Define
\begin{fitmath}B_* = D/(N+cD), \qquad A_*=1-cB_* .\end{fitmath}
This pair is primitive at five. We have
\begin{fitmath}R=N_{L/K_j}(B_*)^2/g_2,\qquad
  g_2=(N_{L/K_j}D)^2/g .\end{fitmath}
Here \(g_2\) generates the square of the relative norm of the
abscissa denominator. These identities ensure that the
denominator correction works even when both \(N,D\) vanish
to high order.

\subsection*{4. Local computation and precision}

At five there are four choices of signs for the two square
roots, with each component a copy of
\(\mathbf Q_5[Y]/f_i\). Let \(n=4\) and
\(l=v_5(N_{K_j/\mathbf Q}P_S(c))\). The script reports
\(l\) as “loss”; the maximum in the two runs is 128.
Compute \(N,D\) modulo \(5^{n+l}\) in each component.
When substituting in the compositum basis add the maximum
negative valuation of any coefficient to the working precision
of the square roots. The program tests integrality after
substitution. The norm of the local denominator has valuation
at most \(l\), which is also checked. This is an upper bound on
the denominator valuation in the field with \(v_5(5)=1\).
As \(B_*\) is integral, changing numerator and denominator
by \(5^{n+l}\) therefore changes the quotient by at most a
multiple of \(5^n\). The quotient is taken on exact rational
lifts before the final modular reduction.

Use the projective tripling pair twice, obtaining \(A_9,B_9\).
Here is a proof that the two applications introduce no unaccounted
local factor. Write \(\mathcal N=N_{L/K_j}\), and let
\(\mathfrak d(x)=\prod_{\mathfrak p}\mathfrak p^{\max(0,-v_{\mathfrak p}(x))}\)
in \(L\). All the abscissae above are finite. Moreover \(L/\Q\)
is Galois of degree 20 by step 1. At 2 the curve has good reduction
with five points over \(\F_2\). Frobenius on \(E[3]\) has polynomial
\(X^2-X+2\) modulo 3, irreducible with roots of order eight.
Indeed the norm of either root is \(-1\),
so its fourth power is \(-1\). No residue degree is divisible by
eight since each divides 20. By injectivity of reduction on
prime-to-two torsion, \(E(L)[3]=0\). Thus neither tripling sends
a point under consideration to infinity.

\medskip\noindent\textit{The primitive pair over \(L\).}
In the affine coordinate \(X\) set
\begin{fitmath}\begin{aligned}
 f&=4X^3+4X^2-8X+1,\qquad p=3X^4+4X^3-12X^2+3X-3,\\
 q&=2X^6+4X^5-20X^4+10X^3-30X^2-8X+11,\\
 a&=Xp^2-fq,\qquad b=p^2 .
\end{aligned}\end{fitmath}
Here \(f=(2y+1)^2,\ p=\psi_3,\ fq=\psi_2\psi_4\) in the usual
division-polynomial notation. Thus the degree-nine homogenisations
of \(a,b\) give the tripling map on abscissae, with value
\((1:0)\) at infinity. The following small polynomial checks are
included in \texttt{transverse.gp}:
\begin{fitmath}
 \operatorname{Res}_X(a,b)=389^{12},\qquad
 \gcd_{\F_{389}[X]}(a,b)=(X+90)^6 .
\end{fitmath}
Consequently a primitive local input remains primitive at every
finite place away from 389, including places above 2, 3 and 5,
even after ramified extension. At 389 the discriminants in step 1
and the quadratic discriminant \(-j\) are units. The compositum
of unramified local extensions is unramified, so 389 remains a
uniformiser and the minimal type remains \(\mathrm I_1\).
If an integral abscissa reduced to \(-90\), then
\(f(X)\equiv f(-90)=-7411\cdot389\bmod389^2\), since
\(389\mid f'(-90)\). This valuation one contradicts
\(f(X)=(2y+1)^2\). Hence neither application has a common
zero on the reduction of a local point.

Write \(x=x(S)\) and
\(D_9=\psi_3(x)^9\psi_3(x([3]S))=\psi_9(x)\)
by composition of division polynomials. The second homogeneous
coordinate in one step is \(B^9\psi_3(A/B)^2\). It follows that
\begin{fitmath}
 B_9=B_*^{81}D_9^2,\qquad
 \mathfrak d(x([9]S))=\mathfrak d(x)^{81}(D_9^2).
\end{fitmath}
For the ideal identity start at each finite place with a primitive
pair, whose second coordinate has valuation \(v(\mathfrak d(x))\).
By the preceding check the output is still primitive, so its second
coordinate gives the new denominator valuation. This argument does
not assume that \((A_*,B_*)\) is primitive away from five.

\medskip\noindent\textit{Cancellation in the height.}
Put \(z=-x([9]S)/(y([9]S)+1/2)\) at five. Direct substitution gives
\begin{fitmath}H=4A_9^3+4A_9^2B_9-8A_9 B_9^2+B_9^3,\quad
 U=4A_9^2/H,\quad z^2=U B_9,\qquad s(z)=\sigma_5(z)/z.\end{fitmath}
The code verifies \(H^{4\cdot625}=1\bmod625\), the formal
condition \(B_9^{20}=0\bmod625\) and \((z^2)^{10}=0\bmod625\)
in every component. Thus \(A_9\) is a unit and the reduction is
infinity. This check uses both embeddings of \(K_i\) above each
prime of \(K_j\) over five. Indeed both quadratic fields split at
five, so locally the norm is the product of the norms from the two
totally ramified quintic factors of step 1.

By step 3, \(g_2^{81}\mathcal N(D_9)^4\) generates
\(\mathcal N(\mathfrak d(x([9]S)))^2\). The quadratic height of
Section~\ref{gen:control}, step 3, uses half the denominator
valuation. Taking the fourth power of its idele and removing this
principal generator therefore leaves, at each prime over five,
\begin{fitmath}\begin{aligned}
 J^2&=\frac{\mathcal N(z)^4\mathcal N(s(z))^4}
                 {g_2^{81}\mathcal N(D_9)^4}\\
 &=\left(\frac{\mathcal N(B_*)^2}{g_2}\right)^{81}
      \mathcal N(U s(z)^2)^2
 =R^{81}\mathcal N(U s(z)^2)^2 .
\end{aligned}\end{fitmath}
Here \(z^2=U B_9\) cancels the entire division-polynomial factor.
All other local components are units away from five, where the
characters are unramified. This uses only the squared ideal
generator, also when the class number is two. Since
\(4Q_\rho([9]S)=2\cdot81\,p_\rho(S,S)\), the logarithm below
has the indicated divisor.
Compute the two degree-five factors of this local norm by
polynomial resultants. The ordinary constant is \(6042\bmod
15625\), from the adjacent coefficients at \(15623,15624\)
of \((1-8Y+4Y^2+4Y^3)^{7812}\), by \eqref{eq:sigma}
with \(b=6\). The even sigma unit through degree 18 has
coefficients \(1,209,156,587,511,102,572,97,437,614\bmod625\).
The integral series makes the omitted tail zero at the checked
precision. In these degrees varying the ordinary constant by
\(5^6\) changes the logarithm of the unit by a multiple of
\(5^4\), since the square of the formal logarithm loses at
most two digits. Exponentiating this difference still gives
1 modulo \(5^4\).

Take \(\log_6(J^2)/(2\cdot81)\) on each side modulo 125.
For the first two rows the sum is the cyclotomic \(p_C(S,S)\);
for the third row the difference is \(p_j(S,S)\).
This follows from the norm pullbacks and \(p(S,S)=2Q(S)\)
as in Section~\ref{gen:control}, step 3. Polarisation gives the nine
values printed as HH. Compute Fourier entries and (5) of
Section~\ref{gen:transverse} in the quadratic algebra with
\(\eta^2+5\eta+5=0\), cancelling 5 before reducing the 91
ratio as explained there. Finally check the prescribed constant
three and read (6) using the calibrated Frobenius power.

The entire process is repeated with \(P+(0,0),-Q\), including
the shifts, relative ideals and unit evaluations. We check the
two Fourier self-entries, the sign change in the cross-entry
and the resulting ratio at its guaranteed precision. This
checks point dependence and multiple branches of the denominator
calculation. It remains an author computation.

This verifies the height inputs to Section~\ref{gen:transverse} and completes the proof of Theorem~\ref{thm:compare}.